\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.4in,textheight=9in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,61,93}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={The 1/3--2/3 conjecture by early prefixes and conditional insertion}}
\newcommand{\verificationrepo}[1]{\href{https://github.com/sheilman77/one_third_two_thirds}{#1}}
\newtheorem{theorem}{Theorem}
\newcommand{\pr}{\mathbb P}
\newcommand{\ex}{\mathbb E}

\usepackage{upquote}
\newtheorem{HexTheorem}{Theorem}[subsection]
\newtheorem{HexLemma}[HexTheorem]{Lemma}
\newtheorem{HexCorollary}[HexTheorem]{Corollary}
\newtheorem{HexProposition}[HexTheorem]{Proposition}
\newcommand{\HexE}{\mathbb E}
\newcommand{\HexPrb}{\mathbb P}
\newcommand{\Hexrem}{\smallsetminus}
\newcommand{\Hexinc}{\parallel}
\newcommand{\Hexpos}[1]{(#1)_+}
\newcommand{\Hexbal}{\tfrac13}

\newcommand{\Hexcut}{q_*}
\DeclareMathOperator{\HexMax}{Max}

\DeclareMathOperator{\HexMin}{Min}
\begin{document}
\title[The balance conjecture by early prefixes]{The $1/3$--$2/3$ conjecture by early prefixes\\and conditional insertion}
\date{December 14, 2026 \quad$\cdot$\quad Computer-assisted proof draft}
\begin{abstract}
We give a computer-assisted proof of the $1/3$--$2/3$ conjecture, as formulated by Kislitsyn in 1968, and also Fredman--Linial in 1984.  In every finite partially ordered set that is not totally ordered, there exists a pair of elements $x$ and $y$ with the property that at least $1/3$ and at most $2/3$ of the linear extensions of the partial order place $x$ earlier than $y$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
{\small\tableofcontents}
\medskip
\noindent\textit{Status and scope.}
This is a proposed computer-assisted proof. The finite calculations
are reproducible. The mathematical reductions and the translation
into certificate tests require independent review. We treat the
inclusive interval $[1/3,2/3]$ here.
\clearpage
\section{Introduction}
Let $P$ be a finite partially ordered set with $N$ elements and
write $[k]=\{1,\ldots,k\}$. A linear extension is an order-preserving
bijection $f:P\to[N]$. Choose $f$ uniformly from the $e(P)$ linear
extensions and define the \emph{balance constant}
\[
 \delta(P)=\max_{i\ne j}\min\{\pr(f(i)<f(j)),\pr(f(j)<f(i))\},
\]
with value zero for $N\le1$. The width of $P$ is the size of its
largest antichain. The $1/3$--$2/3$ conjecture asks whether every
finite poset that is not a chain admits a comparison for which
both answers have probability at least one third.

\begin{theorem}\label{main}
Every finite nonchain has $\delta(P)\ge1/3$.
\end{theorem}

The bound is sharp. A two-element chain together with an isolated
point has three linear extensions. Each of the two incomparable
pairs is oriented one way in exactly one of them. Taking ordinal
sums with copies of this example or with singletons preserves the
balance constant, since each summand occupies a fixed interval.

\subsection*{Background}
The question arose in work of Kislitsyn and Fredman
\cite{Kis,Fre} on sorting with partial information. A successful
comparison leaves at most two thirds of the candidate extensions
whatever its outcome. For background on linear extensions see
Chan and Pak \cite{CP}. Kahn and Saks \cite{KS} established the
general lower bound $3/11$. Brightwell, Felsner and Trotter
\cite{BFT} obtained $(5-\sqrt5)/10$. Work of Aires and Kahn
\cite{AK1,AK2} relates balance to width and rank fluctuations.
Aires, Chan, Pak and Panova \cite{ACPP} improved the general bound
and proved the conjecture for sufficiently large width. Haqi
\cite{Haq} studied gaps between consecutive expected ranks.

Linial \cite{Lin} proved the conjecture for width two. Aigner
\cite{Aig} analyzed equality, and Sah \cite{Sah} proved a uniform
improvement for the remaining posets of width two. Examples with
small balance constants were studied by Peczarski, Chen and Sah
\cite{Pec2,Chen,Sah}. Other classes and structural criteria appear
in work of Zaguia \cite{Zag1,Zag2} and Olson and Sagan \cite{OS}.
Peczarski's Gold Partition Conjecture \cite{Pec1} asks for more
information about the comparison. See also the computations of
Gupta \cite{Gup}, the certificates of Fathi \cite{Fat}, and the
width-three analysis of Long \cite{Long}. Related approaches to
small initial configurations and conditional ranks appear in
\cite{Mal,PW,WP}.

Of particular relevance is the finite roadmap of Bai and Chan
\cite{BC}. They give results for widths at most five and at least
thirty, and use the possible beginnings of a counterexample to
restrict the search. Our proof uses neither endpoint result.
Appendix~\ref{hex:rank} gives the mean-rank estimates we use at every
width. Appendix~\ref{hex:min} applies them to determine the first
three labels in a putative counterexample.

\medskip
\noindent\textit{Computational verification.}
The code, integer certificates and data for the finite checks are at
\begin{center}
\url{https://github.com/sheilman77/one_third_two_thirds}.
\end{center}
Run \texttt{python3 replay.py} from the repository root to reproduce
the finite checks. To inspect the individual calculations, run
\verb|python3 replay.py --extract work| to create a new directory
\texttt{work/}. All paths below are relative to that directory.
The software requirements appear in \texttt{README.txt} at the
repository root. The code and certificates correspond to \href{https://github.com/sheilman77/one_third_two_thirds/tree/9ee56af758bdc2bdad18d5cf91be7c474fbde1c9}{commit \texttt{9ee56af}}.

\subsection*{Method}
Order the points by their mean ranks. A short initial segment is
then an ideal. Even a small ideal can leave arbitrarily many
points available for the next position. We condition on the
relative order outside the ideal and count all legal insertions
of the named points. For each possible beginning we seek a linear
combination of necessary inequalities whose sum over the insertions
is strictly positive for every exterior order.

The decisive extra information is whether a specified small set
occurs as the entire predecessor set of \emph{any} later point.
Presence of such a point bounds earlier mean ranks via a gap
estimate with a correction for the first exterior point.
Absence restricts which named points that first point must follow.
A displacement bound obtained from two nested ideals makes these
tests effective with no width parameter. We use positive
association \cite{FKG,Shepp,Fish}, log-concavity \cite{Pre,KS}
and continuous representations of linear extensions related to
order polytopes \cite{Stanley}.

\subsection*{Reduction to a small number of openings}

Suppose the theorem fails. Remove a unique minimum as long as there is
one. All removed points were forced at the start, so the remaining
poset is a nonchain with at least two minima and has unchanged balance.
For convenience adjoin a chain of at least twenty elements above the
result. The new comparisons are deterministic, the old ranks have
the same distribution, and the width is unchanged. This convention
ensures that all the finite prefixes and all required exterior marks
exist.

Label the points by increasing $h_i=\ex f(i)$ and write $i\prec j$
for the partial order. Put
\[
 D_i=\{u:u\prec i\},\quad d_i=\sum_{u\in D_i}2^{u-1},
 \quad F_k=\min(P\setminus[k]),\quad
 M(D)=\ex\max_{u\in D}f(u),\quad w_i=h_i-M(D_i)
\]
with empty maximum zero. Thus $F_k$ is an antichain. Each code is the
\emph{entire} strict predecessor set. For example $7$ means
$\{1,2,3\}$, regardless of which of those points are covers.

The rank-difference lemma and estimates in Appendix~\ref{hex:rank} give distinct mean ranks,
$\pr(f(j)<f(i))<1/3$ for $i<j$, displacement at most $1.79301$,
and the gap estimates stated in Section~\ref{sec:opening-replay}.
The strict inequality follows since the less likely orientation has
probability strictly below $1/3$. These parts of the rank calculation
apply at every width. The two gaps next to $i$ (adding a bottom point if necessary) imply
$w_i\le(1.79301+0.56)/0.0938<25.2$.

The two-cut estimate in Section~\ref{twoideals} sharpens the
displacement bound to $1.688$. Also, for every point $i$, uniform
insertion among the available ranks after erasing $i$ gives
\[
 2h_i=M(D_i)+\ex\min_{v\succ i} f(v)
\]
with empty minimum $|P|+1$. This follows by averaging the two
endpoints of the interval of permissible ranks, with the first
successor shifted up one by inserting $i$.
We use $a_i=e(P\setminus\{i\})/e(P)$. It equals the probability
that $i$ immediately follows its last predecessor, counting position
one when $D_i$ is empty.

Theorem~\ref{min:endmain} in Appendix~\ref{hex:min} now implies
that the only minima are $1,2$
and $D_3=\{1\}$. Put
\[
 d=\#\{j:d_j=1\},\qquad b=\#\{j:d_j\in\{2,3\}\}.
\]
If $d=1$, the events of starting with $2$, with $12$, and with
$13$ are disjoint and exhaustive. The first has probability below
$1/3$, the second has the probability of $21$ by interchange, and the
third implies $3$ precedes $2$. Thus $d\ge2$.

Section~\ref{sec:opening-replay} shows
\[
 (d_1,d_2,d_3,d_4)=(0,0,1,1),\qquad d_5\in\{2,3,5,7\}.
\]
A point with code $1$ will be called a child of point $1$.
We summarize the proof tree, with the analytic estimates in Sections
6--9 used across its branches.
\begin{itemize}
 \item If $b=0$, Section~\ref{bzero} rules out the opening by
 stopping at the first exterior point and using conditional insertion.
 \item For $d_5\in\{2,3,5\}$, Section~\ref{sec:continue-opening}
 excludes a third child, then handles codes $2,3$ apart from four
 words. Section~\ref{fivecase} handles code $5$ with two children.
 \item For $d_5=7$, Section~\ref{sec:third-any-width} excludes a third
 child. Section~\ref{lastpart} traverses the remaining prefixes with
 $b>0$. Two lists of nine-label words go to Sections~\ref{sec:d2seven}
 and~\ref{twelvecase}. The latter section also handles the four words
 with fifth code $3$.
\end{itemize}
A length-$n$ word specifies all predecessor sets of the first $n$
labels in mean-rank order. These labels form an ideal.
Its possible continuations are found by adjoining any predecessor
set that is an ideal of this word, with no empty set after the second
minimum, and no code $1$ after $3,4$ in the branches with $d=2$.
Applying only constraints necessary in a counterexample is sufficient
for this enumeration, since every actual prefix is visited until
an applicable contradiction is found.

\begingroup
\def\oPr{\mathbb P}
\def\oE{\mathbb E}
\def\oPos#1{(#1)_+}
\def\obef{\mathrel{\triangleleft}}
\section{The fourth and fifth labels}\label{sec:opening-replay}

Continue under the strict counterexample hypothesis. Number the points of $P$ in
increasing order of their mean ranks $h_i=\oE f(i)$ in a uniform linear
extension $f$. Write $u\obef v$ if $f(u)<f(v)$, and $u\prec v$ for
the order in $P$. Let $D_i$ be the strict predecessor set,
$d_i=\sum_{j\in D_i}2^{j-1}$, and
$w_i=h_i-\oE\max_{j\in D_i} f(j)$, with empty maximum zero.
We use the following estimates from the rank-displacement argument.
\begin{align*}
 \oPr(j\obef i)&\le 1/3\quad (i<j),\qquad 
 |h_i-i|\le1.8,\\
 h_{i+1}-h_i&\ge \max\{0.6666,\,0.44+0.0938\max(w_i,w_{i+1}),\
                             0.387+0.0735(w_i+w_{i+1})\}.
\end{align*}
The end convention is $h_{|P|+1}=|P|+1$. One may append a chain
above $P$ to have at least ten labels. This preserves all the original
ranks and comparisons, and the gap to the new chain is at least
$w_{|P|}$ by uniform insertion.

\medskip\noindent
\textbf{Opening lemma.}
Suppose the only minima are $x=1,y=2$, $D_3=\{1\}$, and at least
two elements have strict predecessor set $\{1\}$. Then
\[
                  d_4=1,\qquad d_5\in\{2,3,5,7\}.
\]
In a strict counterexample the last hypothesis follows automatically.
Indeed, if $3$ is the unique such element, the three starts
$2$, $12$ and $13$ exhaust the extensions. Each has probability
less than $1/3$, by the comparisons $2\obef 1$, $3\obef 2$ and
interchange of $12$ and $21$.

\medskip
We prove the lemma by conditional insertion. For some rows the
general rank bounds do not suffice, so we first derive sharper
estimates for a late element whose sole predecessor is $x$.

\subsection{Late elements and the cone measure}
Set $t=1/3$, $c=2/3$, $X=h_x$, $Y=h_y$, and $q=\oPr(y\obef x)\le t$.
The probability that a given minimum appears first cannot decrease
after deleting another minimum. Indeed, give an extension independent exponential
spacings of mean one, including the first spacing from zero and the
last to a ceiling $R$. The unnormalized density on the cone of point
times $Z_i$ and $R$ is $e^{-R}$ on the order constraints
$0\le Z_i\le R$. Each total ordering integrates to one. After
deleting two minima, their insertion lengths are increasing functions
of the other coordinates. The FKG inequality \cite{FKG} applied to these lengths
gives the assertion by comparing extension counts. We use FKG also
after translating a specified point to zero, retaining the floor and
ceiling as variables. The density is then proportional to the exponential
of the floor minus the ceiling, and the support is closed under
coordinatewise minima and maxima. The integral version follows by
bounded grid approximation. Thus the chance of choosing $x$ next
remains at least $1-q$ at every step until its appearance, and
$X\le1/(1-q)\le1.5$.

If $d_4\in\{3,7\}$ then $Y\le h_4/2\le2.9$, since the expected rank of
the first successor of $y$ is $2Y$ by uniform insertion. If $d_4=5$ or $7$ then
$2h_3-X\le h_4$, so $h_3\le3.65$. The gap bound at $2,3$ gives
$1.0735Y\le0.9265h_3+0.0735X-0.387$, again giving $Y\le2.9$.
Only the applications to these three fourth codes require $Y\le2.9$.
The two neighbor inequalities below use just the given minima,
the sole predecessor of $v$, the rank bounds, and $m\ge9$.
Thus they will also apply to a later child in Sections 4 and 10.

Call $v$ a child of $x$ if $D_v=\{x\}$. Suppose the first child
after label $3$ has label $m\ge9$ and put $v=m$, $u=m-1$, $z=m+1$.
Use the ceiling for $z$ if necessary. Write
\[
 Q=P\setminus\{v\},\quad
 H=h_u-X,\quad W=h_v-X,\quad K=h_z-X,\quad
 \mu=e(P)/e(Q),
\]
where $e$ counts linear extensions. In the cone of $Q$ pin $x$ at
zero and let $T$ be the earliest time of a successor of $v$, using
the ceiling if necessary. Integration of $v$ over $[0,T]$ gives
\[
 \oE_Q T=\mu,\qquad \oE_Q T^2=2W\mu,\qquad
 \oE_P F=\oE_Q(TF)/\mu
\]
for any statistic of the remaining coordinates. Also
$\oPr_P(f(v)=f(x)+1)=1/\mu$. To show $W\le\mu$, note that the survival
function $S$ of $T$ is log-concave by Pr\'ekopa's theorem \cite{Pre}, since
$T>s$ is a system of linear inequalities. Thus $S(a+b)\le S(a)S(b)$
for $a,b\ge0$. Integrating gives $\oE_Q T^2\le2\mu^2$.

\subsection{An estimate using the earlier neighbor}
Put $A=Z_u-Z_x$, $B=\oPr_P(A<0)$, $\sigma=\oPr_Q(A<0)$,
$\rho=1-\sigma$, $\alpha=\oPr_Q(0<A<T)$,
$g=\oE_Q(A\mid A>0)$ and $p=\oPr_P(v\obef u)\le t$.
Here $u,v$ are incomparable. The adjacency probability
$\oPr_P(f(v)=f(u)+1)$ is $\alpha/\mu$ by inserting $v$ in $Q$,
and $\oE_Q\min(A_+,T)=p\mu$.

We record the residual mean argument. Given $A,T>s\ge0$,
the pair $(A-s,T-s)$ in $Q$ is stochastically dominated by $(A,T)$
given $A>0$. In fact translate by $-s$, moving the pin at $x$
to $-s$ and keeping $u$ and the successors of $v$ positive.
The two regions intersect in a decreasing event for the pin at zero
and an increasing event for the pin at $-s$, since the changed
inequalities involve only the pin. Their intersection has nonempty
interior in the free coordinates, and there the two densities are
proportional. FKG proves the comparison. In particular
\[
 H+B\le\oE_Q(TA_+)/\mu
 \le p\left((1-B)\mu/\rho+g\right),\qquad g\le p\mu/\alpha .
\]
For the first inequality the expectation of the negative part in
$P$ is at least $B$ by the integer rank distance. For the second, note that $\oE_Q(T\mid A>0)=(1-B)\mu/\rho$
by the insertion identity. For $s\ge0$, the conditional mean of
$A+T-2s$ given $A,T>s$ is at most $g+(1-B)\mu/\rho$.
Integrate against $\oPr_Q(A,T>s)\,ds$, observing that
$\int_0^\infty(A+T-2s)\mathbf1_{\{A,T>s\}}\,ds=TA_+$.
For the last, conditioning additionally on $T\le s+\epsilon$ is
a decreasing restriction, so the conditional mean of $A-s$ remains
at most $g$. Integrate the resulting bound on
$\oE_Q[(A-s)\mathbf1_{\{A>s,\ s<T\le s+\epsilon\}}]$ in $s$,
divide by $\epsilon$ and take the limit. This gives
$\oE_Q(A-T)_+\le(\rho-\alpha)g$ by dominated convergence, since
$A=T$ has probability zero. Hence $\rho g\le p\mu+(\rho-\alpha)g$.

By FKG under $A>0$, $\oE_Q(TA_+)/\mu\ge(1-B)g$.
As $B\le q^2$ (to precede $x$, the point $u$ must follow $y$
but precede $x$), this yields
\[
 H\le \frac{t(1-B)^2}{1-B-t}\frac{\mu}{1-\sigma}
       \le\frac{\mu}{2(1-\sigma)}.
\]
Indeed $(1-B)g\le p((1-B)\mu/\rho+g)$ gives
$g\le p(1-B)\mu/(\rho(1-B-p))$. Substitute this in the
upper bound on $H+B$ and use that $s^2/(s-t)$ increases for
$s\ge2t$.
The same residual argument with a minimal point $i$ in place of $v$
and the floor as pivot gives
\begin{equation}\label{op:before}
 \oPr(j\obef i)\le (1+p_i h_j)^{-1},
\end{equation}
where $p_i$ is its first probability in any given poset.
Indeed $B=\sigma=0$, $\mu=1/p_i$, $g\le h_j$ and
$h_j\le\oPr(i\obef j)(\mu+h_j)$ in the incomparable case.

For the rank difference $f(v)-f(u)$ the positive distances on
$x\obef u\obef v$ have mass at most $\alpha/\mu$ each, since one
can move $v$ immediately after $u$. Their contribution to the
mean is at least $(c-B)/2+\mu(c-B)^2/(2\alpha)$ by filling the
smallest integer distances first. On $u\obef x$ distances start at
two with mass at most $(1-\alpha)/\mu$ each. In fact, erasing
$v$ at a prescribed distance from $u$ is injective into the
orders of $Q$ having $A<0$, of probability at most $1-\alpha$. Their contribution
is at least $3B/2+\mu B^2/(2(1-\alpha))$. Interpret zero numerators
as zero. The negative part contributes in magnitude at most
$t^2\mu/\alpha$. Indeed, the masses at negative distances in order
of increasing magnitude form a log-concave sequence by the
Kahn--Saks inequality \cite[Theorem~2.5]{KS}. Its support is an interval by adjacent swaps,
and its first term is $\alpha/\mu$ by interchange. The conditional
hazard therefore starts at $\alpha/(p\mu)$ and is nondecreasing,
so the conditional mean is at most $p\mu/\alpha$.

If $x\prec u$ and at least $k$ points lie strictly between them,
one can subtract
\[
       R_k=k\max\{t/2,\ t-(k+1)/(2\mu)\}
\]
from this last upper bound. To see this, put $a=\alpha/\mu$.
The first $k+1$ terms of the negative-distance sequence are at least
$a$ by sliding $v$ left. Compare it with the sequence equal to
$a$ for $k+1$ terms and then decreasing geometrically with ratio
$(p-(k+1)a)/(p-ka)$. They have equal total mass and the difference
is first nonnegative then nonpositive by log-concavity of the ratio
on the geometric tail (the zero-ratio case is immediate).
Indeed, at the last constant term the ratio is at least one,
so the superlevel set at one on the tail is an initial interval.
The comparison sequence has first moment
$p^2/a-k(p-(k+1)a/2)$. Increase $p$ to $t$, using monotonicity
for $p\ge(k+1)a$, and use $a\le\min(1/\mu,t/(k+1))$.

Choose bounds $B\le b\le t^2,\ \sigma\le s<1$. Define
$d(\xi)=(c-\xi)^2/2-t^2$. For $0\le\lambda\le d(b)/t^2$ we obtain
\begin{align}
 (1+\lambda)H
 &\le W-t-R_k-\min_{\xi\in\{0,b\}}
              \big((1+\lambda)\xi+\mu G(\xi)\big), \label{op:earlier}\\
 G(\xi)&=\frac12\left(\xi+\sqrt{2d(\xi)-2\lambda t^2}\right)^2
                         -\frac{\lambda t(1-\xi)}{1-s}.\notag
\end{align}
Here take $k=0$ unless $x\prec u$. Indeed, the integer estimates give
$W-H\ge t+B+R_k+\mu(d(B)/\alpha+B^2/(2(1-\alpha)))$.
Subtract $\lambda H$ using $H+B\le t\mu(1-B)/(1-s)+t^2\mu/\alpha$,
then apply Cauchy--Schwarz with weights $\alpha,1-\alpha$.
The minimum occurs at an endpoint by concavity. For the nonlinear term
write $L=c-\xi$ and $J=\sqrt{L^2-2(1+\lambda)t^2}$.
The second derivative of $(\xi+J)^2/2$ is
$(1-L/J)^2-(\xi+J)(L^2-J^2)/J^3\le0$, and use continuity at zero.

\subsection{An estimate using the later neighbor}
In the cone for $Q$ write $D=Z_z-Z_x$, and let
$\nu=\oPr_P(D>0)\ge 1-q^2\ge 8/9$. The mean of $(-D)_+$ in $P$ is
at most $(1-\nu)/c$, since after $z$ but before $x$ the chance of $x$
being next is at least $c$. By FKG
\[
 c\mu\le\oE_Q\min(D_+,T)\le\oE_QD_+\le\oE_PD_+
                 \le K+(1-\nu)/c .
\]
We show that
\begin{equation}\label{op:later}
                         W\le1.3758 K-0.3295\mu .
\end{equation}
Use primes for conditioning on $D>0$ in either cone. Put
$\mu'=\oE'_Q T,\ W'=\oE'_P(Z_v-Z_x),\ K'=\oE'_P D$.
Then $\mu'\ge\mu,\ W'\ge W$ by FKG, with the same insertion identities
under the conditioning. Set $R=(T-D)_+$ on this event (here $R$
denotes a residual length), $p'=\oE'_Q R/\mu'\le r=1-c/\nu$,
and $a=1/\oPr'_Q(T>D)$ if $p'>0$. Indeed $p'$ is the
conditional probability of $z\obef v$ given $D>0$, and the
opposite order $v\obef z$ has probability at least $c$ and
implies $D>0$. Also $K'=\oE'_Q(TD)/\mu'\ge\oE'_Q D$ by FKG.

The survival function of $T-D$ is log-concave by the linear
inequalities defining each superlevel set. If $a>1$, its tangent
bound at zero is $\min\{1,e^{-\kappa s}/a\}$ for some $\kappa>0$.
Integrating on the two half-lines gives $\oE'_QR\le1/(a\kappa)$
and $\oE'_Q(D-T)_+\ge(1/a-1+\log a)/\kappa$.
Consequently, also for $a=1$,
\[
 K'\ge\oE'_Q D\ge\mu'(1-p'a+p'a\log a)
              \ge\mu'(1-p'd+p'a\log d),\qquad d=1.602 .
\]
The last step is the tangent inequality for $a\log a$.
Moreover, $\oE'_Q(R\mid D=s)$ decreases weakly with $s>0$.
Translate to pin $z$ at zero and $x$ at $-s$.
Now $R$ is increasing in the other coordinates. Its mean increases
weakly as the second pin increases, by FKG applied with the pin
allowed its two possible values and counting measure on those values.
The same argument holds with the ceiling pinned. It follows that
$\oE'_Q(DR)\le K'p'\mu'$. Log-concavity of the conditional survival
of $R$ on $R>0$ gives $\oE'_Q R^2\le2a(p'\mu')^2$. Thus
\[
 2W'\mu'\le\oE'_Q(TD+DR+R^2)\le(1+p')K'\mu'+2a(p'\mu')^2.
\]
Eliminating $ap'\mu'$ and increasing $p'$ to $r$ gives
\[
 W\le\left(\frac{1+r}{2}+\frac{r}{\log d}\right)K'
                         -\frac{r(1-rd)}{\log d}\mu .
\]
This substitution is valid since $K'\ge(1-p')\mu'$.
To see monotonicity, before replacing $\mu'$ by $\mu$, the
derivative at $p'$ of the right side as a function of $r$ is
$K'/2+(K'-(1-2dp')\mu')/\log d\ge0$ and increases thereafter.
If $p'=0$, use $2W'\le K'$ and $K'\ge\mu'$ directly.
Finally $K\ge6.5$ by displacement, so
$K'\le K(1+(1-\nu)/(6.5c))/\nu$ and $\mu/K\le1.54$.
The rational check \texttt{later()} in \texttt{caps.py} verifies
\eqref{op:later} on 1000 equal intervals of $8/9\le\nu\le1$,
bounding the positive coefficient by upper endpoints of its factors
and the subtracted quadratic in $r$ by the smaller endpoint value.
It bounds $\log d$ by eight terms of the series for
$2\operatorname{arctanh}((d-1)/(d+1))$ and a geometric tail.

\subsection{A rational test for lower bounds on \texorpdfstring{$h_u$}{the preceding mean rank}}
We first justify the bounds on $B,\sigma$ used when $u$ does
not lie above $x$. Then $u$ lies above $y$. If the first probability
of $x$ is $a$ in a poset with just these minima, the probability of
$u\obef x$ is at most
\[
 \min\left((1-a)^2,\frac{1-a}{1+a(h_u-h_y)}\right).
\]
Indeed, condition on $y$ first. The first probability of $x$ in
the residual poset is at least $a$, and the new mean rank of $u$
is at least $h_u-h_y$. This follows by pinning $y$ at zero and
applying FKG, since nonnegativity of the other points is an increasing event. Apply
\eqref{op:before} in the residual poset.

In $Q$ the mean rank difference of $u,y$ is at least
$(h_u-Y)/2$. In fact $Z_u-Z_y$ is positive with log-concave survival
in $Q$ and hence has second moment at most twice its squared mean.
Apply Cauchy--Schwarz to its product with $T$.
Also the first probability $a$ of $x$ in $Q$ satisfies $a\ge c-1/\mu$.
For this, in the cone of $Q\setminus\{x\}$ with floor zero denote the
first successor times of $x$ (other than $v$) and of $v$ by $I,J$,
respectively, using the ceiling when necessary. Then $I\le J$,
$\oE I=1/a$ and $\oE J=(1-q)\mu/a$ by insertion counts.
Reinserting $x,v$ together gives
\[
 \frac1{1-q}=\frac{\oE(IJ-I^2/2)}{\oE J}
       \ge \frac1a-\frac1{a(1-q)\mu}
\]
by FKG and the second moment bound on $I$. This proves the claim.

Suppose now $h_u\ge L$. Use $X_0=1.5,Y_0=2.9$,
$G_0=L-Y_0$, and $s_0=0.6666$. In the case $x\prec u$ take
$b=S(v')=0$, $\lambda=1$. In the other case use
\[
 b=\frac{t}{1+cG_0},\qquad
 S(v')=\min\left((1-a)^2,\frac{1-a}{1+aG_0/2}\right),
 \quad a=c-1/v',\qquad \lambda=0.4.
\]
Set $v_0=L-X_0+s_0$,
$v_1=\max(v_0,2(L-X_0)(1-S(v_0)))$, $s=S(v_1)$.
Indeed $\mu\ge W\ge v_0$ and the estimate for $H$ gives
$\mu\ge v_1$. Hence $B\le b$ and $\sigma\le s$.

Let $K_0=m+2.8-X_0$. The rational test \texttt{compare}
uses \eqref{op:earlier} with the bounds
\[
 W\le\min\{(K-0.44)/1.0938,\ 1.3758K-0.3295\mu\},\quad
 K\le m+2.8-X,\quad \mu\le M=(m+1.967)/c .
\]
For the bound on $\mu$ use
$c\mu\le K+(1-\nu)/c\le m+2.8-1+1/6<m+1.967$.
When $k>0$, replace $\mu$ in $R_k$ by its lower bound $2(L-X_0)$.
After adding $X$ to the upper bound on $H$, replacing $X$ by $X_0$
only increases that bound since $1+\lambda\ge1.3758$.
For $\xi\in\{0,b\}$ test that
\[
 X_0+\frac{\min\{(K_0-0.44)/1.0938,\ 1.3758K_0-0.3295\mu\}
                 -t-R_k-\mu G(\xi)}{1+\lambda}-\xi<L .
\]
It suffices to use $0,M$ and the change of slope if in $[0,M]$.
Rounding the square root in $G$ down to eight decimals increases
the expression. All comparisons, including admissibility of
$\lambda$ and positivity of denominators, use rational arithmetic.

\subsection{Applying the test}
The two gaps around $v$ sum to at most $5.6$, so
$0.44+0.0938W\le2.8$ and $m\le W+X+1.8<29$.
Test $L=m-2.8$ for $19\le m\le29$ with both choices for
$x\prec u$ and with $k=0$. This rules out $m\ge19$.
If $E_n$ denotes the event that the first entry is $x$ and the
second is outside the first $n$ labels, then for $n<m$
\begin{equation}\label{op:mark}
   \oPr(E_n)\ge p_m(c-p_m)>0.021,\qquad p_m=c/(m+1.967).
\end{equation}
Indeed the start $xv$ has probability at least $(c-1/\mu)/\mu$
by counting insertions with $x$ first in $Q$, and
$p_m\le1/\mu\le1/W<c/2$.

For $m>n$ and $m\ge9$ the following table gives upper bounds $A$ on $h_n$.
\[
\begin{array}{c|ccc}
 n&7&8&9\\ \hline
 \text{always}&8.65&9.30&\text{---}\\
 x\prec j\ (3\le j\le n)&7.91&8.56&9.26
\end{array}
\]
Here are the details of \texttt{ordinary()} in the checker. Define
\[
 g(h,R)=0.44+0.0938(h-R),\quad
 I(h,R)=(h+0.44-0.0938R)/0.9062,\quad F(j)=s_0 j.
\]
If the mean rank of the last predecessor of $j$ is at most $R$
and $h_{j-1}\ge h$, then $h_j\ge I(h,R)$, and
$h_{j+1}\ge h_j+g(h_j,R)$.
Suppose $h_n\ge A$ and set $L=A+F(m-1-n)$.
In the first row test $L,k=0$ for both cases $x\prec u$
and $x\nprec u$. For the second row, suppose there is a first
$j\in(n,u]$ that is not above $x$. This point has sole predecessor
$y$. Let $J=I(A+F(j-1-n),Y_0)$. If $j=u$ test $J$ in the case
$x\nprec u$. Otherwise test $J+g(J,Y_0)+F(m-j-2)$ with $k=0$
for both cases, including $x\prec u$.

If no such $j$ exists in the second row, every label from $3$ through
$u$ is above $x$. Use $L,k=0$ if $u=n$. For $u>n$, use $L,k=1$
if a point lies strictly between $x$ and $u$. In the remaining case
$D_u\subseteq\{x,y\}$, since every other predecessor would be such
an intermediate point. Its last predecessor has expected rank at most
$X+Y-1\le3.4$. Test $I(A+F(m-2-n),3.4)$ with $k=0$.

\subsection{Four additional prefixes}
The only further estimate used is
\begin{equation}\label{op:special}
                   h_9\le8.63+14\oPr(E_9)
\end{equation}
when $m\ge10$ and the codes $d_4,\ldots,d_9$ are one of
\[
 \begin{array}{rrrrrr}
 7&7&15&63&63&127\\
 7&15&15&31&31&127\\
 7&15&31&31&63&63\\
 7&15&31&63&63&127 .
 \end{array}
\]
The following specifies \texttt{special()} in full. Suppose $h_9\ge
A=8.63+14p_m(c-p_m)$ and put
$L=\max\{m-2.8,A+F(m-10)\}$, a lower bound on $h_u$.
For $10\le j<u$ define
\[
 J_j(R)=I(A+F(j-10),R),\qquad
 L_j(R)=J_j(R)+g(J_j(R),R)+F(m-j-2),
\]
and define $U_j(R)$ by applying $I(\,\cdot\,,Y_0)$ to $J_j(R)$
if $j=u-1$, and to $J_j(R)+g(J_j(R),R)+F(m-j-3)$ otherwise.
Thus if the last predecessor of $j$ has expected rank at most $R$,
$L_j(R)$ is a lower bound on $h_u$, as is $U_j(R)$ if $D_u=\{y\}$.

\begin{enumerate}
\item For $x\prec u$ and $m\ge17$ use $m-2.8,k=0$.
For $x\prec u$ and $m\le16$, test $L,k=3$ when at least three
points lie strictly between $x,u$. This includes $m=10$.
\item If some $j$ in $[10,u-1]$ is not above $x$, take the first.
It has sole predecessor $y$. For $x\prec u$ test $L_j(Y_0),k=0$.
Otherwise use
$\max(L_j(Y_0),\min(U_j(Y_0),2J_j(Y_0)-Y_0))$.
Indeed, either $D_u=\{y\}$ or $u$ has an ancestor with sole
predecessor $y$ and label at least $j$, so the first-successor
bound gives $h_u\ge 2h_j-Y$.
\item Suppose all labels in $[10,u-1]$ are above $x$, and
$x\prec u$ with at most two points strictly between. If $D_u\subseteq[9]$,
its last predecessor has mean rank at most $3.4$ when no such point
exists and at most $6.8$ otherwise. In the latter case the first
possible extra point is $3$, the next $4$ or $5$. A predecessor
among $4,5$ is above the first three. With just $3$ as extra point,
the expected last position is at most $X+Y+h_3-3\le5.1$.
Use $I(A+F(m-11),3.4)$ with $k=0$ or $I(A+F(m-11),6.8)$
with $k=1$, respectively. If $u$ has a predecessor beyond label $9$,
take the first such $j$. Its own predecessors are in $[9]$
and include at most one point above $x$. Test $L_j(5.1),k=0$.
\item In the remaining case $D_u=\{y\}$. If some intervening
$j\in[10,u-1]$ is not above $y$, take the first. Then $D_j=\{x,3\}$
by the four displayed prefixes and the definition of $m$.
Use $U_j(3.65)$.

Otherwise $i=m-2$ is above $y$, including when $i=9$.
Apply \eqref{op:earlier} with pivot $y$, child $u$ and earlier
neighbor $i$. The positive case only uses these incidences, so
$b=s=0,\lambda=1,k=0$ give
\[
 h_i-Y\le (h_u-Y)/2+\mu_u/6-1/6,
 \qquad \mu_u=e(P)/e(P\setminus\{u\}).
\]
As in the first inequality for the later neighbor,
$c\mu_u\le h_v-Y+\oPr(v\obef y)/q$. Indeed $u$ has sole
predecessor $y$, $\oPr(u\obef v)\ge c$, and the conditional
mean remaining rank of $y$ after a prefix avoiding $y$ is at most
$1/q$.
By FKG with the pin at $x$,
\[
 \oPr(v\obef y)\mu
  =\oE_Q\min(T,(Z_y-Z_x)_+)
  \le\oE_P(Z_y-Z_x)_+=Y-1 .
\]
The last equality uses that the first of $x,y$ occupies rank one.
If $S$ is the first successor rank of $y$, with the ceiling
convention, then $q=\oE_P[1/(S-1)]$ by uniform insertion and
$\oE_P S=2Y$. Thus $1/q\le2Y-1$ by Jensen, while $\mu\ge L-X_0$.
Put
\[
 B_0=\frac{(Y_0-1)(2Y_0-1)}{L-X_0},
 \quad V_0=\frac{m+2.8-0.44+0.0938X_0}{1.0938}.
\]
The gap following $v$ implies $h_v\le V_0$. The lower bound
$h_i\ge A+F(m-11)$ now allows the test
$2(A+F(m-11)-(Y_0+V_0+B_0)/4+1/6)$ in the case $x\nprec u$.
\end{enumerate}
In particular item 2 includes $x\prec u$ even if the earlier point $j$
is above $y$ but not above $x$. The checker verifies all 530 tests,
with slack greater than $0.00042$.
This proves \eqref{op:special} by \eqref{op:mark}.

\subsection{Exhaustive insertion certificates}
Let $n$ be the number of true initial labels specified.
Extend the code word by any nonempty ideal of $[n]$. Start with $0,0,1$ followed by $2,3,5,7$,
respectively, as candidates to exclude for the fourth code.
If the fourth code is $1$, the forbidden fifth codes are
$1,9,11,13,15$. This exhausts the unwanted possibilities.

For each certificate row take nonnegative integer coefficients on
$f(i)-C_i$ and $\mathbf1_{\{j\obef i\}}-1/3$ for $i<j$ incomparable,
and optionally on $\eta-\mathbf1_{E_n}$. Their weighted sum has
nonpositive expectation. The defaults are $C_1=1.5$, $C_i=i+1.8$
for $i>1$, and no optional term. Types in \texttt{verify.py} are as follows.
\begin{enumerate}
\item[0.] Use only the defaults.
\item[1.] For $d_4=5$ with no later child through $8$ and no code
$2$ use $C_8=8.65$.
\item[2,6.] For $d_4\in\{3,7\}$ with no later child through $8$,
take $n=8$, $C_8=8.56$ in the absence of code $2$, and $9.30$
otherwise. Type 2 uses $\eta=0.018$. Type 6 uses $\eta=0.021$
and $C_7=7.91$ or $8.634$, respectively, using the gap before $8$
in the second case.
\item[3--5.] Under the same conditions through $8$ but with
$n=9$, keep the bound on $C_8$. Type 3 allows $d_9=1$ and no
optional term. For $d_9\ne1$, take $\eta=0.021$ and use $C_9=9.26$
if no code $2$ occurs. In type 5 use the random cap
$8.63+14\mathbf1_{E_9}$ from \eqref{op:special} instead.
\item[7.] For $d_4\in\{3,7\}$ and $n=7$ with no later child yet,
apply the row only when $d_8\ne1$. Use $\eta=0.021$ and
$C_7=7.91$ in the absence of code $2$, $8.65$ otherwise.
The verifier separately extends by $d_8=1$.
\end{enumerate}
The absence of code $2$ through a given point ensures that all labels
from $3$ through that point lie above $x$, by considering the first
exception. Thus the caps follow from the late-child estimates.

Fix any order of the exterior $P\setminus[n]$. For each $i\le n$
its deadline is the index of its first exterior successor, or one
past the end if none exists. Slot $j$ means just before the $j$th
exterior point, including the final slot. The deadline is the last
allowed slot. Deadlines are nondecreasing along the named order
relations. The smallest is one because both minima are named and
the first exterior point must have a named predecessor. Sort deadlines, breaking ties to form a linear extension
$\sigma$ of $[n]$. Block zero is slot one. Subsequent blocks
$j=1,\ldots,n-1$ have lengths $z_j$ equal to successive deadline
differences. We allow every nonnegative integer vector $z$.

For any named order $\pi$ and allocation of consecutive portions of
$\pi$ of lengths $r_0,\ldots,r_{n-1}$ to the blocks, put
\[
 t_j=\sum_{\ell=0}^j r_\ell,\qquad
 L_j=\max_{1\le k\le j+1}\operatorname{pos}_{\pi}(\sigma(k)).
\]
The deadline condition means $t_j\ge L_j$. The number of allocations
to actual slots is the product over $j\ge1$ of
$B_{r_j}(z_j)=\binom{z_j+r_j-1}{r_j}$, with $B_0=1$.
The indicator of $E_n$ is one exactly when $r_0=1$ and $\pi(1)=1$.
The $k$th of the $r$ entries in block $j>0$ has mean rank
\[
          t_{j-1}+k+1+\sum_{\ell=1}^{j-1}z_\ell+
                                   \frac{k(z_j-1)}{r+1}.
\]
Indeed the $z_j-1$ separating exterior points are distributed uniformly
over the weak compositions into $r+1$ gaps. Empty blocks with positive
occupancy have zero weight. Summing scores with these multiplicities
therefore gives the exact conditional sum as a polynomial.

The verifier groups orders by $L$ and obtains the sums over $L\le t$
by successive partial sums, from the last coordinate to the first.
Increasing coordinates in that order preserves admissibility of the
intermediate vectors. Each $L\le t$ reaches $t$ exactly once. Let
$v_i$ denote the total rank coefficient at position $i$ in this sum.
After counting the rank $i$ itself, the extra contribution from a block
of size $r$ in positions $s+1,\ldots,s+r$ uses
$U=\sum_{i=1}^r v_{s+i}$, $V=\sum_{i=1}^r i v_{s+i}$,
$R=\sum_{i>s+r}v_i$. Its polynomial factor is
\[
 (U-V-rR)B_r(z)+(V+(r+1)R)B_{r+1}(z),
\]
by $zB_r=(r+1)B_{r+1}-rB_r$. The degree is at most $n$.
Use $B_r(z)=\sum_{k=1}^r\binom{r-1}{k-1}\binom zk$ for $r>0$.
A positive constant and all other binomial coefficients nonnegative
certify strict positivity. Otherwise split one variable into zero
and one plus a new nonnegative integer, using Pascal's identity.
Every split covers its full domain.

\[
\begin{array}{c|r|r|r}
\text{fourth code}&\text{rows}&\text{deadline orders}&
 \text{terminal polynomial tests}\\ \hline
 1&152&21714&83423\\
 2&258&21219&116746\\
 3&1076&134010&733390\\
 5&356&22151&508444\\
 7&673&50258&624219\\ \hline
 \text{total}&2515&249352&2066222
\end{array}
\]
All rows pass, so each conditional sum is positive, contradicting
the nonpositive expectation. This proves the opening lemma.
\hfill$\square$

Run \texttt{bash replay.sh} in \texttt{opening/} to reproduce this
calculation and the continuation in Section~10. The script compiles
\texttt{check.cpp} with signed-overflow checks and calls
\texttt{caps.py} and \texttt{verify.py} with assertions enabled. Each row in \texttt{new*.txt} gives $n$, the
$n$ predecessor masks, the type, the rank weights in label order,
then the weights of incomparable pairs sorted by later and then
earlier label, and the optional weight if present. The Python checker
reconstructs the tree, checks the caps and signs, and scales by $3000$.
The C++ checker recomputes the conditional sums with integer arithmetic
and signed 128-bit polynomial coefficients.
\endgroup

\section{A displacement bound from two ideals}
\label{twoideals}

The following improvement to the estimate for mean ranks has no
width hypothesis. We use the pair and ideal estimates in
Sections~\ref{rank:app:span}--\ref{rank:displacement} and the
four-label spacing bound in Section~\ref{min:app:span}.

\medskip
\noindent\textbf{Claim.}
If $\delta(P)\le 1/3$, then, in increasing order of mean rank,
\[
                      D_*=\max_i|h_i-i|\le 1.68775440.
\]

\medskip
\noindent\textbf{Pair bounds.}
Theorem~\ref{rank:geom:main} and Proposition~\ref{rank:imp:main} give $D_*\le 1.79301$ and
$w_i\le(1.79301+0.56)/0.0938<26$. For $u,v$ the waiting
times of any two points, write $d$ for the absolute difference
of their mean ranks. We retain the bound
\[
 g_0(u,v)=\max\{0.6666,\ 0.387+0.0735(u+v),\
                         0.44+0.0938\max(u,v)\}\le d.
\]
Here we refine the lower bound on $d$ using additional choices of
the parameters in Section~\ref{rank:app:wait}.

For an incomparable pair use $\ell\ge1$ as there and put $r=1+1/\ell$,
$q=1/3$. The arguments giving the following estimates use only that
the inversion probability is at most $q$, so this replacement of
the cutoff is valid. In particular,
\[
 d\ge L_0=2.5-q(\ell+2.5+2/\ell),\qquad
 d\ge L_k=k-q\ell r^k\quad(k\ge1).
\]
For $1/2\le\theta<1$, let $s=1-\theta$ and
$0<c\le s(1-\tfrac23\sqrt{2s})\le1/6$.
Write $h=j+b\ge1.95$ with $j$ integral and $0\le b<1$. Set
\[
 G=(\ell+b)r^j+\frac{r^{j-1}}{6\ell}((1-b)^3+rb^3),
 \qquad H=G-c(r^j-1-j/\ell).
\]
The two insertion estimates give $d\ge I+\kappa z$ for either row
of the following display, with $\eta$ a parameter we will use below.
\[
\begin{array}{c|c|c|l}
 z & \eta & \kappa & I\\ \hline
 u+v & 0.0735 & c/\theta &
 h-\{qH-sq(2+(h-1)/\ell)+c(2+2q-q/\ell)\}/\theta\\
 \max(u,v)&0.0938&s& h-s/2-q(G-s)/\theta
\end{array}
\]
The insertion estimates allow all integers $j\ge1$. The coefficients
of the inversion probability in the subtracted expressions, apart
from the factor $1/\theta$, are $H-s(2+(h-1)/\ell)+c(2-1/\ell)$
and $G-s$. Both are positive, since
$H\ge(\ell-c)r^j+c\ge\ell+5j/6$ and
$s(2+(h-1)/\ell)\le 1+j/2$. This justifies using $q=1/3$.

In either case $I$ is concave in $\ell$. To cover large $j$ explicitly,
the coefficient of $1/\ell$ in $H$ is at least
$\binom j2+jb\ge h-1\ge s(h-1)+c$. For $2\le k\le j$ the
coefficient of $\ell^{-k}$ in $H$, divided by $\binom jk$, is at least
\[
 \frac{j-k}{k+1}+b-c+\frac{k}{6j}(1-b)^3\ge0,
\]
using $(1-b)^3\ge 1-3b$ and $(j-k)/(k+1)\ge (j-k)/(6j)$.
The remaining higher coefficients are nonnegative. This proves
the first concavity assertion, and the one for $G$ in the second
row follows directly from its nonnegative expansion and negative
multiplier. Each $L_k$ is concave as well.

Truncate the argument $z$ at $25$, which preserves the lower bounds
because the slopes are nonnegative. On each subinterval $[a,b']$
of $[1,40]$ in the file \texttt{gates.dat}, take its specified $k$
and either row's list of choices of $\theta,h$. The file gives
$1000a,1000b',k$ followed for each row by its list size and the
pairs $10000\theta,20h$. Take
\[
 N=1+\left\lfloor\sqrt{\left\lfloor 2s\,10^{18}\right\rfloor}\right\rfloor,
 \qquad c=s(1-2N/(3\cdot10^9)).
\]
The checker verifies $0<\rho=\eta/\kappa\le1$. For a choice let
\[
 A=\min\{\rho I+(1-\rho)L_k\},\qquad B=\min I,\qquad C=\min L_k
\]
where the minima are over the two endpoints. Thus
$d-\eta z\ge A$, $d\ge B+\kappa z$, and $d\ge C$ by concavity.
At threshold $x=t/20\le z$, $0\le t\le500$, take the best
bounds over choices in
\[
 d-\eta z\ge\max\{A,B+(\kappa-\eta)x\},\qquad
 d\ge\max\{C,B+\kappa x\}.
\]
Take the minimum over subintervals, also including the tail
$\ell\ge40$ where $d\ge0.49+0.0986(40)=4.434$ and
$d-\eta z\ge4.434-25\eta$. In \texttt{check\_g.py} these two
tables are called \texttt{mix} and \texttt{flat}. They are
nondecreasing, as checked directly. All lower bounds on the
coefficients $A,B,C,\kappa$ and subsequent lower bounds are rounded
down to millionths, with $\eta$ and $\eta x$ exact in these units.
The file \texttt{slopes.dat} contains the two \texttt{mix} rows
followed by the two \texttt{flat} rows.

For each row set $t=\lfloor20z\rfloor$ and use both the corresponding
\texttt{mix} entry plus $\eta z$ and the \texttt{flat} entry as
lower bounds. Cap the maximum of these four bounds at $\max(u,v)$
to include comparable pairs, and take the maximum with $g_0$.
The resulting lower bound $g(u,v)$ is nondecreasing in both variables.

\medskip
\noindent\textbf{Taking two cuts.}
Dualize if necessary to take $m$ with $m-h_m=D_*$. Prepend a chain of
length $50$ below the whole poset and shift all original labels,
including $m$, by $50$. This preserves every original displacement and
waiting time and gives displacement zero on the added labels. Thus
we may use at least $45$ preceding labels without a boundary convention.
Write
\[
 t_j=h_m-h_{m-j},\qquad u_j=w_{m-j}\quad (0\le j<m).
\]
We have $t_j-t_{j-1}\ge g(u_{j-1},u_j)$ and
\[
 \max\{0.7j-0.072,j-3.587\}\le t_j\le j
\]
by four-label spacing, the initial bound on $D_*$ and maximality at $m$.

At each cut $l\in\{0,4\}$ use the ideal $[m-l]$ in Section~\ref{rank:displacement}. Write $\lambda_{lj},\Gamma_{lj}$ for the last-place
probability and corresponding truncated sum for label $m-j$, zero
off the maximal points. With $\tau=0.65$ the weighted ideal inequality
at the two cuts gives
\[
 D_*+1\le\tau+l-t_l+\sum_{j=l}^{m-1}F_{lj},\qquad
 F_{lj}=\Gamma_{lj}-\lambda_{lj}(t_j-t_l+\tau).
\]
Indeed, the displacement at $m-l$ is $D_*-l+t_l$.
We take the weighted average with weights $0.9,0.1$ respectively.
At $j=l$ use $F_{ll}\le1-\tau/u_l$. At $j>l$ only a positive
$F_{lj}$ needs consideration. In this case $m-j$ is incomparable
to $m-j+1$ since it is maximal in the ideal. For any
\[
 x\le t_j-t_l,\qquad y\le t_{j-1}-t_l,\qquad v\ge u_j
\]
with $x,y\ge0$, put $A=v-x-\tau$ and $R=y+\tau$.
Write $\lambda=\lambda_{lj}$. Appendix~\ref{hex:rank} gives
\[
 F_{lj}\le\min\{\lambda A,\ 1-\lambda(x+\tau),\
                  0.62-\lambda(R+0.236)\}
\]
and, for each of the nine rows of its offset table,
\[
               F_{lj}\le C_0+\lambda(C_1v-C_2-R).
\]
These formulas hold at our substituted $x,y,v$ because each
right side increases weakly under these substitutions. If $A\le0$
use zero. Otherwise the first three lines give
$\min\{A/v,0.62A/(A+R+0.236)\}$. Also start at the line with
intercept $0.62$ and read the nine rows in reverse order.
At the first strictly positive slope $B$, use the two lines with
this slope and the preceding nonpositive slope $-s'$.
If their intercepts are $c',c''$, respectively, the bound is
$(c's'+c''B)/(s'+B)$ by convex combination. If there is no
positive slope, use the last intercept. Take the minimum of all
bounds obtained. This is \texttt{charge} in \texttt{replay.cpp}.
There is no positive term for $j>44$ since then
$t_j-t_l\ge0.6666(j-l)>26$.

\medskip
\noindent\textbf{Finite calculation.}
The state after step $j$ consists of lower bounds on $u_j,t_j$
and an upper bound on the weighted sum of the $F$ terms so far,
including the correction $0.1(4-t_4)$ one increment at a time.
Cover $[1,26]$ by consecutive intervals, starting at $1$ and,
at lower endpoint $w$, increasing by $0.03+(w-5)_+/333$
rounded down to millionths, with truncation at $26$.
Initialize from each interval $[w,v]$ with state
$(w,0,0.9(1-\tau/v))$.

For $j=1,\ldots,44$, from state $(a,y,Z)$ and interval $[w,v]$
put
\[
 G'=g(a,w),\qquad x=\max\{y+G',0.7j-0.072,j-3.587\}.
\]
Discard if $x>j$ or $x+g(w,1)>j+1$. Otherwise add to $Z$
the following quantities.
\begin{itemize}
\item Add $0.9$ times the charge with $x,y,v$.
\item If $j\le4$, add $0.1(1-G')$, an upper bound for
$0.1(1-t_j+t_{j-1})$.
\item At $j=4$ add $0.1(1-\tau/v)$. At $j>4$ add $0.1$ times
the charge with $x_4,y_4,v$, where
\[
\begin{split}
 y_4&=\max\{y-4,0.7(j-5)-0.072,0.6666(j-5)\},\\
 x_4&=\max\{x-4,y_4+G',0.7(j-4)-0.072\}.
\end{split}
\]
These are lower bounds for the two spans from $m-4$ by $t_4\le4$
and the spacing inequalities.
\end{itemize}
The resulting state uses $w$ for its wait and $x$ rounded down to
a multiple of $0.001$ for its span. A state can be removed whenever
another has both lower bounds no larger and the upper bound at least
as large. Indeed, inductively, for each actual sequence at least
one retained state supplies all three bounds. Its transition using
the next actual wait interval passes the two feasibility tests and
supplies those bounds again, even after any such replacement.

The computation uses millionths for waits and spans, rounding lower
bounds down, and $10^{-8}$ for totals, rounding the two diagonal
contributions up in these units and other charges up to $10^{-5}$
before weighting. The correction is exact for the computed $G'$.
An initial additive constant $8$ is removed at the end so that a
zero total can mark an unused entry. Indeed $G'\le j$ in the first
four accepted transitions, so the total correction is at least
$-0.6$. The largest final total after subtracting $8$ is
$2.03775440$. This proves
\[
                     D_*\le0.65-1+2.03775440=1.68775440.
\]
To reproduce both computations, run \texttt{bash verify.sh} in \texttt{universal/}.

\section{A third child after the fifth code seven, without a width bound}
\label{sec:third-any-width}
Suppose the balance constant is strictly below one third, the only
minima are $1,2$, and the first five codes are $0,0,1,1,7$. Then
only $3,4$ have predecessor set $\{1\}$. This assertion is valid at
every width.

Use the notation of Section 2. Suppose $m$ is the first label after $4$ with
sole predecessor $x=1$. Put $y=2$, $X=h_x$, $Y=h_y$,
$t=1/3$ and $c=2/3$. Uniform insertion gives
$2Y\le h_5\le6.8$ and $2h_3-X\le h_5$. Hence $h_3\le4.15$.
The gap before $3$ yields
\[
 1.0735Y\le 0.9265 h_3+0.0735X-0.387,\qquad Y<3.325.
\]

For $m\ge9$ we use the table
\[
\begin{array}{c|ccc}
\text{upper bound on }h_n\quad(n<m)&7&8&9\\\hline
\text{always}&8.44&9.14&10.00\\
x\prec j\ \text{for all }3\le j\le n&8.05&8.69&9.33
\end{array}
\]
together with
\[
   \Pr(f(x)=1,\ f^{-1}(2)>n)>0.021 .
\]
Here $f^{-1}(2)$ is the label in the second position.

\subsection{The modified comparison}
We detail the numerical tests in \texttt{third/caps.py}. Let $v=m$, $u=m-1$, $z=m+1$ and $\mu=e(P)/e(P\setminus\{v\})$.
Equations~\eqref{op:earlier} and~\eqref{op:later} apply without
change. Their proofs use only $D_v=\{x\}$, the two minima, the
comparison and rank bounds, and $m\ge9$. Neither the number of
earlier children nor $Y\le2.9$ is required for these two equations.
Use $k=0$ in \eqref{op:earlier} throughout.
The two gaps at $m$ again imply $m\le29$.

For a proposed lower bound $h_u\ge L$, use the rational test of
Section~\ref{sec:opening-replay}, with $X_0=1.5,Y_0=3.4$.
If $x\prec u$ use $b=S(v')=0$. Otherwise set $r=2$ if $D_u=\{y\}$
and $r=3$ if $|D_u|\ge2$. With $G_0=L-Y_0$ and $a=c-1/v'$, set
\[
 b=\min\{t^r,t/(1+cG_0)\},\qquad
 S(v')=\min\{(1-a)^r,(1-a)/(1+aG_0/2)\}.
\]
Indeed, for $u$ to precede $x$, at least $r$ positions must be
filled without $x$. All predecessors of $u$ remain in $Q=P\setminus\{v\}$.
First-place monotonicity therefore gives the two powers, and the
other terms follow as in the earlier test. The parameter called
\texttt{k} in this script encodes $r$ or zero for $x\prec u$.
Use $\lambda=d(b)/t^2$. As before take
\[
 v_0=L-X_0+0.6666,\qquad
 v_1=\max\{v_0,2(L-X_0)(1-S(v_0))\},\qquad s=S(v_1).
\]
The interval for $\mu$ may now be restricted to
$[v_1,(m+1.967)/c]$, with an empty interval giving
an immediate contradiction. Test both endpoints and the change
of slope if it lies in this interval.

For each entry $A$ in the table assume $h_n\ge A$.
Put $F(j)=0.6666j$ and define
\begin{align*}
 L_0&=\max\{m-2.8,A+F(m-1-n)\},\\
 I(h)&=(h+0.44-0.0938Y_0)/0.9062,\qquad
 g(h)=0.44+0.0938(h-Y_0).
\end{align*}
When $x\prec u$ test $L=L_0$. When $x\nprec u$, in the first row
test $L=L_0$ except that if $u>n$ and $r=2$ we can increase $L$
to at least $I(A+F(m-2-n))$ using the incoming gap at $u$.
In the second row there is a first label $j\in(n,u]$ not above $x$,
and $D_j=\{y\}$. Set $J=I(A+F(j-1-n))$. Use
\[
 L=\begin{cases}
 \max\{L_0,J\}, & j=u \quad (r=2),\\
 \max\{L_0,J+g(J)+F(m-j-2)\}, & j<u \quad (r=2,3).
 \end{cases}
\]
These follow from the incoming and outgoing gaps at $j$.

The $1450$ rational tests prove the table. For $19\le m\le29$ apply the same comparison with
$L=m-2.8$ and each of the three alternatives for $u=m-1$, namely
$x\prec u$, $D_u=\{y\}$, and $x\nprec u$ with $|D_u|\ge2$.
These $33$ tests contradict displacement. The combined $1483$
comparisons in \texttt{caps.py} have slack greater than $0.0221$
when the interval is nonempty. As $m\le18$,
\[
   \frac{c}{18+1.967}\le p=\mu^{-1}\le(m-1.8-1.5)^{-1}<c/2.
\]
The probability of starting with $x,m$ is at least
$p(c-p)>0.021$ by the insertion argument of Section 2.

The file \texttt{third/cert.txt} lists the certificates for the exhaustive calculation.
Start with $0,0,1,1,7$ and adjoin every nonempty predecessor ideal
at each step. There is no test of prefix width.
A row contains the length $n$, the $n$ codes, a parameter
$\eta\in\{0,21\}$, and nonnegative integer weights in the order
of Section 2. The nonzero parameter imposes $m\ge9$ and $m>n$.
The verifier checks that no further child occurs in the prefix
in such a row. For $n=7$ it also visits the additional branch
$d_8=1$ separately. For $n\ge8$ the condition on the prefix
already ensures $m\ge9$. The extra score for $\eta=21$ is
$0.021-\mathbf1_{\{f(x)=1,\ f^{-1}(2)>n\}}$.

The initial mean-rank caps are $1.5,3.325,4.15,5.8$ and
$i+1.8$ thereafter. If $\eta=21$, use the table at all applicable
indices, testing absence of code $2$ through that index for the
second row. Apply the following updates for $j=n,\ldots,2$,
rounding upwards to thousandths. Use
$C_{j-1}\gets\min(C_{j-1},C_j-0.666)$ and for $i\prec j$
use $C_i\gets\min(C_i,C_j-1)$. When $D_i$ is empty or a singleton,
also use $C_i\gets\min(C_i,(C_j+R_i)/2)$, where $R_i$ is zero or
the corresponding predecessor cap. This follows by uniform insertion.

The same insertion polynomial identities as in Section 2 apply.
The integer checker \texttt{third/check.cpp} runs with the flag
set to zero, so it imposes no restriction on the deadline orders.
Section~\ref{gated} proves the optional two-neighbor test.
The counts are
\[
\begin{array}{c|rr}
n\backslash\eta&0&21\\\hline
7&31&114\\
8&139&452\\
9&10&226
\end{array}
\]
All $972$ rows have positive conditional sums, contradicting
nonpositive expectation and proving the assertion.

Once the third child is excluded, we adjoin every predecessor ideal
with code greater than one. The scores in \texttt{insert/out7} and
\texttt{insert/out8} leave $205$ words of length eight, listed in
\texttt{insert/left8}. Section~\ref{lastpart} continues the calculation
from these words.

\section{The case with no code 2 or 3}\label{bzero}
\begingroup
\def\E{\mathbb E}
\def\Pp{\mathbb P}
\def\bfL{\mathrel{\triangleleft}}
\def\ind{\mathbf1}
\def\setminusP{\smallsetminus}
\def\de{\delta}
\def\pos#1{(#1)_+}
Let $f$ be a uniform random linear extension of a finite poset $P$,
and write $i\bfL j$ for $f(i)<f(j)$. Label by increasing mean rank
$h_i=\E f(i)$, starting at one. Let $D_i$ be the set of strict
predecessors of $i$, $d_i=\sum_{j\in D_i}2^{j-1}$,
$F_k=\min(P\setminusP[k])$, and $d=\#\{i:d_i=1\}$.
A child means a point of code $1$. For any subset $A$,
$e(A)$ counts the linear extensions of the induced poset on $A$.

\medskip
\noindent\textbf{Proposition.}
Suppose $F_0=\{1,2\}$, $d_3=d_4=1$, $d_5\ne1$, and neither
code $2$ nor code $3$ occurs. Then some pair has both comparison
probabilities in $[1/3,2/3]$. This conclusion has no width restriction.

\smallskip
We work with an initial segment of the labels and bound the
probability that the next point lies outside it. This avoids any
bound on the size of $F_4$.

\subsection{Initial bounds}
Assume a strict counterexample. The rank estimates in
Appendix~\ref{hex:rank} give
\[
  \Pp(j\bfL i)<1/3\quad(i<j),\qquad
  |h_i-i|\le1.794,\qquad h_{i+1}-h_i\ge0.6666 .
\]
Let $a_i$ denote the probability that $i$ appears immediately after
its last predecessor, with rank zero used for the empty set.
Two general facts used below follow from uniform insertion and
positive association. The expected rank of the first successor of
$i$ is $2h_i-\E\max_{j\prec i}f(j)$, taking the last predecessor
rank to be zero when necessary and the first successor rank to be
$|P|+1$ if there is none. Indeed, condition on the order without
$i$ and average over its consecutive legal slots. Deleting an ideal
decreases all remaining mean ranks weakly and increases the first
probability of any remaining minimum weakly. For example, use the
exponential order cone with ceiling $R$ and density proportional
to $e^{-R}$. Its regions for distinct linear extensions have equal
mass and all spacings are independent mean-one exponentials.
Reinserting an ideal weights the remaining law by an increasing
volume. For two minima the factor of increase in the first probability
upon deleting the other is $\E(AB)/(\E A\,\E B)$, where $A,B$ are
their insertion lengths in the law after removing both.
These facts follow by FKG since the cone is closed under coordinatewise
minimum and maximum and its weight is log-modular.

We may append an arbitrarily long chain above the whole order.
The original ranks and probabilities do not change. This allows a next
label or an exterior point whenever required. Every point except
$1,2$ lies above $1$ and is either a child or above a child. Thus
$F_2$ consists precisely of the children and $h_1\le 4/3$ since
only $2$ can precede $1$. 

Take a uniform list of $Q=P\setminusP[2]$.
Let $T$ be the first rank in this list of a successor of $2$, or
the ceiling, and $N=1+\E_Q T$. Prepend $1$ and insert $2$ in any of
$T+1$ slots. Thus $2h_2-1=\E_Q[(T+1)^2]/N\ge N$.
For a child $c$ let $x$ be its first probability in $Q$.
Conditional on starting with $c$, the number of insertions putting
$c$ immediately after $1$ is $T$. Otherwise it is zero. Moreover,
if the list starts with $c$ the other original minima of $Q$ are
still available with total first probability at least $1-x$.
Every child is incomparable to $2$, so $T\ge2$ always and $T\ge3$
if the first two points are children. Hence
\begin{equation}\label{bz:li}
       N a_c \ge x(3-x), \qquad
       \Pp(\text{start with }1,c)=a_c-x/N.
\end{equation}

\subsection{A rank estimate for a later child}
We first bound the mean rank of an earlier point in terms of the
mean ranks of a child and a later point above its parent.

Let $y$ have a greatest predecessor $z$. Take $x<y$ incomparable to
$y$ with $z\prec x$, and a label $v>y$ with $z\prec v$, using the
ceiling when needed. Write
\[
 H=h_x-h_z,\quad W=h_y-h_z,\quad C=h_v-h_z,\quad
 \mu=e(P)/e(P\setminusP\{y\})=1/a_y ,
\]
where $e$ counts linear extensions. We claim
\begin{equation}\label{bz:neigh}
 5H+4/3\le4W,\qquad 2H\le W-1/3+\mu/3,\qquad
 \mu\le3C/2,\qquad H\le0.690 C-1/6 .
\end{equation}
Use the exponential cone of $P\setminusP\{y\}$, translate $z$ to zero
and allow the floor and ceiling to move. Write $\mathbb P_0$ and
$\mathbb E_0$ for its probability and expectation. Put $D=Z_x-Z_z$ and let $A$ be the time from $z$ to
the earliest successor of $y$. Reinsertion weights this law by
$A/\mu$ and $\mathbb E_0 A^2=2\mu W$. Set
$p=\Pp(y\bfL x)$, $b=\mathbb E_0D$, $\alpha=\mathbb P_0(D<A)$.
We have $\mathbb E_0\min(D,A)=p\mu$ and
\[
 H\le p(\mu+b),\qquad b\le p\mu/\alpha .
\]
Indeed, given $A,D>t$, the law of $(A-t,D-t)$ is stochastically
dominated by the original law of $(A,D)$. Translate by $-t$.
The new cone has $z$ pinned at $-t$, with $x$ and all successors
of $y$ positive. Raising the pin to zero increases every increasing
observable of the other coordinates by FKG, which applies to the
two choices of pin with counting measure. Integrating
$(A+D-2t)\ind_{\{A,D>t\}}$ in $t$ gives $AD$ and proves the first
bound. Under the same conditioning the additional restriction
$A\le t+s$ is decreasing, so the conditional mean of $D-t$ is
still at most $b$. Multiply by the probability of the joint event,
integrate in $t$, divide by $s$ and let $s\downarrow0$. Dominated
convergence gives $\mathbb E_0(D-A)_+\le b(1-\alpha)$, as needed.

For the integer difference $f(y)-f(x)$ each positive mass is
at most $\alpha/\mu$, its mass at $1$, by inserting $y$ in the
list with $y$ removed. The contribution to the mean from positive
distances is therefore at least
$(1-p)^2\mu/(2\alpha)+(1-p)/2$, by filling the smallest distances
first. The negative distances have mass $\alpha/\mu$ at $-1$
by interchange. Their magnitudes conditional on the negative side
have nondecreasing hazard by the Kahn--Saks log-concavity theorem.
Thus their contribution in absolute value is at most $p^2\mu/\alpha$.
It follows that
\[
 W-H\ge 1/3+\mu/(9\alpha),\qquad
 H\le\mu/3+\mu/(9\alpha)\le 4\mu/(9\alpha).
\]
These give the first two inequalities in \eqref{bz:neigh}.

Put $B=Z_v-Z_z$ and $R=(A-B)_+$. Write
$p'=\mathbb E_0 R/\mu=\Pp(v\bfL y)\le1/3$.
FKG gives $C=\mathbb E_0(AB)/\mu\ge\mathbb E_0B\ge(1-p')\mu$.
If $p'=0$, then $2W\le C$ and $\mu\le C$, which imply \eqref{bz:neigh}.
Otherwise put $r=1/\mathbb P_0(A>B)$.
The survival of $A-B$ is log-concave by Pr\'ekopa's theorem.
Its tangent exponential bound at zero gives
\[
 \mathbb E_0(B-A)_+\ge p'\mu(1-r+r\log r).
\]
In detail, for $r>1$ the survival is bounded by
$\min(1,e^{-\lambda t}/r)$ for a positive $\lambda$. Integrating
on the two sides of zero bounds $\mathbb E_0 R$ above by
$1/(r\lambda)$ and $\mathbb E_0(B-A)_+$ below by
$(1/r-1+\log r)/\lambda$. The case $r=1$ is immediate.
Consequently for $u=1.6$,
\[
 C\ge\mu(1-p'r+p'r\log r)\ge\mu(1-p'u+p'r\log u).
\]
The conditional mean of $R$ given $B=s$ is decreasing in $s$.
Indeed, pin $v$ at zero and $z$ at $-s$ and apply FKG to the two
choices of the latter pin as above. Thus
$\mathbb E_0(BR)\le Cp'\mu$. Conditional on $R>0$ its survival
is log-concave. Integrating the submultiplicative bound for this
survival gives $\mathbb E_0 R^2\le 2r(p'\mu)^2$. Hence
\[
 2\mu W=\mathbb E_0 A^2
 \le\mathbb E_0(AB+BR+R^2)
 \le (1+p')C\mu+2r(p'\mu)^2 .
\]
Eliminating $p'r\mu$ gives
\[
 W\le (1+p')C/2+p'\big(C-\mu(1-p'u)\big)/\log u .
\]
The right side is increasing as $p'$ is raised to $1/3$, since
$C\ge(1-p')\mu$ and $u=1.6$. This gives
\[
 W\le (2/3+1/(3\log u))C-(1-u/3)\mu/(3\log u).
\]
Combine with $2H\le W-1/3+\mu/3$ and $\mu\le3C/2$ to get
$H\le(7/12+0.05/\log u)C-1/6$. The bound
$\log(1.6)>0.4700$ follows by taking four terms in the positive
series $2\sum_{i\ge0}(3/13)^{2i+1}/(2i+1)$.
This proves \eqref{bz:neigh}.

For a child with label $m\ge4$, use $z=1,x=m-1,v=m+1$.
Then
\[
 m-2.794\le h_{m-1}\le0.690(m+2.794)+0.310(4/3)-1/6
 <0.691m+2.180 .
\]
In particular $m\le16$ and, for every $i<m$,
$h_i\le3.250+0.667i$ by subtracting $0.666(m-1-i)$.
Also $\mu\le1.5(16+1.794)=26.691$.
If $s\ge4$ and a prefix $[s]$ misses a child $c$, the probability of starting
with $1$ and a point outside $[s]$ is at least $0.023$. Indeed
the probability of starting $1,c$ is $a_c-x/N$ by insertion.
Equation \eqref{bz:li} gives $N a_c\ge x(3-x)$.
If $x\le0.4$, this gives at least $(8/13)/26.691>0.023$.
Otherwise $T\ge2$ gives $a_c\ge2x/N$, so
$a_c-x/N\ge x/N>0.4/(2h_2-1)$, which suffices since $h_2\le3.794$.

\subsection{Two children and the first probabilities after them}
Suppose $d=2$ and $d_3=d_4=1$. For an ideal $J$, let
$W_J=e(P\setminusP J)/e(P)$ denote the probability of any one
specified ordering of $J$ as a prefix. Use masks as subscripts.
We prove
\begin{equation}\label{bz:run}
      3W_{13}\le W_7,\qquad 4W_{13}\le3W_{11} .
\end{equation}

Take a uniform list of $S=P\setminusP[4]$. Let $U,V,L$ count
the initial strings of points not above $4,3,2$ respectively, and
write $u,v,l$ for their means. Every point of $S$ is above at least
one of $3,4$, so $UV=0$. Set $\alpha=\Pp(U>0)$ and $\beta=\Pp(V>0)$.
The continuation probability of either run is bounded above by its
initial probability, by keeping all original minima outside that run
available. Hence
\[
 u\le\alpha/(1-\alpha),\qquad v\le\beta/(1-\beta),
 \qquad \alpha+\beta\le1 .
\]
Initially interpret any infinite upper bound in the extended sense.
In particular $uv\le1$.

Let $F$ count all completions of the list to $P$, $G$ those with
$3\bfL2$, and $H'$ those with $4\bfL3$. Put
$A=\min(U,L), B=\min(V,L)$. Counting the possible insertions gives
\begin{align*}
 F&=8+3(U+V)+2L+(U+V)L+A+B,\\
 G&=3+U+2L+UL+A+BL-\tfrac12B(B-1),\\
 H'&=4+3V+L+VL+B .
\end{align*}
Indeed, start the list of $Q$ with $3$ and insert $4$ after
$j$ entries of $S$ for $0\le j\le U$, or start with $4$ and
insert $3$ after $j$ entries for $0\le j\le V$. Then
$T=L+2+\ind_{\{j\le L\}}$ and there are $T+1$ completions,
with $T-1$ and $\pos{T-j-2}$ choices respectively for $G$.

Both $3\E H'-\E F$ and $3\E G-\E F$ are negative by the
strict comparison bounds. Since
\[
 3H'-F+(3G-F)/2
 = 9/2+9V/2+3L-3U+
 \tfrac32\big(VL+B+BL-B(B-1)/2\big)
\]
and the bracket is nonnegative, $u>3/2+3v/2+l$. Next
\[
 3G-F=1-3V+4L+2UL+2A+J,\qquad
 J=-VL+3BL-\tfrac32 B(B-1)-B.
\]
Here $J\ge0$ if $V<L$ and
$J=L(L+1)/2-L(V-L)$ otherwise. If $V>L$, expose the first
$L+1$ entries. The expected remaining length of the $V$ run is
at most $\beta/(1-\beta)\le1/u$. Thus the conditional expected
value of $J$ there is at least
$L(L+1)/2-L(1+1/u)\ge-L/u$. It follows that $\E J\ge-l/u$,
so $3v>1+(4-1/u)l>1+(10/3)l$ when $l>0$, and $3v>1$
always. These inequalities and $uv\le1$ give $l<0.11$.
Indeed at $l=0.11$ the lower bounds already have product greater
than one. Also $u>2$.

We can now show $\E J\ge0$. On $V\ge L$, condition on the first
$L$ entries in both runs and on the next entry being above $2$
unless the list has ended. The original minima contributing to
$\alpha$ that are above $2$ all remain. They have combined probability
at least $\alpha-l>2/3-0.11$ and each stops $V$. Conditioning on a
successor of $2$ can only increase their total probability.
Thus the conditional expected value of $V-L$ is at most
$(1-2/3+0.11)(1+1/u)<1$, as required.
Consequently
\[
     3v>1+4l,\qquad u>2+3l,\qquad l<1/12 .
\]
Since $W_7=(1+u)W_{15}$, $W_{11}=(1+v)W_{15}$ and
$W_{13}=(1+l)W_{15}$ by inserting a single point, this proves
both inequalities of \eqref{bz:run}. 

For an ideal $J$ of the first $s$ labels let $\lambda_J$ denote the
probability of one specified order of $J$ followed by an exterior
point. Writing $J+i=J\cup\{i\}$, we have
\begin{equation}\label{bz:exterior}
  \lambda_J=W_J-\sum_{i\in [s]\setminusP J,\ D_i\subseteq J}W_{J+i}.
\end{equation}
The original minima of $S$ not above $3$ have code $9$ or $11$.
Their total first probability is
\[
 \beta\ge\frac{v}{1+v}>\frac{1+4l}{4+4l}\ge1/4.
\]
Those of code $9$ are not above $2$, so their total first probability
is at most $l$. Thus the group of code $11$ alone has total first
probability at least $(1+4l)/(4+4l)-l>0.223$ on $0\le l<1/12$.
For either group let $A$ be the labels in that group among $[s]$,
and let $q$ be $1/4$ or $0.223$, respectively. By first-probability
monotonicity, for every named ideal $J$ containing $[4]$ and avoiding $A$,
\begin{equation}\label{bz:retain}
         q W_J - \lambda_J -\sum_{i\in A} W_{J+i} \le 0 .
\end{equation}
Indeed every original minimum in the group is still available after
deleting $J$. Unnamed members contribute to $\lambda_J$.

\subsection{Initial scores}
Start with the codes $0,0,1,1$ and counts $d\in\{2,\ldots,10\}$.
Here $10$ represents all $d\ge10$ since this first stage ends at
label nine. At each step append any nonempty ideal of the preceding
prefix except masks $2,3$, also excluding mask $1$ at the fifth
label. Delete total counts smaller than the number of children
already present. Set aside the single case
\begin{equation}\label{bz:exception}
        (0,0,1,1,7,7,23),\qquad d=2 .
\end{equation}
For a prefix of length $s$ with $j$ children the three tests
$0,1,2$ apply respectively to all counts, to $d=j$, and
to $d>j$. A successful test removes all counts in its scope.
The verification gives the following numbers of distinct prefixes
with a nonempty set of counts after setting aside \eqref{bz:exception}.
\[
\begin{array}{rrr}
\toprule
s&\text{Tested}&\text{Survive}\\
\midrule
5&6&2\\
6&20&7\\
7&86&11\\
8&175&9\\
9&188&0\\
\bottomrule
\end{array}
\]

For each test take a nonnegative integer combination of
$f(i)-C_i$ and
$\ind_{\{j\bfL i\}}-1/3$ for $i<j$ incomparable, with upper
bounds $C_i$ on $h_i$. Initially use $C_1=1.334$ and
$C_i=i+1.794$ otherwise. For test 2 also use $3.250+0.667i$
at labels $i\ge3$, by the existence of a later child.
Visit $j=s,\ldots,3$ in decreasing order. Decrease $C_{j-1}$
using $C_j-0.666$, and also $0.691j+2.180$ if $j\ge4$ is a
child. For each predecessor $i$ of $j$ that is $2$ or a child
use respectively $C_j/2$ or $(C_j+1.334)/2$, rounded upwards
to thousandths, by the first-successor identity. In test 2 also
allow $0.023-\ind_{\{f(1)=1,\ f^{-1}(2)\notin[s]\}}$.

In the two tests of type 1 with prefix $0,0,1,1,7,7,11,23$
and ninth code $23$ or $75$, add the two terms
$3\ind_{134}-\ind_{123}$ and $4\ind_{134}-3\ind_{124}$,
where a subscript denotes an exact beginning of the list.
They have nonpositive means by \eqref{bz:run}.
For ninth code $23$, also allow $5f(8)-4f(9)-f(5)+4/3$.
Its mean is nonpositive by the first inequality of \eqref{bz:neigh}
with $z=5,x=8,y=9$, which does not require a later neighbor.
Thus every score has nonpositive expectation.
Each line in \texttt{initial.txt} lists $s$, the test, the codes,
the rank weights, the inversion weights in increasing order of
$j$ and then $i$, and the indicated extra weights when applicable.
A final extra weight of zero is used for ninth code $75$.

\subsection{Continuation scores}
For \eqref{bz:exception} continue by appending any ideal of the
prefix with mask greater than three. This is exhaustive because all
children are already named and the codes $0,2,3$ are excluded.
At a tested prefix we use nonnegative integer combinations of
rank, inversion and probability bounds. An unclosed prefix is
extended by one more label.
\[
\begin{array}{rrrr}
\toprule
s&\text{Tested}&\text{Closed}&\text{Survive}\\
\midrule
8&16&7&9\\
9&190&169&21\\
10&558&555&3\\
11&89&89&0\\
\bottomrule
\end{array}
\]

For the rank bounds start with $C_1=1.334$ and $C_i=i+1.794$
otherwise. On the single prefix
$(0,0,1,1,7,7,23,11,119,119)$ use the improved displacement
bound from Section~\ref{twoideals} at labels $8,9,10$,
so $C_i=i+1.688$ there. Process labels $j=s,\ldots,3$ in turn. Lower $C_{j-1}$
using $C_j-0.6666$. For each $i\prec j$ use $C_j-1$ at $i$,
and also $C_j/2$ for minima or $(C_j+1.334)/2$ for children.
All these reductions follow from the gap inequalities or the
first-successor identity.

In \texttt{post.txt} each line is a JSON pair consisting of the
prefix and the list of its nonzero weights. Within the list a
term has the name in the first position, the weight in the last,
and the parameters in between.
\[
\begin{array}{ll}
\toprule
\text{Name and parameters}&\text{Term in expectation}\\
\midrule
\texttt{rank},j & h_j-C_j\\
\texttt{inv},j,i & \Pp(j\bfL i)-1/3\\
\texttt{u} & 3W_{11}/2+W_{13}-W_7\\
\texttt{v} & 4W_{13}-3W_{11}\\
\texttt{l} & 12W_{13}-13W_{15}\\
\texttt{V},J & \text{left side of \eqref{bz:retain} for codes }9,11\\
\texttt{11},J & \text{left side of \eqref{bz:retain} for code }11\\
\bottomrule
\end{array}
\]
The three run terms are $W_{15}$ times
$3/2+3v/2+l-u$, $1+4l-3v$ and $12l-1$, respectively.
By the preceding estimates every score has nonpositive expectation.

\subsection{Checking each exterior order}
Fix a linear extension of the exterior $P\setminusP[s]$. A named
point's deadline is the number of exterior points before its first
exterior successor, or the exterior size if it has none. Its slot
is the number of exterior points preceding it. A merged list is
legal exactly when its named sublist is a linear extension and all
slots respect the deadlines. In this section alone, slots and
deadlines start at zero. Adding one recovers the convention of
Sections~2 and~6.

The points with deadline zero form an ideal containing the mask $1$.
In initial test 1 all children are named, so the zero ideal contains
$1$ and some child. In the continuation this means it contains mask
$5$ or mask $9$. In all cases call these required alternatives the
starting ideals. Sort the deadlines in a linear extension $\sigma$
of the prefix, putting one suitable starting ideal first, in
increasing numerical order. This is possible by breaking ties among
the zero deadlines. Test every such $\sigma$ with its first $b$
deadlines constrained to zero, where $b$ is the size of its chosen
starting ideal.

Write $z_1,\ldots,z_{s-1}$ for successive differences in the
ordered deadlines. Block zero consists of the single slot at
the start. Block $j>0$ consists of the next $z_j$ slots.
For each linear extension $\pi$ of the named points let $r_j$
be the number assigned to block $j$ and let $t_j=\sum_{a\le j}r_a$.
An assignment is allowed exactly when
\[
 t_j\ge\max_{1\le i\le j+1}\operatorname{pos}_{\pi}(\sigma(i)),
                         \qquad 0\le j<s .
\]
In particular $r_0\ge b$, and $r_j=0$ for $0<j<b$. Each block $j>0$ contributes
$B_{r_j}(z_j)=\binom{z_j+r_j-1}{r_j}$ choices, with $B_0=1$.
This counts weakly increasing slots. The $a$th assigned point in
a nonempty block $j$ acquires beyond its rank in $\pi$ the mean
increment
\[
      1+\sum_{0<i<j}z_i+\frac{a(z_j-1)}{r_j+1}.
\]
Indeed the $r_j+1$ gaps surrounding the chosen slots form a
uniform weak composition of $z_j-1$. Empty blocks with assigned
points have zero weight. The extra events depend only on $\pi$
and $r_0$, since precisely $r_0$ points precede the first exterior
point. For each $W_J$ use the indicator of the increasing numerical
order of $J$ as an exact prefix. This representative has the
required expectation, even though other orders of $J$ would give a
different conditional score. Replace $\lambda_J$ using
\eqref{bz:exterior} before making this substitution.

Sum the scores over all allowed assignments and $\pi$, multiplying
by $3000$ for the initial tests or $30000$ for the continuation. For clarity, if $U,V$
are the sum of the scaled rank weights in block $j$ and their sum
weighted by their within-block positions, and $R$ the sum in later
blocks, the part involving block $j$ contributes
\[
 (U-V-r_jR)B_{r_j}(z_j)+(V+(r_j+1)R)B_{r_j+1}(z_j)
\]
times the other blocks' counting factors, in addition to the
score computed using the ranks in $\pi$. This follows from
$zB_r=(r+1)B_{r+1}-rB_r$.
The implementation groups orders by the running maxima on the
right side of the assignment condition. To sum all groups with
maxima at most $t_j$, increase the cumulative counts from right to
left, taking prefix sums along each coordinate. There is exactly
one such sequence from each allowed running maximum vector to
the target.

To identify the tail sums used in \texttt{complete.cpp}, let
$c_k$ be the rank weight in position $k$ of $\pi$, and
$G_t=\sum_{k>t}(k-t)c_k$. Summing $U-V-r_jR$ over the blocks gives
$-G_{r_0+1}$. For a block starting after $p$ points and ending
at $t_j$, the other coefficient $V+(r_j+1)R$ equals
$G_p-G_{t_j+1}$.

Expand the resulting integer polynomial in the product basis
of $\binom{z_j}{a}$ using
$B_r(z)=\sum_{a=1}^r\binom{r-1}{a-1}\binom za$ for $r>0$.
The program either splits an active variable into zero and one plus
a new nonnegative integer, using Pascal's identity for the latter
substitution, or verifies positivity directly. A terminal test
requires a positive constant and nonnegative remaining coefficients
after any cancellations. A cancellation pays for a negative term
with neighboring positive terms using
\[
 \binom{z}{r}\le
 \frac{r+1}{2k}\binom{z}{r+1}
 +\frac{k+1}{2r}\binom{z}{r-1},\qquad r,k\ge1 .
\]
For $z\ge r$ this follows from
$(z-r-k)(z-r-k+1)\ge0$, and otherwise the left side vanishes.
The cost of each payment is rounded up to an integer. The program
reserves at least one unit of the constant at every cancellation.

The integer implementation bounds the absolute sum in each row
by the number of named extensions times the absolute coefficient sum,
with rank coefficients first multiplied by $s$. It checks that twice
this bound fits in a signed 64-bit integer. This covers the two tail
sums as well as the base scores including the prefix indicators.
For $s\le11$ there are fewer than $2^{22}$ occupancies by counting
all weak compositions, each contributing at most twelve such terms.
The binomial expansion increases the sum of absolute coefficients by
at most $2^{12}$. The resulting integers fit into signed 128-bit
arithmetic. Shifts are checked for overflow and undone in reverse
order. The cancellation test limits the magnitudes used in payments
to $2^{109}$ and the chosen integer $k$ to $2^{14}$.

Run \texttt{bash run.sh} in \texttt{bzero/}.
The initial tests check $60\,529$ deadline orders and
$112\,601$ terminal nodes with maximum depth $54$.
The continuation checks $329\,304$ deadline orders and
$716\,171$ terminal nodes with maximum depth $69$.
The positive conditional sums for all fixed exterior orders force a
positive overall expectation, a contradiction at every closed
prefix. The two tables exhaust the possibilities, proving the
proposition.
\endgroup

\section{Conditional insertion with prescribed first blocks}\label{gated}
As in Section~2 all inequalities are written as random variables of
nonpositive mean. Score weights are nonnegative integers. For example,
$h_i\le A+\lambda\pr(E)$ gives the score $f(i)-A-\lambda\mathbf1_E$.
The individual rank coefficients may be signed, since the conditional
sums in Section~2 are polynomial identities.

Return to the one-based slots and deadlines of Section~2.
Fix any extension of the exterior $P\setminus[n]$. All legal insertions
are equally likely under this conditioning. The predecessors of the
first exterior point are exactly the named points with deadline one.
A \emph{gate} is an ideal required to be contained in this tied block,
with a choice among the specified gates. Its points can be placed
first in increasing label order when sorting deadlines. Thus we may test all deadline permutations starting with an increasing
gate, setting the differences inside it to zero. If several initial
segments of one permutation are gates, a tie on the shortest includes
all the longer ties as specializations.

For a nonempty named set $A$ write
\[
 E_n(A)=\{\text{the first exterior point precedes the last point of }A\}.
\]
For named order $\pi$ and initial block of size $r_0$, the indicator
is $\mathbf 1_{\{r_0<\max_{i\in A}\operatorname{pos}_\pi(i)\}}$.
These counts for each $r_0$ can be grouped by the same partial sums
as the rank terms.

\subsection*{Implementation of the positivity test}
For the rank coefficient $v_i$ at named position $i$ set
$T(s)=\sum_{i>s}(i-s)v_i$. In the notation of Section~2, for a block
of size $r$ after $s$ named positions, the coefficient on $B_{r+1}$
is $T(s)-T(s+r+1)$ and the correction to the coefficient on $B_r$
is $T(s+r+1)-T(s+1)$. These corrections telescope to $-T(r_0+1)$.
This explains the suffix sums in the implementations.

One additional test can save subdivisions. For integers $z\ge0$, $r,k\ge1$,
\[
 \binom zr\le\frac{r+1}{2k}\binom z{r+1}
                    +\frac{k+1}{2r}\binom z{r-1}.
\]
For $z\ge r$ this reduces to $(z-r-k)(z-r-k+1)\ge0$.
Thus a negative coefficient can be paid for using the adjacent
positive coefficients. The checker deducts both costs, rounded up,
reserves a strictly positive constant and requires that all negative
terms be covered. If this fails it uses subdivision.

\section{Estimates from the first two minima}
Assume a strict counterexample whose only minima are $1,2$, with
$3,4$ the only elements having predecessor set $\{1\}$. Let
$M=M(\{1,2\})=h_1+h_2-1$. The following are strict upper bounds.
\[
\begin{array}{c|cc}
\text{additional hypothesis}&h_2&M\\\hline
\text{none}&2.95&3.36\\
D_5=\{1,2,3\}&2.80&3.20\\
D_5=D_6=\{1,2,3\}&2.75&3.15
\end{array}
\]
Write $p_i(J)$ for the probability of $i$ first in a uniform extension
of $P\setminus J$. These probabilities are nondecreasing on enlarging
the deleted ideal as long as $i$ remains. Set
\begin{align*}
 r&=p_1(\varnothing),&
 (u,v,w)&=(p_2,p_3,p_4)(\{1\}),&
 (v',w')&=(p_3,p_4)(\{1,2\}),\\
 e&=1-v'-w',&
 s&=p_4(\{1,3\}),&
 t&=p_3(\{1,4\}).
\end{align*}
Thus $u+v+w=1$, $r>2/3$, $u\ge 1-r$,
$v'\ge v$, $w'\ge w$, $s\ge w$ and $t\ge v$.
Interchanging two consecutive incomparable entries in a prefix gives
\[
 p_1(\{2\})=ru/(1-r),\quad
 p_2(\{1,3\})=uv'/v,\quad p_2(\{1,4\})=uw'/w,\quad vs=wt .
\]
In particular $u\le (1-r)/r$ and
$e\ge 1-ru/(1-r)$, since every available alternative to $1$ after
deleting $2$ is still available after deleting both. The probability
masses of elements with predecessor sets $\{1,3\}$ and $\{1,4\}$
immediately after the respective deletions are
\[
 k_3=1-uv'/v-s,\qquad k_4=1-uw'/w-t.
\]
Let $q=1/3$. Each of the following inequalities counts disjoint prefixes
or families of extensions.
\begin{align}
 q&>rw+(1-r+ru+2rue)w',\label{st43}\\
 q&>rv\big(1+s(1+k_4)\big)
    \ge rv\big(1+w(1+u+w)-uw'\big).\label{st32}
\end{align}
For \eqref{st43}, count extensions with $4$ before $3$. Use prefixes
$14$, $124$, extensions starting with $2$ where $4$ immediately follows
$1$, and prefixes $12b4$ or $21b4$ with $D_b=\{2\}$ or $\{1,2\}$.
After $2$ starts the list, $3,4$ are unavailable until $1$ occurs,
and the chance of $4$ immediately thereafter is at least $w'$.
The same lower bound applies after $12b$ or $21b$.
For \eqref{st32}, count extensions with $3$ before $2$, using $13,143$
and $14c3$ with $D_c=\{1,4\}$.
The chance of $3$ after $14c$ is at least $t$. For the last inequality,
$t(2-uw'/w-t)$ increases on $[v,1-uw'/w]$, so one may use $t=v$
as a lower bound in that expression. In particular $rv(1+w)<q$ because $s\ge w$, and
$w<q$ follows from \eqref{st43} and $w'\ge w$. If $r\ge3/4$, then $u\le 1/3$ and
$r(1-u-w)(1+w)\ge(3/4)(1-1/3-1/3)(1+1/3)=q$, impossible.
Thus $r\in[2/3,3/4]$, $u\in[1/4,1/2]$, $w\in[0,1/3]$.

Let $g$ be a lower bound on the aggregate mass in $P\setminus\{1,2,3\}$
of first entries whose predecessor set is exactly $\{1,2,3\}$.
After this deletion the masses $e,w',k_3$ all persist at least at their
previous values. Hence $v'\ge k_3+g$, or equivalently
\[
 v'\ge v(1+g-s)/(1-w).
\]
Take $g=0$, $0.116$ or $0.210$ respectively for the three rows.
Indeed, if $D_i=\{1,2,3\}$, let $S_i$ be the first successor rank in
$P$, with the ceiling convention. Then $\mathbb E S_i=2h_i-M(D_i)$
by uniform insertion. Condition on the first element, which is in $D_i$,
and remove it. Deleting the rest of $D_i$ can only decrease the expected
first successor rank, by FKG monotonicity under deletion of an ideal.
For clarity, in the exponential order cone, integrating out the deleted
ideal weights the remaining coordinates by an increasing function, the
volume of the admissible deleted coordinates. The first successor time
is increasing too. FKG and the unit mean of each spacing give the rank
comparison. In $P\setminus D_i$ the first successor has mean at least
$1+1/p_i(D_i)$ by Jensen's inequality applied to the reciprocal of
the number of insertion slots (the latter equals successor rank minus
one). Consequently
\[
 p_i(D_i)\ge (2h_i-M(D_i)-2)^{-1}\ge (2(i+1.794)-5)^{-1}.
\]
At $i=5,6$ the last expression exceeds $0.116,0.094$ respectively.

Finally, once an element is available, its remaining expected rank is
at most the reciprocal of its current probability of being first, by
monotonicity and the geometric tail bound. For $1$ condition on whether
$2$ is first. For $2$ condition also on the second entry when $1$
comes first. This gives
\[
 h_1\le 1+(1-r)^2/(ru),\qquad
 h_2\le 1+r\left(1+\frac{v^2/v'+w^2/w'}u\right).
\]
The file \texttt{bounds.py} verifies the table by recursively bisecting
the widest of the intervals for $r,u,w$. Uppercase letters denote upper
endpoints of $r,u,w,v$ and $s$. The quantities \texttt{wp},
\texttt{vp} bound $w'$ from above and $v'$ from below. The additional
bounds $w'\le w(1-v)/u$ and $s\le (1-u)w/v$ follow from
$k_4\ge 0$, $t\ge v$ and $w'\ge w$.
The variable \texttt{k9} is a lower bound for
$k_4=1-(uw'+vs)/w$. For a box meeting $w=0$ it uses zero.
This refines the upper bound for $s$ via \eqref{st32}.
All interval tests use rational arithmetic. Each discarded box either
violates a necessary inequality or satisfies both targets for the whole
box. The three runs check $345$, $1951$ and $1657$ boxes, respectively.
\section{A gap before a delayed element}
The following gap estimate applies to any predecessor ideal.
It improves when several predecessors of the earlier point must
wait for all elements of that ideal.

Let $x,y$ be incomparable, let $D=D_y$, and assume
$p=\Pr(f(y)<f(x))\le 1/3$. Write
\[
 T=\max_{d\in D} f(d),\quad M=\mathbb E T,\quad
 H=h_x-M,\quad W=h_y-M,\quad
 a=\Pr(f(y)=f(x)+1),\quad \mu=1/a_y .
\]
As usual use zero for the maximum over an empty set and $n+1$ for
the first successor position when there is no successor.
If $D\subseteq D_x$, put
$m=\#\{v\in D_x:D\subseteq D_v\}$. Then
\begin{align}
 H&\le \tfrac1{3a}+\tfrac\mu9-\tfrac m6
       \le \tfrac4{9a}-\tfrac m6,\label{pxH}\\
 W-H&\ge\tfrac1{9a}+\tfrac13+\tfrac m6,\label{pxW}\\
 h_y-h_x&\ge \max\big\{\tfrac23+\tfrac m2,
              \tfrac14(h_x-M)+\tfrac13+\tfrac{5m}{24}\big\}.
              \label{pxmain}
\end{align}
If $D$ need not lie in $D_x$, put $B=\Pr(f(x)<T)$. When
$B< (2-\sqrt2)/3$ one still has
\begin{equation}\label{pxB}
 h_y-h_x\ge \tfrac13+B+
   \frac{(2/3-B)^2/2-1/9}{4/9-B/3}\,(h_x-M+B).
\end{equation}

\begin{proof}
Use the exponential order cone on $Q=P\setminus\{y\}$.
Let $T'$ denote the maximum predecessor time for $y$, and
$S'$ the minimum successor time with the analogous boundary conventions.
Set $X=Z_x-T'$, $V=S'-T'$, $R=\min(X_+,V)$.
Writing $\mathbb E_Q$ for the untilted cone expectation gives
\[
 \mathbb E_Q V=\mu,\qquad \mathbb E_Q R=p\mu,\qquad
 \Pr_Q(0<X<V)=a\mu=:\alpha.
\]
Indeed the cone density after integrating out $y$ is tilted by $V/\mu$,
and given the other times $Y=Z_y-T'$ is uniform in $(0,V)$.
The adjacency identity follows from inserting $y$ immediately after $x$.

First estimate the contribution to $H$ from $0<X<Y$. In the cone of
$Q$ impose $0<X<V$ and center the coordinates at $x$, retaining
the translated floor and ceiling. The weight is proportional to
$\exp(\text{floor}-\text{ceiling})$ on a region cut out by order
relations. This follows by translating the original floor zero to the
negative of $Z_x$, with unit absolute Jacobian. All constraints on $X,V$
now simply require every point of $D$ to be negative and every successor
of $y$ to be positive. Under this conditional law $X$ is decreasing
and $V-X$ is increasing. By FKG and $R=X$ on $0<X<V$,
\[
 \mathbb E_P[X\mathbf1_{0<X<Y}]
   =\mu^{-1}\mathbb E_Q[X(V-X)\mathbf1_{0<X<V}]
   \le(1-B-p)\mathbb E_Q[X\mid 0<X<V]
   \le(1-B-p)p/a .
\]
Here and below $X,Y$ on the left are evaluated in the full cone,
and $\Pr_P(X<0)=B$.

For the contribution of $Y$ on $Y<X$ we have
\[
 \mathbb E_P[Y\mathbf1_{Y<X}]
     =\mathbb E_Q R^2/(2\mu)
     \le p^2\mu/\Pr_Q(X>0)\le p^2/a .
\]
The survival function of $R$ conditional on $X>0$ is log-concave by
Pr\'ekopa's theorem, since $R>t$ for $t\ge0$ imposes linear inequalities
in all the coordinates and $t$. For such a survival function $G$ with
$G(0)=1$, integration of $G(u+v)\le G(u)G(v)$ gives the second-moment
estimate used above. When $B=0$ the first upper bound is just $p^2\mu$.

For the remaining positive contribution put $c_j=\Pr(f(x)-f(y)=j)$,
$j\ge1$. It starts at $c_1=a$ by interchange, and the Kahn--Saks
inequality makes the sequence log-concave with interval support.
Use $m=0$ when $D\not\subseteq D_x$. Otherwise, for each
$1\le j\le m+1$ we have $c_j\ge a$. In every list with $y$ immediately
before $x$ the $m$ specified points occur between the completion of $D$
and $y$, so one can move $y$ earlier by $j-1$ slots injectively.
In particular $(m+1)a\le p$. For $s_j=\sum_{t\ge j}c_t$, the ratios
$s_j/c_j$ decrease by log-concavity, as seen by summing the ratios
$c_{j+r}/c_j$. Therefore the tail from $m+1$ is bounded by a geometric
series with first term $s_{m+1}$ and ratio $1-c_{m+1}/s_{m+1}$.
Consequently
\begin{align*}
 \mathbb E_P(X-Y)_+
  &=\sum_{j\ge1}s_j\le mp-\binom m2 a+(p-ma)^2/a\\
  &=p^2/a-mp+\tfrac12m(m+1)a\le p^2/a-mp/2 .
\end{align*}
The expectation equals the rank expectation since conditional on any
order, each spacing has mean one. The contribution to $H$ from $X<0$
is at most $-B$ by the same reasoning.

When $D\subseteq D_x$, summing gives
$H\le p/a+p^2\mu-mp/2$.
Every positive distance $f(y)-f(x)=j$ has probability at most $a$,
since moving $y$ immediately after $x$ is legal and injective for fixed
$j$. Packing mass $1-p$ on the positive integers from the left yields
\[
 W-H\ge \frac{(1-p)^2/2-p^2}a+\frac{1-p}2+\frac{mp}2.
\]
For the packing inequality, spread each atom uniformly over its centered
unit interval and use the density cap $a$. The upper bound for $H$
increases and the lower bound for $W-H$ decreases up to $p=1/3$, since
$(m+1)a\le1/3$. Thus \eqref{pxH} and \eqref{pxW} hold.
Eliminate $1/a$ and use $1/a\ge 3(m+1)$ to get \eqref{pxmain}.

In the general case the same decomposition yields
$H+B\le p(1-B+p)/a\le(4/9-B/3)/a$.
For $X>0$ the positive distance mass is $1-p-B$ with the same cap $a$.
For $X<0$ each rank distance is at least two.
Therefore
\[
 W-H\ge\frac{(2/3-B)^2/2-1/9}{a}+\frac13+\frac32 B .
\]
Weakening the coefficient $3/2$ to $1$ and eliminating $1/a$ gives
\eqref{pxB}.
\end{proof}

\subsection{A sharper inequality for general predecessor ideals}
Assume $D$ is nonempty and $B=\Pr(f(x)<T)\le1/3$.
Then
\begin{equation}\label{pxsharp}
 h_y-h_x\ge \tfrac13+
 \frac{1-3B}{4-3B}(h_x-M+B).
\end{equation}
\begin{proof}
In the cone of $Q$ centered at $x$, put $L=S'-Z_x$ and $U=T'-Z_x$.
On $L>0,U<0$ we have $0<X<V$. Thus
\[
 c:=\mathbb E_Q[L\mid L>0,U<0]=(1-p-B)/a,
\]
by the tilting identity and $\Pr_Q(0<X<V)=a\mu$.
For $t>0$ the law conditioned on $L>0$, $U\le t$ still satisfies
FKG, since both restrictions are coordinate bounds in the centered
variables. Restricting further to $U<0$ decreases the mean of $L$,
whereas restricting to $U>t-\epsilon$ increases it.
For $0<\epsilon<t$, the latter restriction already forces $L>0$
by $L>U$. Taking $\epsilon\downarrow0$ yields for almost every
$t>0$ with respect to the law of $U$
\[
 \mathbb E_Q[L\mid U=t]\ge\mathbb E_Q[L\mid L>0,U<0]=c.
\]
For instance this follows by differentiation of the moment and
probability integrals, since $U$ has a density.
On $U=t>0$ we have $X=-t$, $V=L-t$. Jensen's inequality gives
\[
 \mathbb E_Q[L^2-t^2\mid U=t]\ge(c+t)\mathbb E_Q[V\mid U=t].
\]
Under the full cone law, the contribution to the positive distance
on $X<0$ therefore satisfies
\begin{align*}
 \mathbb E_P[(Y-X)\mathbf1_{X<0}]
 &=\tfrac1{2\mu}\mathbb E_Q[(L^2-U^2)\mathbf1_{U>0}]\\
 &\ge\tfrac12 cB+\tfrac12\mathbb E_P[U\mathbf1_{U>0}]
 \ge\tfrac12(c+1)B.
\end{align*}
For $X>0$ the packing estimate supplies
$(1-p-B)^2/(2a)+(1-p-B)/2$. Subtracting the negative part, at most
$p^2/a$, gives
\[
 h_y-h_x\ge \frac{(1-p)(1-p-B)/2-p^2}{a}+\frac{1-p}{2}
 \ge \frac{1/9-B/3}{a}+\frac13 .
\]
Combine this with $H+B\le (4/9-B/3)/a$.
\end{proof}

\subsection{Numerical caps for delayed elements}
Use the hypotheses of the first two minima estimates. Suppose $y$ is
a label with no earlier code $2$ and with $D_y\in\{\{2\},\{1,2\}\}$. Let
$x=y-1\ge8$, $B=\Pr(f(x)<f(2))$. Every label from $3$ through $x$
is above $1$, since otherwise a minimal label above $2$ but not above
$1$ would contradict the condition on $y$. Hence \eqref{pxsharp} applies,
with \eqref{pxmain} used when $B=0$. Let $M_0$ be any of the relevant
upper bounds on $M(\{1,2\})$ above, so $M\le M_0$.
Set $c=(1-3B)/(4-3B)$. Combining \eqref{pxsharp} with the following
gap $h_{y+1}-h_y\ge0.44+0.0938(h_y-M)$ and rank displacement at most
$1.794$, including the ceiling when appropriate, yields
\begin{equation}\label{pxnum}
 y-2.794\le h_x\le F(y):=
 M_0+\frac{(y+2.354-M_0)/1.0938-1/3-cB}{1+c}.
\end{equation}
When $B=0$ we may reduce $F(y)$ by $m/6$ by \eqref{pxmain}.
The four-label spacing estimate $h_j-h_i\ge0.70(j-i)-0.072$
proved in Section~\ref{min:app:span} gives, for $8\le j\le x$,
\[
 h_j\le F(y)-0.70(y-1-j)+0.072 .
\]
The right side is increasing in $y$. For $B\le0.10$,
$y\le M_0+15.82+(85/3)B$ by \eqref{pxnum}. For $B\le0.12$ one has
$y\le M_0+15.82+(95/3)B$. In fact, at $z=M_0+15.82+kB$ the difference
\[
 1.0938(4-3B)(1+c)\big[z-2.794-F(z)\big]
\]
is a concave quadratic in $B$. Its value at zero is $0.001594$
for both choices, and its value at the other endpoint is
$936877/37500000$ or $12256319/62500000$, respectively.
Substituting $z$ for $y$ and using $F(z)\le z-2.794$ gives
\[
 h_j\le 0.70j+2.724+0.30M_0+0.30k B.
\]

In particular $D_5=\{1,2,3\}$, $y\ge11$ and $2$ below all labels
from $10$ through $x$ imply $h_{10}\le10.684$ using $M_0=3.20$.
For example, if all remaining minimal elements after the deletion
of $[7]$ are above $2$, this last condition holds.
If $D_5=D_6=\{1,2,3\}$, take $M_0=3.15$ to get
\[
 h_8\le9.27+8.5B,\qquad
 h_9\le9.97+8.5B,\qquad
 h_{10}\le10.67+9.5B ,
\]
each for $j\le x$. Above the respective thresholds on $B$, these bounds
follow directly from $h_j\le j+1.794$. In all these bounds $B$ can
be replaced by $\Pr(\text{some label greater than }j\text{ precedes }2)$
if $x>j$ or $2\in D_j$.
\begingroup
\def\dP{\mathbb P}
\def\dE{\mathbb E}
\section{Two children of the first point and codes seven, seven}
\label{sec:d2seven}

Here the codes start with $(0,0,1,1,7,7)$ and no later code is $1$.
By Section 5, some code is $2$ or $3$. Use the bounds on rank displacement ($1.694$),
gaps, and the first two minima as above. For an ideal $A$, let $M(A)$
be the expected rank of its last point. We write $d_j$ for the bit
mask of $D_j$.

\subsection{A mark for a point outside the prefix}
For a true prefix of length $n=9$ or $10$ with no code $2$ or $3$,
write $y$ for the first label with one of these codes, $x=y-1$,
and $B=\dP(f(x)<f(2))$. Put
\[
 E_n=\{\text{some label greater than }n\text{ precedes }2\},
 \qquad U_n=\dP(E_n)+\dP(f(n)<f(2)).
\]
Then $B\le U_n$, since $x\ge n$. The delayed-element result gives
\begin{align*}
 h_8&\le 9.27+8.5U_n,\qquad h_9\le9.97+8.5U_n,\\
 h_{10}&\le10.67+9.5U_{10}\qquad(n=10).
\end{align*}
In the insertion sum this mark requires only the size $k$ of the
initial block of named points, preceding the first exterior point.
If the named order puts $2$ strictly after position $k$, the mark
$\mathbf1_{E_n}$ is one, and otherwise it is zero. Thus each grouped
sum in the checker keeps these counts for all $k$, using the same
cumulative sums as for the rank coefficients.

\subsection{The last six ten-label prefixes}
For the following values of $(d_7,d_8,d_9,d_{10})$ we use a
sharper bound.
\[
\begin{array}{ccc} (31,23,127,127)& (31,31,95,127)& (31,31,127,95)\\
 (31,31,127,127)& (31,127,95,255)& (31,127,127,255)\end{array}
\]
In each of these six cases,
\begin{equation}\label{d2:final}
 h_{10}\le10.3+10B .
\end{equation}
Here $2\prec10$, so $B\le\dP(E_{10})$. The other two coefficients
in the score follow from $h_9\le h_{10}-0.666$ and
$h_8\le h_{10}-1.332$.

\medskip\noindent
\textit{Proof of \eqref{d2:final}.}
Let $D=1.694$ and $M_0=3.15$. Assume $h_{10}>10.3+10B$.
Then $0\le B<0.14$. We can assume there is a following label
by appending a chain. Both gaps at $y$ are at least
$0.44+0.0938(h_y-M_0)$ and their sum is at most $2+2D$,
giving $11\le y\le30$. For $b\le B\le b'$ set
\[
 c'=\frac{1-3b'}{4-3b'},\qquad
 V(y;b,b')=M_0+
 \frac{(y+1+D-M_0-0.44)/1.0938-1/3-c'b}{1+c'} .
\]
By the argument of \eqref{pxnum} with the improved displacement,
$h_x\le V(y;b,b')$. Indeed the coefficient $(1-3B)/(4-3B)$
is decreasing, and the numerator of the displayed fraction is positive.
When $B=0$ use $b=b'=0$ and subtract $m/6$ by \eqref{pxmain},
where $m$ counts $v\in D_x$ with $D_y\subseteq D_v$.

We describe all lower bounds tested against this upper bound by
\texttt{tightbounds.py}. Put
\begin{align*}
 F(k)&=\max(0.6666k,\ 0.70k-0.072),\qquad A=10.3+10b,\\
 I(h,R)&=(h+0.44-0.0938R)/0.9062,\qquad
 J(h,R)=h+0.44+0.0938(h-R).
\end{align*}
Always $h_x\ge\max(x-D,A+F(x-10))$.
If $j\ge11$ and $M(D_j)\le R$, the gap before $j$ gives
$h_j\ge I(A+F(j-11),R)$ and the next gap gives
$h_{j+1}\ge J(h_j,R)$.
For $D_j\subseteq[4]$ and $j=11$, this lower bound on $h_j$
can be increased to at least
\[
 \max\{ A+7/6,\ A+(A-R)/4+1/3+5/24\}.
\]
Indeed $D_j\subseteq D_{10}$, $7\in D_{10}$ and $D_j\subseteq D_7$.
Apply \eqref{pxmain} with the pair $10,j$ and count at least one
intervening predecessor. Denote the resulting lower bound for
$D_j\subseteq[4]$, allowing also $j>11$, by $L_j(R)$.
For such a $j$ with $j<x$ use the propagated bound
$h_x\ge J(L_j(R),R)+F(x-1-j)$.

First suppose every label from $5$ to $x$ lies above $2$. They
are also above $1$ by the choice of $y$. Hence $B=0$, and $m$
is the number of predecessors of $x$ in $\{5,\ldots,x-1\}$.
If $m\ge2$ the basic lower bound for $h_x$ suffices.
Otherwise $x>10$ because of the six lists of codes.
When $m=0$, $D_x\subseteq[4]$. For any $j$ with
$D_j\subseteq[4]$, the point $7$ is above every member of $D_j$,
so $M(D_j)\le h_7-1\le7.694$. Thus test $L_x(7.694)$.
If $m=1$ and $j$ is this unique predecessor, then
$D_j\subseteq[4]$. Either $j=5,6$ or $j\ge11$, as the other
named points all have $5$ as predecessor. For $j\ge11$
use the propagated bound with $R=7.694$. For $j=5,6$ we have
$D_x\subseteq\{1,2,3,4,j\}$ and
\[
 M(D_x)\le h_j+\dE(f(4)-f(j))_+\le h_6+h_4/3\le9.694 .
\]
For the middle inequality, on paths where $j$ precedes $4$,
stop just after $j$. In the remaining order the mean rank of $4$
is at most its original mean. Indeed, reinserting a deleted
minimum tilts the cone by its first successor time, an increasing
function, so this follows by FKG and iteration over the deleted
ideal. Also $h_4\le(h_7+h_1)/2\le5.097$ by uniform insertion.
Use the incoming bound $I(A+F(x-11),9.694)$ for $h_x$.

Finally suppose there is a first $j$ between $11$ and $x$ not above
$2$. Then $D_j\subseteq\{1,3,4\}$ and
\[
 M(D_j)\le h_4+\dE(f(3)-f(4))_+
          \le h_4+h_3/3\le6.463 ,
\]
since $h_3\le(h_5+h_1)/2\le4.097$.
Use $L_j(6.463)$ at $j=x$ and its propagated bound for $j<x$.
The test covers $0\le B\le0.14$ by 28 intervals of length $1/200$.
For all $5549$ comparisons the lower bound exceeds the upper bound
by more than $0.0271$, proving \eqref{d2:final}.

\endgroup
\subsection{When the fifth and sixth codes are both seven}

Here the first six codes are $(0,0,1,1,7,7)$, no later code is $1$,
and some code is $2$ or $3$. We handle the $35$ nine-label words in
\texttt{parents}. Write $D=1.694$ for the displacement bound and let
$M(S)$ be the expected rank of the last member of $S$. The estimates
from Section 7 give
\[
 h_1\le 1.5,\qquad h_2\le 2.75,\qquad M(\{1,2\})\le M_0=3.15.
\]
They also give $p_2(\{1\})\ge1/4$, the probability that $2$ comes
first after deleting $1$. This probability cannot fall upon deleting
a larger ideal disjoint from $2$.

For a prefix of length $n$, let $E_n$ be the event that some label
larger than $n$ precedes $2$, and put $e_n=\Pr(E_n)$. If no code in
the prefix is $2$ or $3$, let $y$ be the first label with one of
these codes and $x=y-1$. Then $B=\Pr(f(x)<f(2))$ is at most
$e_n+\Pr(f(n)<f(2))$. Every label from $3$ to $x$ lies above $1$.
Otherwise a minimal point above $2$ but not above $1$ would give
an earlier code $2$.

\medskip\noindent
\textbf{An estimate at nine labels.}
Suppose codes $2,3$ are absent through label $9$, that $2$ lies below every label from $5$ through $9$, and that $4$
lies below $7$ or $8$. We claim
\begin{equation}\label{seven:mark}
                    h_9\le9.68+6 e_9 .
\end{equation}
Suppose instead that this fails. Since $h_9\le9+D$, we have $e_9<0.17$.
As $x\ge9$ and $2$ lies below $9$, also $B\le e_9$.
The two gaps at $y$ are at least $0.44+0.0938(h_y-M_0)$, and
their sum is at most $2+2D$. Appending a chain if needed, we have
$10\le y\le30$.

For $B\le b<1/3$ put
\[
 c_b=\frac{1-3b}{4-3b},\qquad
 V(y,b)=M_0+\frac{(y+1+D-M_0-0.44)/1.0938-1/3}{1+c_b}.
\]
The estimate \eqref{pxsharp},
combined with the gap after $y$, gives $h_x\le V(y,b)$.
Indeed, $D_y\setminus D_x$ is empty or consists only of $2$,
$c_B\ge c_b$, and discarding the term $c_B B$ in the lower bound
on the gap before $y$ only weakens that bound. When $B=0$ we may
instead use $V(y,0)-m/6$, where
$m=\#\{v\in D_x:D_y\subseteq D_v\}$, by the delayed-element
estimate with the entire predecessor ideal present.

Let
\[
 F(k)=\max\{0.6666k,0.70k-0.072\},\qquad
 L(A)=\max\{x-D,A+F(x-9)\},
\]
\[
 I(h,R)=\frac{h+0.44-0.0938R}{0.9062},\qquad
 J(h,R)=h+0.44+0.0938(h-R).
\]
If $h_9\ge A$, then $h_x\ge L(A)$ by four-label spacing and displacement.
For $10\le j\le x$ with $M(D_j)\le R$ the gap before $j$ yields
$h_j\ge I(A+F(j-10),R)$. If $j<x$ the gap after $j$ then yields
\[
 h_x\ge J(I(A+F(j-10),R),R)+F(x-j-1).
\]
These bounds also hold when $R=R(A)$ is the value at $A$ of an
upper bound for $M(D_j)$ as a function of $h_9$, provided this
function has slopes in $[0,1]$. Indeed both displayed lower bounds
are increasing after this substitution.

Uniform insertion gives
\[
 h_3\le(5+D+1.5)/2=4.097,\qquad
 h_4\le\min\{5.597,(h_9-0.6666+1.5)/2\}.
\]
In the second estimate use a successor of $4$ among $7,8$.
Also
\[
 M(\{1,3,4\})\le h_4+h_3/3,\qquad
 M([4])\le h_4+(h_3+h_2)/3\le7.90.
\]
For each $i=2,3$, on extensions where $4$ precedes $i$ stop
immediately after $4$. The conditional expected remaining rank of
$i$ is at most $h_i$, by monotonicity under ideal deletion, and this
event has probability at most $1/3$.

If every label from $5$ through $x$ lies above $2$, we have $B=0$.
Use $A=9.68$. For $m\ge1$ compare $L(A)$ to $V(y,0)-1/6$.
For $m=0$ use $V(y,0)$ and, when $x>9$, additionally apply $I$
at $j=x$ with $R=7.90$, since $D_x\subseteq[4]$.

Otherwise, some label from $10$ through $x$ is missing predecessor $2$.
If $2$ is absent from $D_x$ and $D_x\subseteq\{1,3,4\}$, take $j=x$.
In all other cases take the first $j$ in this range missing $2$.
Then $j<x$ and $D_j\subseteq\{1,3,4\}$. In this second case
\[
                                 B\le \tfrac34 e_9.
\]
This is immediate if $2$ lies below $x$. Otherwise $D_x$ contains
a label greater than $9$. For $x$ to precede $2$, an exterior
point must occur before $x$, and the entry immediately after the
first exterior point must also differ from $2$. Stop just after the
first exterior point on $E_9$. The deleted ideal contains $1$
because $2$ has not appeared and $1,2$ are the only minima. The
chance that $2$ comes next is at least $1/4$, as required.

Cover $0\le e_9\le0.17$ by intervals $[i/500,(i+1)/500]$.
Use $A=9.68+6i/500$ and
\[
 R(A)=\min\{5.597,(A-0.6666+1.5)/2\}+4.097/3 .
\]
At $j=x$ compare the maximum of $L(A)$ and the incoming bound $I$
to $V(y,(i+1)/500)$. For $j<x$ compare the maximum of $L(A)$ and
the propagated bound through $J$ to $V(y,3(i+1)/2000)$.
The file \texttt{nine.py} makes all $17\,892$ comparisons above
over the rationals. Every lower bound exceeds its corresponding
upper bound by more than $0.01$, proving \eqref{seven:mark}.

\medskip\noindent
\textbf{Using the insertion sums.}
The first deadline block contains one of the gates $2,5,9$.
In fact the first exterior point in the exterior order has all
predecessors among the named labels. If its ideal does not contain
$2$, it contains $1$ and at least one of $3,4$, since exactly two
points have predecessor set $\{1\}$. All rows use the ordinary
rank and inversion inequalities. For the rank caps, start with
$C_1=1.5$, $C_2=2.75$ and $C_j=j+1.694$ for $j\ge3$. Propagate
backwards by gaps $0.666$ and by gaps $1$ at comparable pairs.
For $i\prec j$ we also use $2h_i\le h_j+M(D_i)$ when $D_i$ is
empty, $\{1\}$, $\{2\}$, or $\{1,2\}$, with the current caps
for singletons and $3.15$ for the two-point set. Round upper bounds
up to thousandths.

Type $0$ uses just these ordinary inequalities. Each other type
requires that the named prefix contain no code $2$ or $3$ and
adds the following marked inequalities for $8\le i\le n$.
Type $1$ uses the delayed-element caps from Sections 7--9,
\[
 h_i\le 9.27+0.70(i-8)+s_i\big(e_n+\Pr(f(n)<f(2))\big),
 \qquad s_8=s_9=8.5,\quad s_{10}=9.5.
\]
Type $2$ requires one of the six ten-label words of \eqref{d2:final} and uses
$h_i\le10.3-0.666(10-i)+10e_{10}$.
Type $3$ requires the hypotheses of \eqref{seven:mark} and uses
$h_i\le9.68-0.666(9-i)+6e_9$.
The two latter families follow by backward propagation.

A line in \texttt{weights} lists $n$, the codes, the type, then
the nonnegative integer multipliers. The order is ordinary ranks,
incomparable inversions in increasing order of the larger and then
smaller label, and finally the additional marked ranks if applicable.
All inequalities are multiplied by $3000$. The files \texttt{rows.py}
and \texttt{check.py} reconstruct the scores for \texttt{event.cpp}
and check the types and coverage. Each parent is either excluded
directly or extended by every ideal other than the empty set and
$\{1\}$. These are all possibilities for the next label. One can
append a chain to supply any needed next labels.
There are $24$ direct exclusions and $251$ ten-label exclusions from
the other $11$ parents. At length nine, two rows have type $1$
and $22$ have type $3$. At length ten there are $22$, $224$ and $5$
rows of types $0$, $1$ and $2$, respectively.

\section{The openings with fifth code two, three or five}
\label{sec:continue-opening}
We continue the enumeration at $(0,0,1,1,s)$ for $s\in\{2,3,5\}$.
No width restriction is used. Count full predecessor masks, so a
\emph{later code} refers to a full mask at a label beyond the current
prefix. Let $d$ count all occurrences of code $1$.

For each $s$, \texttt{frontier.py} uses the ordinary insertion test
of Section~\ref{sec:opening-replay} with every nonempty predecessor
ideal allowed. The files \texttt{front2.txt}, \texttt{front3.txt} and
\texttt{front5.txt} contain respectively $658$, $931$ and $1239$
certificates. The exact sets left over, in the corresponding
\texttt{live} files, consist of $19$, $62$ and $57$ words of length
eight. Each has precisely two occurrences of code $1$ so far.

\subsection{A third child}
We exclude $d\ge3$ for all $138$ words. Use the notation of
Section~\ref{sec:opening-replay}. We have $Y=h_2\le3.4$.
For $s=2,3$ this follows from $2Y\le h_5\le6.8$. For $s=5$,
$2h_3-X\le h_5$ gives $h_3\le4.15$, and the gap preceding $3$ gives
$1.0735Y\le0.9265h_3+0.0735X-0.387$.
Let $m\ge9$ be the next label with code $1$ and $u=m-1$. We use
\[
\begin{array}{c|cc}
\text{upper bounds for }h_n&n=7&n=8\\\hline
\text{always}&8.190&8.990\\
\text{no code }2\text{ through }n&8.026&8.662
\end{array}
\qquad
\Pr(E_8)>0.021 ,
\]
where $E_8$ denotes the start with $1$ followed by a label greater
than $8$.

Here are details of the check in \texttt{late.py}. In the comparison
of Section~\ref{sec:opening-replay} take $Y_0=3.4$ and $R_k=0$.
The comparison uses the sole predecessor of $m$, with no condition
on the number of previous children of $1$. Here $t=1/3$, $c=2/3$,
$X_0=1.5$, $G_0=L-Y_0$ and $v_1$ is the lower bound on $\mu$
from Section 4. For $1\prec u$ use
$b=S(v')=0$. Otherwise use $r=2$ if $D_u=\{2\}$ and $r=3$ in the
remaining case. Set
\[
 b=\min\{t^r,t/(1+cG_0)\},\qquad
 S(v')=\min\{(1-a)^r,(1-a)/(1+aG_0/2)\},\quad a=c-1/v'.
\]
In either poset, if $u$ precedes $1$ then at least $r$ points occur
before $1$. First-place monotonicity gives the two powers. Use $\lambda=d(b)/t^2$,
where $d(\cdot)$ denotes the quadratic from \eqref{op:earlier}.
Test the endpoints and change of slope on $[v_1,(m+1.967)/c]$.
These choices agree with Section 4.

As there, the two gaps around $m$ imply $m\le29$. The checker
excludes $19\le m\le29$ by testing $L=m-2.8$ in all three cases.
Consequently $c/(18+1.967)\le1/\mu\le1/(m-1.8-1.5)<c/2$, so
the argument of \eqref{op:mark} gives the stated bound for $E_8$.
To verify each table entry $A$, take
\[
 F(i)=\max\{0.6666 i,0.70i-0.072\},\qquad
 L_0=\max\{m-2.8,A+F(m-1-n)\}.
\]
Here the second term in $F$ is the four-label spacing estimate in
Section~\ref{min:app:span}. For $1\prec u$ always test $L_0$. In the
first row when $1\nprec u$ use $L_0$, raised if $r=2$ and $u>n$
to at least $I(A+F(m-2-n),Y_0)$. In the second row when
$1\nprec u$ take the first $j>n$ not above $1$ and set
$J=I(A+F(j-1-n),Y_0)$. If $j=u$ then $r=2$ and use
$\max\{L_0,J\}$. Otherwise use
$\max\{L_0,J+g(J,Y_0)+F(m-j-2)\}$ for both $r=2,3$.
The bounds follow from the incoming and outgoing gaps at $j$, since
$D_j=\{2\}$. Here $I,g$ are as in Section~\ref{sec:opening-replay}.
All $1042$ comparisons succeed, with slack greater than $0.000511$
whenever the test interval is nonempty.

\subsection{Insertion with the extra caps}
Use ordinary rank and inversion scores with caps initially
$C_1=1.5$, $C_i=i+1.794$ for $i>1$. For $d=2$ lower $C_2$
initially to $2.956$, using $h_2<2.95$ from Section 7, which has no width hypothesis. For
$j=n,\ldots,2$ lower $C_{j-1}$ to at most $C_j-0.666$ and
$C_i$ to at most $C_j-1$ for every $i\prec j$.
In the latter case if $D_i$ is empty, $\{1\}$ or $\{2\}$,
also lower $C_i$ to at most $(C_j+R)/2$ rounded upwards to thousandths,
with $R=0,1.5,C_2$ respectively. Indeed conditional uniform
insertion gives $2h_i$ equal to the sum of the expected positions
of the last predecessor and first successor of $i$.

For $d\ge3$ lower the caps at $2,7,8$ using $3.4$ and the table.
Test absence of code $2$ through the label being bounded,
so the two table lookups need not use the same row.
Use the additional score $0.021-\mathbf1_{E_8}$.
The $138$ certificates in \texttt{third.txt} now exclude $d\ge3$.

For $d=2$ lower $C_2$ to at most $2.950$ after propagation.
The $57$ words with $s=5$ are treated separately. For $s=2,3$
the ordinary scores in \texttt{eight.txt} exclude $20$ of the $81$
words. For each remaining word append every nonempty predecessor
ideal except code $1$. This gives $1686$ words, of which $1674$
are excluded by the ordinary scores of \texttt{nine.txt}.
The four words
\[
            (0,0,1,1,3,7,15,31,r),\qquad r=39,47,55,63,
\]
go to the separate twelve-prefix calculation. We detail the other
eight here.

\subsection{Eight splits at nine labels}
For a set $A$ of named labels let $U(A)$ denote the event that
some label beyond $9$ precedes at least one member of $A$.
In the eight words in \texttt{present.txt} both $2$ and $3$ are
predecessors of $9$. We use the following three bounds for $j=8,9$,
subject to the indicated existence of a later code.
\[
\begin{array}{c|l}
\text{later code}&\multicolumn{1}{c}{\text{upper bound for }h_j}\\\hline
5 & 0.70j+2.724+0.30h_3+9.5\Pr(U(\{3\}))\\
2\text{ or }3 & 0.70j+3.732+8.5\Pr(U(\{2\}))\\
7 & 0.70j+2.224+0.30(h_2+h_3)+9.5\Pr(U(\{2,3\}))
\end{array}
\]
The last two rows are used only for the word
$w=(0,0,1,1,3,7,13,31,63)$.

Let $y>9$ have the specified code and $x=y-1$. For the second row
choose the first occurrence of either code beyond $9$. Let $M$ be
the expected rank of the last predecessor of $y$ and $B$ the
probability that $x$ precedes this last predecessor. In row one
$M=h_3$. In row two $M\le3.36$ by Section 7,
and every label from $3$ through $x$ is above $1$ since no earlier
code $2$ occurs. In row three take $M_0=h_2+h_3-5/3$ as an upper
bound for $M$ since
$\mathbb E\min(f(2),f(3))\ge2-\Pr(f(2)=1)\ge5/3$.
In each case $B$ is bounded by the indicated event probability,
because $x$ either exceeds $9$ or has both $2,3$ as predecessors.
In the last row the last predecessor is the later of $2,3$,
since $1\prec3$.

For $B\le1/3$, the sharp bound \eqref{pxsharp} in Section 8
applies to each of these predecessor ideals, even if $x$ can
precede several members of the ideal.
By the numerical argument of that section, for $M\le M_0$ we have
\[
 h_j\le0.70j+2.724+0.30 M_0+
 \begin{cases}
 8.5 B,&B\le0.10,\\
 9.5 B,&B\le0.12 .
 \end{cases}
\]
The first alternative is used in row two with $M_0=3.36$.
The second is used in the other rows with $M_0=h_3$ and
$M_0=h_2+h_3-5/3$, respectively. Both of these bounds on $M$
are at least $2.3$ by the first two gaps. Above the respective
thresholds on $B$ the table follows directly from
$h_j\le j+1.794$.

For each of the eight words test separately the existence of a later
code $5$. If it exists, include the first row of the table using
\texttt{present.txt}. For seven of the words, its absence suffices
with ordinary caps and \texttt{absent.txt}. For $w$ without a later
$5$, use the second row if a later $2$ or $3$ exists
(\texttt{late2.txt}). Otherwise use the third row if a later $7$
exists (\texttt{late7.txt}). If none exists, use ordinary caps
(\texttt{other.txt}).

\subsection{Coverage and the conditional polynomials}
For each test the first exterior point has a nonempty predecessor
ideal in the named prefix. Exclude from its possible masks those
codes ruled out in the case being considered, including code $1$
when $d=2$. The checker takes the inclusion-minimal remaining masks
as gates, at least one of which must be contained in the first
tied block of deadlines. A chosen gate can be ordered first in
increasing label order, being an ideal. For an order admitting
multiple gates as initial segments one can impose just the shortest
tie. Thus all possible deadlines are covered.

Each certificate begins with the named codes followed by nonnegative
integer weights on the rank and inversion terms in the order of
Section~\ref{sec:opening-replay}. For \texttt{third.txt} there is
also the weight on the extra start event score. For
\texttt{present.txt} and \texttt{late7.txt} two weights follow,
for $j=8,9$, on $f(j)$ minus the indicated table entry, replacing
each $h_i$ by $f(i)$ and each event probability by its indicator.
In \texttt{late2.txt} the table entries replace the ordinary caps
for $8,9$. Every resulting score has nonpositive expectation.

The program \texttt{continue\_prefix.py} checks these subdivisions,
reconstructs all scores scaled by $3000$, and passes them to
\texttt{insert.cpp}. The conditional sum is evaluated by the polynomial
method of Section~\ref{sec:opening-replay}. When the named order is
fixed, $U(A)$ is counted exactly when the first slot contains fewer
entries than the last position of a member of $A$.

To identify the rank computation in this implementation, let $v_i$ be
the aggregate rank coefficient at named position $i$, starting at
one, and put $T(p)=\sum_{i>p}(i-p)v_i$. These are the double suffix
sums in \texttt{insert.cpp}. For a later block of $r$ entries
following $p$ named entries, the coefficient multiplying $B_{r+1}$
in Section~\ref{sec:opening-replay} is
$V+(r+1)R=T(p)-T(p+r+1)$. The corresponding adjustment
$U-V-rR=T(p+r+1)-T(p+1)$ telescopes over the later blocks
to $-T(r_0+1)$, where $r_0$ is the occupancy of slot one.

As in Section 6, before subdivision the program may cover
a negative coefficient using the integer inequality
\[
 \binom zr\le\frac{r+1}{2k}\binom z{r+1}
              +\frac{k+1}{2r}\binom z{r-1}
 \qquad(z\ge0,\ r,k\ge1),
\]
which for $z\ge r$ follows from $(z-r-k)(z-r-k+1)\ge0$.
Costs are rounded up, and a positive constant is reserved.
The $138$ third-child rows and $1712$ two-child rows have strictly
positive conditional sums. This proves all the asserted exclusions.

\section{Two children and fifth code five}\label{fivecase}
Suppose the only minima are $1,2$, the opening is $0,0,1,1,5$,
and the only points with predecessor set $\{1\}$ are $3,4$.
We exclude this case at every width. No assumption about the
presence of codes $2$ and $3$ is required.

Use Sections 2, 6, 7 and 8, all with the
width-independent displacement bound $1.794$. Section 7 gives
$h_2\le2.950$ and $M(\{1,2\})\le3.360$. Since $3\prec5$,
uniform insertion gives $h_3\le (h_1+h_5)/2\le4.147$.
Start the insertion calculation with caps $1.5,2.950,4.147$
and $i+1.794$ thereafter. For $j=n,\ldots,2$ decrease $C_{j-1}$
to at most $C_j-0.666$, and for each $i\prec j$ decrease $C_i$
to at most $C_j-1$. In that same loop, also impose
$C_i\le(C_j+R_i)/2$, rounded upwards to thousandths, if
$D_i$ is empty, a singleton or $\{1,2\}$. In these cases $R_i$
is zero, the current cap for the sole predecessor, or $3.360$,
respectively. This uses $2h_i\le h_j+M(D_i)$.

A gate is an ideal one may require in the first block of tied
deadlines. By default use a choice of gates $2,5,9$.
The first exterior point has a nonempty predecessor ideal other
than $\{1\}$. If that ideal omits $2$, it contains one of $3,4$
and hence also $1$.

For some nine-label rows with no code $2$, split according to whether
there is a label $y>9$ with
\[
               d_y\in L,\qquad
 L=\begin{cases}
       \{2\} & \text{if code $3$ is among the first nine codes},\\
       \{2,3\} & \text{otherwise}.
    \end{cases}
\]
When no such $y$ exists, every label after $2$ is above $1$,
by considering the first exception. Thus one may replace the
gate $2$ by $3$. If there is no code $3$ either, any point after
$4$ is above $3$ or $4$, and gates $5,9$ suffice.

If such a $y$ exists, take the least and retain the default
gates. Put $x=y-1$ and $B=\Pr(f(x)<f(2))$. There is no
earlier code $2$. The numerical estimates of Section 8 apply
with $M_0=3.360$. Write $E_9$ for the event that some label
greater than $9$ precedes $2$ and
$U=\Pr(E_9)+\Pr(f(9)<f(2))$. As $x\ge9$, we have $B\le U$.
For $j=8,9$,
\[
             h_j\le 0.70 j+3.732+8.5 U .
\]
Indeed for $B\le0.10$ the estimate of Section 8 gives the intercept
$2.724+0.30 M_0=3.732$ and coefficient $0.30(85/3)=8.5$ on $B$.
For $B>0.10$ the displayed bound follows from $h_j\le j+1.794$.

Start at the $57$ eight-label words in \texttt{live5.txt}.
Whenever the eight-label test is absent, append every predecessor
ideal with code greater than one. Each row in \texttt{cert.txt}
gives the length, the full codes, the type, and the nonnegative rank
and incomparable-pair weights in the order of Section 2.
Type $0$ uses the default gates and ordinary caps.
Types $1,2$ together handle the two cases of the split, in order.
Type $2$ appends two weights on the new bounds for $j=8,9$,
replacing probabilities by indicators.
The scores have nonpositive expectation. The integer checker
\texttt{check.cpp} implements the gated insertion calculation
of Section 6, with $E_9$ as the possible marked event.

Five eight-label rows eliminate their prefixes directly.
The other $52$ prefixes admit $1307$ continuations in total.
Of these, $1300$ use type $0$ and $7$ use the split.
Altogether $1319$ rows certify strictly positive conditional sums,
a contradiction.

\section{Twelve remaining nine-label words}\label{twelvecase}
Assume $d=2$. We handle the following twelve words, listed by
their last five codes in \texttt{roots.txt} after the initial codes
$0,0,1,1$. For those with fifth code $7$ assume also $b>0$.
\[
\begin{array}{c|l}
(d_5,d_6)&(d_7,d_8,d_9)\\\hline
(3,7)&(15,31,r),\quad r\in\{39,47,55,63\}\\
(7,23)&(13,63,63),\ (15,55,63),\ (15,63,55),\ (15,63,63),\ (31,63,127)\\
(7,31)&(23,63,63),\ (31,63,63),\ (63,63,127)
\end{array}
\]
Use $D=1.688$ as the displacement bound. By Section 7 we have $(h_2,M(\{1,2\}))\le(2.95,3.36)$
componentwise for fifth code $3$, and $(2.80,3.20)$ for fifth
code $7$. Start with $C_1=1.5$, the corresponding bound on $h_2$,
and $C_i=i+D$ thereafter. In descending order $j=n,\ldots,2$
lower $C_{j-1}$ to at most $C_j-0.666$, and $C_i$ to at most
$C_j-1$ for $i\prec j$. In the latter case also lower $C_i$ to
at most $(C_j+R_i)/2$, rounded upwards to thousandths, when
$D_i$ is empty, a singleton or $\{1,2\}$. Use zero, the current
predecessor cap, or the given bound on $M(\{1,2\})$ for $R_i$.
This follows from uniform insertion.

\subsection{The numerical bound with the new displacement}
Take a delayed label $y>n$, $n=9$ or $10$, and $x=y-1$.
We use the following choices.
\begin{itemize}
\item Take $a=2$ if $d_y=2$ or $3$, with no earlier code $2$.
This choice is used only for $d_5=7$. We have $M(D_y)\le M_0$
with $M_0=3.20$, or $M_0=2.80$ if also $d_y=2$.
\item Take $a=3$ if $d_y=5$. Here $M(D_y)=h_3$ and we set $M_0=C_3$.
\end{itemize}
Put $B=\Pr(f(x)<f(a))$, $A=1.0938$, $c=(1-3B)/(4-3B)$, and
\[
 U_n(a)=\Pr(\text{some label greater than }n\text{ precedes }a)
          +\Pr(f(n)<f(a)).
\]
Thus $B\le U_n(a)$. For $a=2$ we have $1\prec x$, so the
sharp estimate of Section 8 applies.
For $a=3$ the greatest predecessor of $y$ is $3$, so the event
defining $B$ in \eqref{pxsharp} is exactly $\{f(x)<f(3)\}$.
In both cases $x,y$ are
incomparable and $B\le1/3$.

The calculation of Section 8 now gives
\[
 y-1-D\le h_x\le F(y)
 =M_0+\frac{(y+1+D-M_0-0.44)/A-1/3-cB}{1+c}.
\]
For $0\le B\le0.11$ put
$Z=(2.625+0.228+D)/0.30+28B$. We have
\[
 (A(1+c)-1)Z\ge (A(1+c)+1)(1+D)-0.44-A/3-AcB.
\]
Indeed after multiplication by $4-3B$ the difference is a concave
quadratic, and \texttt{tight.py} verifies the endpoints.
Thus $F(M_0+Z)\le M_0+Z-1-D$ and $y\le M_0+Z$.
Since $F(y)-0.70y$ increases with $y$, subtracting the span
$0.70(y-1-j)-0.072$ yields, for $8\le j\le n$,
\[
 h_j\le0.70j+2.625+0.30M_0+K_j U_n(a),
 \qquad K_8=K_9=8.4,\quad K_{10}=10.2 .
\]
For $B>0.11$ this follows directly from displacement, since the
rows use $M_0\ge2.80$ and $M_0\ge3.20$ if $n=10$.

\subsection{Two tighter bounds}
Consider the following two ten-label words, given by their last
six codes. Put $a=2$. For each row the table specifies the
choice of $y$, and we claim $h_{10}\le H+10B$.
\[
\begin{array}{c|c|rrrrr}
 (d_5,\ldots,d_{10})& y &M_0&H&r&s&t\\\hline
 (7,31,23,63,63,255)&\text{first code }2&2.80&10.175&5.904&6.688&8.220\\
 (7,31,23,63,63,255)&\text{first code }3&3.20&10.280&5.904&6.688&8.220\\
 (7,23,15,63,63,255)&\text{first code }2\text{ or }3&3.20&10.300&6.463&7.694&9.694
\end{array}
\]
The second row is used only if no code $2$ exists.
We verify the hypotheses needed for the numerical comparison
of Section 9. Use $D=1.688$,
$11\le y\le30$, and $B\le0.16$ under the contrary assumption
$h_{10}>H+10B$. The upper bound on $y$ follows by bounding both gaps
at $y$ below by $0.44+0.0938(h_y-M_0)$.

All labels from $5$ through $10$ are above $2$, and $D_{10}=[8]$.
In the first word $D_6$ contains $[4]$ and in the second $D_7=[4]$.
Consequently $M([4])\le s$ in each case. For $j=11$ with
$D_j\subseteq[4]$, applying the nested estimate to $10,j$
counts at least one intervening predecessor, $6$ or $7$, respectively.
This justifies the strengthened incoming gap used by the function
\texttt{step} in \texttt{tight.py}.

If all labels from $5$ through $x$ lie above $2$, then $B=0$,
and the number $m$ of intervening predecessors for $x,y$ is exactly
the number of labels in $D_x\setminus[4]$. This uses
$1\prec j$ for $3\le j<y$. At $x=10$ we have $m\ge2$.
For $m=0$ the predecessor maximum is bounded by $s$. For $m=1$
the unique predecessor $j$ in question has $D_j\subseteq[4]$.
If $j\ge11$ propagate the incoming and outgoing gap at $j$
as in Section 9. Otherwise $j=5$ in the first word,
and $j=5$ or $7$ in the second. For $j=5$ the expected last
predecessor rank of $x$ is at most $h_5+h_4/3\le t$ by
the stopping argument in that section. In the second word,
$j=7$ gives at most $h_7\le8.688\le t$.

If some label in $[11,x]$ is not above $2$, take the first such $j$.
Then $D_j\subseteq\{1,3,4\}$, so $M(D_j)\le h_4+h_3/3\le r$.
Indeed the cap pair $(C_3,C_4)$ is at most $(3.928,4.594)$
in the first word and $(4.097,5.097)$ in the second.

These cases justify exactly the tests of Section 9, replacing its
constants by the table, and using $32$ intervals of length $1/200$.
For each row \texttt{tight.py} compares lower and upper bounds on
$h_x$ in $6309$ cases. Every comparison contradicts the assumed
lower bound on $h_{10}$. The table follows. For $j=8,9,10$ we
may thus use $H-0.666(10-j)+10U_{10}(2)$ as an upper bound on $h_j$.

\subsection{Certificate coverage}
Use the gated calculation of Section 6. The default gates are
$2,5,9$. A first exterior point has a nonempty predecessor ideal
different from $\{1\}$, and if it omits $2$ it must contain
one of $3,4$ and therefore also $1$. Whenever there is no code $2$,
every label from $3$ on is above $1$, so gate $2$ may be replaced by
$3$. If there is no code $5$, gates $2,9$ alone suffice. Indeed,
a first exterior point with neither $2$ nor $4$ below it would have
to be above $3$, and the first point above $3$ with neither $2$ nor
$4$ below it has code $5$.

A row in \texttt{cert.txt} gives $n$, the $n$ codes, a type, and
nonnegative weights for the rank and inversion terms of Section 2.
When the type invokes a delayed bound, additional weights follow
for $j=8,\ldots,n$ in order. Round the constant part upwards to
thousandths and use the two indicators for the terms of $U_n(a)$.
The cases are as follows.
\begin{itemize}
\item Type $0$ uses the ordinary caps. If $d_5=7$ and no code $2$ or
$3$ is present in the prefix, it also uses the delayed bound for
the first such code, with $M_0=3.20$.
\item Types $1,2$ occur together when $d_5=7$ and no code $2$ or $3$
has yet occurred. For type $1$ take the first code $2$, with $M_0=2.80$.
If no such code exists, type $2$ takes the first code $3$, with
$M_0=3.20$ and gates $3,5,9$.
\item Types $4,5$ occur together when $d_5=3$ and no code $5$
has yet occurred. In the absence of code $5$ use type $4$ with
ordinary caps and gates $2,9$. Otherwise use type $5$ with the
delayed bound for the first code $5$ and $M_0=C_3$.
\item Type $6$ uses the last row of the tighter table.
Types $7,8$ together use the first and second rows, respectively,
according as code $2$ occurs or is absent. Type $8$ uses gates $3,5,9$.
\end{itemize}
For every root without a certificate at length nine, adjoin every
predecessor ideal with code greater than one. The checker requires
each resulting word to have the appropriate single row or both
members of a split. The program \texttt{check.cpp} uses the
insertion polynomial and positivity test of Section 6, counting
the mark according to the position of $a=2$ or $3$ as appropriate.

Six roots are covered at length nine by nine rows. The remaining
six roots give $136$ continuations, covered by $139$ rows.
The $148$ positive conditional sums contradict the nonpositive
expectation of the corresponding scores.

\section{Completing the case of fifth code seven}\label{lastpart}
It remains to handle $d_5=7$. Here $d=2$ and $b>0$ by Sections 4 and 5.
The files in \texttt{insert/} and \texttt{seven/} check this part.
We specify the full tree to make clear why the positive-$b$ hypothesis
suffices regardless of how far out the first occurrence of a small
code might be.

\subsection{First reductions}
Start at $0,0,1,1,7$. At every step adjoin every nonempty ideal
except the ideal $\{1\}$. The first exterior point has all of its
predecessors among the named labels. If these include $2$ they
contain gate $2$. Otherwise, since the exterior code cannot be
$0$ or $1$, they include $3$ or $4$ as well as $1$. Thus the default
gates are $2,5,9$ in mask notation. For the files \texttt{out7},
\texttt{out8} and \texttt{rough9} it suffices to observe that
when point $1$ is first in deadline order the second deadline must
be tied with it. When $1,2$ tie at the start we may put $2$ first.

For these three files use caps $C_1=1.5$ and $C_i=i+1.794$ for
$i>1$. In descending order $j=n,\ldots,3$, replace $C_{j-1}$ by the
minimum of itself and $C_j-0.666$. For every $i\prec j$ replace
$C_i$ by the minimum of itself and $C_j-1$. Also use
$C_i\gets\min(C_i,(C_j+R_i)/2)$ for $D_i=\varnothing,\{1\},\{2\}$
with $R_i=0,1.5,C_2$, respectively, rounding upper bounds up to
thousandths. This follows from uniform insertion. Each line gives $n$,
the codes, the rank weights in label order, then the incomparable
inversion weights in order of the larger and then the smaller label.
These are checked by \texttt{weights.py} and \texttt{safe.cpp}.

The new rows in \texttt{seven/rows.txt} start with a letter, the
length, two masks $U,q$ (zero by default), and the codes. All weights
are nonnegative integers, in the same order as before, with any
additional inequalities at the end in order of their label.
The basic caps are now $1.5$, $2.75$ if $d_6=7$ or $2.80$ otherwise,
then $i+D$. Use $D=1.794$ for type \texttt{a} and $D=1.688$ otherwise.
Apply the same decreasing-index updates through $j=2$, now allowing
$R_i=0$ for no predecessor, the current predecessor cap for a
singleton, and $3.20$ for $D_i=\{1,2\}$. These caps follow from
Sections 1, 3 and 7. Type \texttt{b} uses only these basic scores.

Type \texttt{a} has additional scores exactly when $n=9$ and
no code $2,3$ has appeared. Since $b>0$ there is a first such
label $y>9$. Use $x=y-1$ and
\[
 V=\pr(E_9(\{2\}))+\pr(f(9)<f(2)).
\]
Then $B=\pr(f(x)<f(2))\le V$. Section 8 gives the following additional
bounds for $j=8,9$.
\[
 h_j\le\begin{cases}
 9.27+0.70(j-8)+8.5V,&d_6=7,\\
 0.70j+3.685+11.2 V,&d_6\ne7 .
 \end{cases}
\]
For the second line use $M_0=3.20$ for $B\le0.12$ and the displacement
bound otherwise. The corresponding random scores use both indicators,
with the second one zero if $2\prec9$.

Here is the count at each level. The first group is given priority.
There are $2398$ verified rows in \texttt{rough9}, of which $2088$
are reached after the new eight-label tests.
\[
\begin{array}{c|rrrr}
 n&\text{visited}&\text{first group}&\text{new scores}&\text{left}\\\hline
 6&10&0&0&10\\
 7&139&72&0&67\\
 8&1314&1109&21&184\\
 9&4295&2088&2119&88
\end{array}
\]
Among the $88$ remaining words, the $35$ with $d_6=7$ are exactly
those in \texttt{early/parents}, treated in Section 9. The five with
$d_6=23$ and three with $d_6=31$ are the eight fifth-code-seven
words in \texttt{twelve/roots.txt}, treated in Section 12. This leaves
nine words with $d_6=2$ and $36$ with $d_6=3$.

\subsection{From ten labels to eleven}
The last $45$ words have $1350$ ten-label continuations.
Types \texttt{a} and \texttt{b} exclude $1330$ and $13$ of these,
respectively. Of the remaining seven, three use the type
\texttt{s} split below. The other four are
\[
 (0,0,1,1,7,3,31,s,r,t),\qquad
 s\in\{23,31\},\quad (r,t)\in\{(95,127),(127,95)\}.
\]
Suppose first that $D_{11}\subseteq[5]$. Take $x=10$, $y=11$
in \eqref{pxmain}. Then $D_y\subseteq D_7\subseteq D_{10}$,
$7\prec10$, and hence $m\ge1$. Also $M=M(D_y)\le h_7-1$.
Using the gap after $11$ and $h_{12}\le13.688$ gives
\[
 h_{10}\le M+\tfrac45\left(\frac{13.248-M}{1.0938}-\tfrac13\right)
                   -\tfrac16
          \le 9.260+0.269(h_7-1).
\]
Here the affine function has intercept below $9.257$ and slope
below $0.269$. For each of the four ten-label words, a type
\texttt{d} score uses the three additional bounds
\[
 h_i\le 8.991+0.269h_7-0.666(10-i),\qquad i=8,9,10 .
\]
The four certificates therefore cover all $40$ such eleventh-label
choices without needing the eleventh label in the insertion polynomial.

Of the other $84$ continuations, $80$ are excluded by type
\texttt{b} at length eleven. The remaining four have
\[
 (s,r,t,d_{11})\in\{(23,127,95,511),\ (31,127,95,511),\
                 (31,95,127,159),\ (31,95,127,191)\}.
\]
In each one, $D_{11}$ contains the ideal of mask $23$.

\subsection{Splitting on later codes at ten and eleven labels}
Fix $n=10$ or $11$. Let $A_q$ be the ideal of mask $q$, where
$q\in\{3,7,23\}$ and $A_q\subseteq D_n$. Assume some $y>n$ has
$D_y\subseteq A_q$. Put $x=y-1$. We have $x\parallel y$, as $x$
does not belong to $A_q$. Write
\[
 M=M(A_q),\quad \beta=\pr(E_n(A_q)),\qquad
 B=\pr(f(x)<\max_{v\in D_y}f(v)).
\]
Then $B\le\beta$, since $x$ is exterior or $x=n$ with
$A_q\subseteq D_x$. We have $M(D_y)\le M\le h_n-1\le h_x-1$.
Let $A=1.0938$ and $c=(1-3\beta)/(4-3\beta)$. If $\beta\le0.15$,
use \eqref{pxsharp}, omitting its nonnegative term involving $B$
inside the parentheses, and the gap after $y$. With displacement
$1.688$ these give
\[
 y-2.688\le h_x\le V(y)=M+
      \frac{(y+2.248-M)/A-1/3}{1+c}.
\]
Consequently $y-M\le15.136+35\beta$. Indeed, rearrangement bounds
$y-M-2.688$ by
\[
 \frac{(4-3\beta)(4.936-A/3)}{A(5-6\beta)-(4-3\beta)} .
\]
Subtract its numerator from its denominator times $12.448+35\beta$.
The resulting concave quadratic has endpoint values $0.000512$ and
$0.31172684$. The function $V(y)-0.70y$ is increasing, so evaluating
at the exact intersection of the two bounds on $h_x$ and using
four-label spacing gives
\[
 h_i\le 0.70i+0.30M+0.30(15.136+35\beta)-1.916
      =0.70i+0.30M+2.6248+10.5\beta\qquad (8\le i\le n).
\]
For masks $3,7,23$ use $M\le3.20$, $M\le h_5-1$ and $M=h_5$,
respectively. For $\beta\ge0.15$, each of the score bounds
below follows directly from $h_i\le i+1.688$ and $h_5\ge4$.

\medskip\noindent
\textbf{Type \texttt{p}.}
Set $n=11$ and $e_q=\pr(E_{11}(A_q))$.
We split on the assertions
\[
  L(q):\quad \text{some } y>11 \text{ satisfies } D_y\subseteq A_q
\]
for $q=3,7,23$. These assertions are nested since the masks
correspond to nested ideals. Type \texttt{p} with parameters $U,q$
assumes $\neg L(U)$ when $U\ne0$ and $L(q)$ when $q\ne0$.
The former assumption allows all nonempty ideals except code $1$
and ideals contained in $A_U$ as the predecessor set of the first
exterior point. Only inclusion-minimal eligible ideals need be used
as gates. The latter assumption supplies the following extra caps,
for $8\le i\le11$, using $E_{11}(A_q)$ in the score.
\[
\begin{array}{c|l}
 q&\text{upper bound on }h_i\\\hline
 3&0.70i+3.685+12e_3\\
 7&0.70i+2.325+0.30h_5+17e_7\\
 23&0.70i+2.625+0.30h_5+15e_{23}
\end{array}
\]
For each of the four words use $(U,q)=(7,23),(23,0)$.
For $d_{11}=159$ use $(0,3),(3,7)$ in addition.
For each of the other three words use $(0,7)$ in addition.
These alternatives exhaust the possibilities. In particular absence
of a small predecessor set is needed only when it has been explicitly
excluded by the branch condition.

\medskip\noindent
\textbf{Type \texttt{s}.}
The remaining three ten-label words are
\[
 (0,0,1,1,7,3,31,31,95,r),\qquad r\in\{31,55,63\}.
\]
Each has $A_7\subseteq D_{10}$. If some $y>10$ has $D_y\subseteq A_7$,
use the additional bounds at ten labels
\[
 h_i\le 0.70i+2.325+0.30h_5+11\pr(E_{10}(A_7)),\quad 8\le i\le10 ,
\]
proved above. The parameters in the file are $(0,7)$.
In the complementary case, every later predecessor ideal contains a
point outside $A_7$. Use $(7,0)$, with the ordinary scores and
the resulting restricted gates. For $r=31$ this suffices at ten labels.
For $r=55,63$ adjoin every eligible eleventh code and apply the same
restriction to the remaining exterior. There are $57$ such extensions
in all. These are the last cases.

\subsection{A worked insertion certificate}
Consider the first type \texttt{d} row. We have
\[
   (d_1,\dots,d_{10})=(0,0,1,1,7,3,31,23,95,127)
\]
and are testing the hypothesis $D_{11}\subseteq[5]$.
With $I_j=\mathbf 1_{\{f(j)<f(j-1)\}}$ its score, before the
integer scaling, is
\[
 162\sum_{i=1}^{10}(f(i)-C_i)
 +\sum_{j=5}^{10}v_j(I_j-1/3)
 +12750\big(f(10)-0.269f(7)-8.991\big),
\]
where
\[
\begin{aligned}
 1000C&=(1500,2800,4094,5094,6688,7444,8688,9688,10688,11688),\\
 (v_5,\ldots,v_{10})&=(112705,429996,335782,24479,10267,72399).
\end{aligned}
\]
The last term uses the bound just derived from $7\prec10$ and
$D_{11}\subseteq D_7$. In particular, the negative coefficient on
$f(7)$ after expansion is intentional. The expectation must be
nonpositive.

As a small example of the conditional calculation fix deadline one
for point $2$ and give each other point deadline $1+z$. Let $F(z)$
denote the sum of the scores scaled by $3000$ over all insertions.
Direct enumeration at $z=0$ gives $520$ insertions
and $F(0)=4\,886\,964\,160$. For $z=1$ there are $4574$ insertions
and $F(1)=201\,314\,062\,892$. The polynomial has degree at most
ten, so eleven evaluations recover it via forward differences. The
coefficients of $\binom zk$ in order $k=0,\ldots,10$ are
\[
\begin{aligned}
 &4886964160,\ 196427098732,\ 1352159672152,\ 4442201604780,\\
 &8686086921320,\ 11032929996140,\ 9422777244192,\ 5413992320692,\\
 &2020534685800,\ 444964830280,\ 44070363000 .
\end{aligned}
\]
This proves positivity for that entire family of deadlines. The
verifier checks all other families, including unequal later
deadlines and the other two choices of gate.

The optional check in \texttt{seven/spot.py} counts insertions by
an independent recursion for individual deadlines. A state consists
of the set of named points already placed and the number of exterior
points passed. One may append an available named point, charging its
actual rank and its inversions with smaller unplaced labels, or pass
the next exterior point if all deadlines allow it. On the first such
pass charge the event indicator if any member of the marked set
remains. Keeping both the number of paths and their score sum at
each state gives the values above. This check illustrates and tests
the implementation. The proof uses positivity for all deadlines.

\subsection{Verification and conclusion}
For this last tree \texttt{seven/check.py} visits all continuations
and validates the handoffs to the other two lists. It expands each
row into signed coefficients on the ranks, the inversion indicators,
the event, and the constant, multiplied by $3000$. The C++ checker
\texttt{seven/pivot.cpp} recomputes the conditional polynomials of
Sections 2 and 6. It includes all deadline orders starting with
an eligible gate. Each row must have strictly positive conditional
sum on the whole nonnegative integer orthant. The same argument
applies to each earlier use of conditional insertion.
In total \texttt{seven/rows.txt} has $3641$ rows.
For clarity, the finite computation distinguishes counting a prefix
from counting a score. A prefix with two complementary cases may use
two different scores at that same length. The counts of rows are
\[
\begin{array}{c|rrrrr|r}
 n & \texttt{a} & \texttt{b} & \texttt{d} & \texttt{p} & \texttt{s} &\text{total}\\\hline
 8&21&0&0&0&0&21\\
 9&2106&13&0&0&0&2119\\
 10&1330&13&4&0&4&1351\\
 11&0&80&0&13&57&150
\end{array}
\]
The verification uses the integer weights alone. It is independent of the linear programming search that found them.

From the root of the \verificationrepo{GitHub repository}, run
\mbox{\texttt{python3 replay.py}}. The script restores the working
files and runs \texttt{bash verify.sh}.
This checks the rank estimates, the stopped-prefix calculation and
the insertion certificates. For example, an
uncovered child of even one of the four ten-label words would cause
the traversal in \texttt{seven/} to fail. The replay also checks the
consistency of the lists transferred between the different
calculations. All successful terminal tests use integers or rationals.

The table counts the insertion certificates in the main proof.
Rows include certificates checked in the first group even when a
shorter prefix suffices. Orders count the admissible deadline
permutations summed over certificates. Leaves count terminal
polynomial tests. The totals exclude the calculations in
Appendices~\ref{hex:rank} and~\ref{hex:min}, including the $831$
insertion rows in Section~\ref{min:results}.
\[
\begin{array}{l|r|r|r}
 \text{directory}&\text{rows}&\text{orders}&\text{leaves}\\\hline
 \texttt{opening}&7193&1\,902\,419&10\,235\,439\\
 \texttt{third}&972&265\,248&427\,744\\
 \texttt{bzero}&1326&389\,833&828\,772\\
 \texttt{five}&1319&516\,560&878\,884\\
 \texttt{twelve}&148&84\,120&134\,819\\
 \texttt{early}&275&124\,186&203\,299\\
 \texttt{insert}&3579&965\,122&1\,753\,165\\
 \texttt{seven}&3641&2\,119\,967&4\,590\,420\\\hline
 \text{total}&18\,453&6\,367\,455&19\,052\,542
\end{array}
\]
The C++ programs use either arbitrary precision or bounded integer
arithmetic. For example, in \texttt{seven/pivot.cpp} let $H$ be
$n$ times the sum of the absolute rank coefficients plus the absolute
values of all remaining coefficients. The initial check requires
$2H$ times the number of named orders to fit in a signed $64$-bit
integer. Each partial sum uses any named order at most once. The
double suffix sums and their differences are bounded by the same
estimate. Prior to subdivision there are at most $208012$ occupancy
vectors for $n\le12$ (enumerate the weak compositions with initial
partial sums at least $1,2,\ldots,n$). Each contributes at most
$13$ terms of absolute value below $2^{63}$. Conversion to the
binomial basis multiplies the sum of absolute values by at most
$2^{12}$, so the result fits in signed $128$-bit integers. Each
translation tests for overflow. The neighbor payments bound the
magnitudes used in products by $2^{109}$ and $k$ by $2^{14}$.
A verifier failure cannot be used as an exclusion.

\medskip\noindent\textbf{Conclusion.} Suppose now that a finite nonchain has $\delta(P)<1/3$. The reduction in Section 1 and
the opening lemma require the first five codes treated in this proof.
Section 5 excludes $b=0$. For fifth codes $2,3,5$ the calculation
of Sections 10--12 covers both alternatives for the number of children.
For fifth code $7$, Section 4 forces exactly two children. The tree
just verified, including its transfers to Sections 9 and 12, excludes
all such counterexamples. This proves Theorem~\ref{main}.
\hfill$\square$

\clearpage
\appendix
\numberwithin{equation}{subsection}
\numberwithin{table}{section}
\renewcommand{\theHequation}{hex.\theHsubsection.\arabic{equation}}
\renewcommand{\theHtable}{hex.\theHsection.\arabic{table}}
\renewcommand{\theHHexTheorem}{hex.\theHsubsection.\arabic{HexTheorem}}
\makeatletter
\def\leftmark{\expandafter\@firstoftwo\botmark{}{}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{.7\linespacing\@plus\linespacing}{.45\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{.5\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\makeatother

\clearpage
\markboth{A GAP ABOVE ONE THIRD IN LARGE WIDTH}{A GAP ABOVE ONE THIRD IN LARGE WIDTH}
\section{A gap above one third for posets of width at least 32}\label{hex:rank}
\begin{quotation}
\small\noindent\textsc{Summary.} We give a computer-assisted proof that every finite poset of width at
least $32$ has balance constant greater than $0.333334$. For each point,
consider the probability that it occurs as soon as all its predecessors
have appeared. These probabilities sum to at most one on an antichain.
At small balance constant we show that each exceeds $1/32$. The proof
uses a uniform bound on the displacement of mean ranks, derived by a finite recurrence with integer arithmetic.
\end{quotation}

\subsection{The result}
Let $f$ be a uniformly random linear extension of a finite poset
$P$ of order $n\ge2$, with ranks starting at one. Write $x\prec y$ for strict order
in $P$, $x\Hexinc y$ for incomparability and $w(P)$ for the size of
a largest antichain. Put
\[
 \delta(P)=\max_{x\ne y}\min\{\HexPrb(f(x)<f(y)),\HexPrb(f(y)<f(x))\},
 \qquad \Hexcut=0.333334=\frac13+\frac1{1\,500\,000}.
\]
All terminating decimals in this appendix denote exact rational numbers.

\begin{HexTheorem}\label{rank:thm:main}
For every finite poset $P$,
\[
              \boxed{\,w(P)\ge32\quad\Longrightarrow\quad
                    \delta(P)>\frac13+\frac1{1\,500\,000}.\,}
\]
\end{HexTheorem}

There is no connectedness hypothesis. For the application to limiting
distances, let $\mathcal P_N$ consist of posets of order at least $N$
and width at least $32$ with connected incomparability graph. Define
\begin{align*}
 \alpha_\infty^{(\ge32)}
   &=\lim_{N\to\infty}\inf_{P\in\mathcal P_N}|\delta(P)-\Hexbal|,\\
 \alpha_{\infty,+}^{(\ge32)}
   &=\lim_{N\to\infty}\inf_{\substack{P\in\mathcal P_N\\\delta(P)>1/3}}
      \big(\delta(P)-\Hexbal\big).
\end{align*}

\begin{HexCorollary}\label{rank:cor:alpha}
The absolute and one-sided limiting distances on this class satisfy
\[
 \alpha_\infty^{(\ge32)}
   =\alpha_{\infty,+}^{(\ge32)}\ge\frac1{1\,500\,000}>0.
\]
\end{HexCorollary}
\begin{proof}
The theorem puts every member of $\mathcal P_N$ strictly above the
cutoff, so the two infima agree for each $N$. The classes contain
arbitrarily large antichains. The infima are nondecreasing, and taking
the limit preserves the weak lower bound.
\end{proof}

We prove the contrapositive of Theorem~\ref{rank:thm:main}. An antichain
of size $32$ forces one point to have a small probability of appearing
immediately. That point would have to be far, in mean rank, from both
its neighbors. A bound on mean ranks makes this impossible.

\clearpage
\subsection{Immediate appearance and antichains}\label{rank:sec:flow}
For $x\in P$ write $D_x=\{z:z\prec x\}$ and $U_x=\{z:x\prec z\}$.
Use the ranks $0,n+1$ for the maximum of an empty predecessor set
and the minimum of an empty successor set, respectively. Define
\[
 T_x=\max_{z\in D_x}f(z),\qquad S_x=\min_{z\in U_x}f(z),\qquad
 a_x=\HexPrb(f(x)=T_x+1).
\]
For a minimal point, $a_x$ is its first-place probability. We also use
\[
 h_x=\HexE f(x),\qquad w_x=\HexE(f(x)-T_x),\qquad \mu_x=1/a_x .
\]
Here $w_x$ denotes an expected waiting time, while $w(P)$ denotes width.

\begin{HexLemma}[Uniform insertion]\label{rank:lem:insert}
Erase $x$ from the random extension. Let $J_x$ be the number of slots
in the resulting list in which $x$ can legally be inserted. Then
\begin{align}
 a_x&=\HexE(1/J_x)=\HexPrb(f(x)=S_x-1),\label{rank:eq:early}\\
 w_x&=\HexE(S_x-f(x))=(1+\HexE J_x)/2\ge(1+\mu_x)/2.\label{rank:eq:wait}
\end{align}
For any other $y$ and integer $k\ne0$,
\begin{equation}\label{rank:eq:cap}
            \HexPrb(f(y)-f(x)=k)\le\min(a_x,a_y).
\end{equation}
\end{HexLemma}
\begin{proof}
Conditional on the erased list, the original extension is uniform
over the $J_x$ consecutive slots between its two constraints. Each
extreme slot has probability $1/J_x$. The distances from the two
constraints have the same conditional mean $(1+J_x)/2$. Average
and use Jensen's inequality. Each specified nonzero distance to $y$
can occur in at most one slot, giving the cap $a_x$. Erasing $y$
instead gives the other cap. All expectations here use the distribution
of the erased list induced by the original uniform extension.
\end{proof}

\begin{HexLemma}[Antichain inequality]\label{rank:lem:flow}
For every antichain $A\subseteq P$ we have $\sum_{x\in A}a_x\le1$.
\end{HexLemma}
\begin{proof}
Adjoin a bottom $\widehat0$ and a top $\widehat1$, with ranks $0,n+1$.
On each upward cover edge $u\lessdot v$ put the weight
\[
                     c(u,v)=\HexPrb(f(v)=f(u)+1).
\]
A predecessor immediately before $x$ is its last predecessor and
is covered by $x$. The analogous assertion holds
for successors. Hence~\eqref{rank:eq:early} gives
\[
      \sum_{u\lessdot x}c(u,x)=a_x=\sum_{x\lessdot v}c(x,v).
\]
The total weight leaving $\widehat0$ is one. Decompose this unit flow
into weighted paths from $\widehat0$ to $\widehat1$, by repeatedly
subtracting the smallest edge weight along a positive path. Each path
is a chain and meets $A$ at most once. Sum its weight over the paths.
\end{proof}

It remains to show that $\delta(P)\le\Hexcut$ implies $a_x>1/32$
for every $x$. By~\eqref{rank:eq:cap}, a small value of $a_x$
bounds the probability of each possible rank difference involving
$x$. Proposition~\ref{rank:prop:inverse} turns this bound into a
lower bound on the gap in mean ranks.

\clearpage
\subsection{The distribution of a rank difference}\label{rank:sec:dist}
For incomparable points $x,y$ put
\[
 D=f(y)-f(x),\qquad d=h_y-h_x,\qquad p=\HexPrb(D<0),\qquad b_j=\HexPrb(D=j).
\]
A list with $x$ immediately before $y$ exists by first listing the
ideal $D_x\cup D_y$ in extension order, then $x,y$, then the rest. Interchange gives $b_1=b_{-1}>0$.
Write $\ell=p/b_1\ge1$ and $r=1+1/\ell$.

\begin{HexLemma}\label{rank:geom:mad}
For $j\ge1$ one has $b_j\le b_1r^{j-1}$. For every integer $j\ge0$,
\begin{equation}\label{rank:geom:growth}
 \HexPrb(D\le j)\le pr^j,\qquad \HexE\Hexpos{j-D}\le p\ell r^j .
\end{equation}
Moreover $p<1/e$ implies $d>0$.
\end{HexLemma}
\begin{proof}
Place independent exponential spacings of mean one along the random
extension, including an initial spacing from zero and a final one to
a variable ceiling $R$. Write $Z_v$ for the time of $v$. The joint
density of the times and the ceiling is proportional to
\[
    e^{-R}\mathbf1\{0\le Z_v\le R\ (v\in P),\
                       Z_u\le Z_v\ \text{if }u\prec v\}.
\]
Indeed the change from spacings to ordered coordinates has determinant
one on every ordering. The density is log-concave on its convex support.
By Pr\'ekopa's theorem~\cite{Pre}, the distribution function $F(t)$ of
$Z_y-Z_x$ is log-concave, by adjoining the constraint $Z_y-Z_x\le t$
and integrating out the times.

Conditional on $D=j>0$, the difference is a sum of $j$ exponential
spacings. Thus $F(0)=p$, and for $t>0$,
\[
             F'(t)=e^{-t}\sum_{j\ge1} b_j\,t^{j-1}/(j-1)! .
\]
At zero the left derivative $b_{-1}$ equals the right derivative
$b_1$. Thus $F'(0)=b_1$ and
$F''(0+)=b_2-b_1$. The tangent inequality for $\log F$ and its
right second derivative give
\[
              F(t)\le pe^{t/\ell},\qquad p(b_2-b_1)\le b_1^2 .
\]
It follows that $b_2\le b_1r$. The Kahn--Saks inequality
\cite[Theorem 2.5]{KS} makes $(b_j)_{j\ge1}$ log-concave. Its positive
support is an interval. Indeed, impose $x\prec y$ and connect any
two extensions by adjacent swaps of incomparable points, moving the
desired first point to the front and repeating. Each swap changes
$D$ by at most one. Thus $b_j\le b_1r^{j-1}$ by successive ratios.

Summing gives the first bound in~\eqref{rank:geom:growth}. Conditional on $D$, the time
difference has mean $D$ and the same sign. Hence
\[
          \HexE\Hexpos{-D}=\int_{-\infty}^0 F(t)\,dt\le p\ell .
\]
Adding $\sum_{k=0}^{j-1}\HexPrb(D\le k)$ gives the second bound.
Finally $F(t)\le\min(1,pe^{t/\ell})$ says that $Z_y-Z_x$ stochastically
dominates $\ell(\log(1/p)-E)$, where $E$ is exponential of mean one.
Thus $d\ge\ell(\log(1/p)-1)$.
\end{proof}

When $\delta(P)\le0.333334<1/e$, label the points by increasing $h_i$.
The lemma makes the means distinct and gives $\HexPrb(f(j)<f(i))\le
\delta(P)$ for $i<j$. Comparable pairs have this property directly.

\clearpage
\subsection{Small immediate probability forces a large gap}\label{rank:sec:pair}
\begin{HexProposition}\label{rank:prop:inverse}
Suppose $\HexPrb(f(y)<f(x))\le\Hexcut$, set $s=1-\Hexcut$, and let
$\mu$ be either $\mu_x$ or $\mu_y$. If $x\prec y$, then
$d=h_y-h_x\ge(1+\mu)/2$. If $x,y$ are incomparable, then
\begin{equation}\label{rank:eq:inverse}
 d\ge\max\left\{\frac{s^2\mu}{2}+\frac{s}{2}-\Hexcut\ell,\
               0.07254\mu+\frac12-\frac{1}{4\ell}\right\}.
\end{equation}
\end{HexProposition}
\begin{proof}
For $x\prec y$, the difference $f(y)-f(x)$ dominates both
$S_x-f(x)$ and $f(y)-T_y$, so apply~\eqref{rank:eq:wait}.
Otherwise put $u_j=\Hexcut r^j$ for integers $j\ge0$.
By~\eqref{rank:geom:growth}, $\HexPrb(D\le j)\le u_j$. Each larger distance
has probability at most $1/\mu$ by~\eqref{rank:eq:cap}, so
\[
 \HexE\Hexpos{D-j}=\sum_{k\ge0}\HexPrb(D>j+k)
 \ \ge\sum_{k\ge0}\Hexpos{1-u_j-k/\mu}
 \ \ge\frac{\mu}{2}\Hexpos{1-u_j}^{\,2}+\frac12\Hexpos{1-u_j}.
\]
The last inequality is the trapezoid bound for a convex function,
integrated over the nonnegative half-line. Subtract
$\HexE\Hexpos{j-D}\le\ell u_j$ and add $j$ to obtain
\begin{equation}\label{rank:eq:packed}
 d\ge j-\ell u_j+\frac{\mu}{2}\Hexpos{1-u_j}^{\,2}+\frac12\Hexpos{1-u_j}.
\end{equation}
The first bound in~\eqref{rank:eq:inverse} is the case $j=0$.

For the second take $t=0.6191$. Choose a random index $J$ on the
two consecutive integers for which the values $u_j$ bracket $t$,
with $\HexE u_J=t$. Averaging~\eqref{rank:eq:packed} and using convexity gives
\begin{equation}\label{rank:eq:inter}
 d\ge \HexE J-\ell t+\mu(1-t)^2/2+(1-t)/2.
\end{equation}
If $v$ is the lower of the two values, their difference is $v/\ell$,
so $\operatorname{Var}(u_J)\le v^2/(4\ell^2)$. Taylor's inequality
about $t$, with $(\log u)''\ge-1/v^2$ on the interval, gives
\[
 \HexE J=\frac{\HexE\log u_J-\log\Hexcut}{\log r}
        \ge\frac{\log(t/\Hexcut)-1/(8\ell^2)}{\log r}.
\]
We use the elementary bounds
\[
 \log(t/\Hexcut)>t,\qquad
 \ell+\tfrac12-\frac1{12\ell}\le\frac1{\log r}\le\ell+\tfrac12 .
\]
For the first, take the first five terms of the series
$2\sum_{k\ge0}z^{2k+1}/(2k+1)$ with $z=(t-\Hexcut)/(t+\Hexcut)$.
For the other two use $z=1/(2\ell+1)$ in this series for $\log r$.
Bound it between $2z$ and $2z(1+z^2/(3(1-z^2)))$ and invert,
using $1/(1+b)\ge1-b$ for $b\ge0$. The error in the resulting lower
bound is $z/(6(1-z^2))=(2\ell+1)/(24\ell(\ell+1))\le1/(12\ell)$.
Consequently
\[
 \HexE J\ge t(\ell+\tfrac12)-\frac{t/12+3/16}{\ell}
       >t(\ell+\tfrac12)-\frac1{4\ell}.
\]
Now $(1-t)^2/2=0.072542405>0.07254$, so~\eqref{rank:eq:inter}
gives the second bound.
\end{proof}

\clearpage
\subsection{Why the cutoff is 32}\label{rank:sec:finish}
The only global estimate we need concerns the displacement of a point
from its label when the points are sorted by mean rank.

\begin{HexTheorem}[Mean-rank displacement]\label{rank:geom:main}
If $\delta(P)\le0.333334$, then $|h_i-i|\le1.79301$ for every $i$.
\end{HexTheorem}

We give the proof in Sections~\ref{rank:app:span}--\ref{rank:app:dp}.
The slightly weaker bound $1.8$ suffices here.

\begin{proof}[Proof of Theorem~\ref{rank:thm:main}]
Suppose $\delta(P)\le\Hexcut$. Set $h_0=0$, $h_{n+1}=n+1$ by adjoining
a bottom and a top. They do not affect the old ranks under this
numbering. For each $i\in[n]$, Theorem~\ref{rank:geom:main} gives
\[
 (h_i-h_{i-1})+(h_{i+1}-h_i)
     =h_{i+1}-h_{i-1}\le2+2(1.8)=5.6 .
\]
Thus one of the two adjacent gaps is at most $2.8$. Choose that pair
and call its points $x,y$ in increasing mean rank. By Section~\ref{rank:sec:dist}
the probability of the reverse order is at most $\Hexcut$.

Suppose $a_i\le1/32$, so $\mu_i\ge32$. A comparable pair has gap at
least $(1+32)/2=16.5$ by~\eqref{rank:eq:wait}. This also covers an endpoint
at the floor or ceiling. For an incomparable pair, apply
Proposition~\ref{rank:prop:inverse} with $\mu=\mu_i$.
\begin{itemize}
\item If $\ell\le13$, the first bound gives
\[
 d\ge\frac{32(1-\Hexcut)^2}{2}+\frac{1-\Hexcut}{2}-13\Hexcut
        =3.111087888896>2.8.
\]
\item If $\ell\ge13$, the second gives
\[
 d\ge 0.07254\cdot32+\frac12-\frac1{52}>2.802>2.8 .
\]
\end{itemize}
Each case contradicts the choice of the pair. Therefore $a_i>1/32$
for every point. For a maximum antichain $A$, Lemma~\ref{rank:lem:flow} gives
\[
                        1\ge\sum_{i\in A}a_i>\frac{w(P)}{32}.
\]
This proves $w(P)\le31$ and hence the theorem.
\end{proof}

\subsubsection*{Scope}
In any sequence with $\delta(P)\to1/3$, the widths
are eventually at most $31$, irrespective of the direction of approach.
This argument leaves width $31$ open.

\subsubsection*{The displacement estimate}
We use the cutoff $0.333334$ throughout the proof of
Theorem~\ref{rank:geom:main}. In particular, Section~\ref{rank:app:wait} proves
\[
 h_{i+1}-h_i\ge
 \max\{0.387+0.0735(w_i+w_{i+1}),\ 0.44+0.0938\max(w_i,w_{i+1})\}.
\]
Combining this inequality with the weighted count in
Section~\ref{rank:displacement} and the recurrence in
Section~\ref{rank:app:dp} gives the bound $1.79301$ for every
order of the poset. Instructions for reproducing the computation
appear at the end of this appendix.

\clearpage

\subsection{Two elementary estimates for a pair}\label{rank:app:span}
Throughout Sections~\ref{rank:app:span}--\ref{rank:app:dp} assume $\delta(P)\le q=\Hexcut=0.333334$.
Our goal
is Theorem~\ref{rank:geom:main}. We first show that neighboring mean ranks
are separated, then relate this separation to the waiting times.
The final step bounds the displacement at a label of maximum displacement.

For incomparable $x,y$ with $h_x<h_y$, use $D,d,p,b_j,\ell,r$
from Section~\ref{rank:sec:dist}. Put
\[
 L_j(\ell)=j-q\ell(1+1/\ell)^j\quad(j\ge1),\qquad
 L_0(\ell)=2.5-q(\ell+2.5+2/\ell).
\]
The index zero denotes a separate bound.

\begin{HexLemma}\label{rank:lem:one}
We have $d\ge L_j(\ell)$ for every $j\ge0$. Also
\begin{equation}\label{rank:eq:input}
                d\ge0.49+0.0986\ell,\qquad d>0.6666 .
\end{equation}
\end{HexLemma}
\begin{proof}
For $j\ge1$, the inequality follows from
$d\ge j-\HexE\Hexpos{j-D}$ and~\eqref{rank:geom:growth}.
For $j=0$ we prove $b_2\le b_1+b_3$. From each list with $D=1$,
count legal ways to move $x$ one place earlier or $y$ one place
later by an adjacent swap. Every list with $D=2$ is reached, since
the point between $x$ and $y$ is incomparable with at least one of
them. If both moves are possible, performing both gives a list with
$D=3$ from which the original list is recovered by reversing both
moves. Thus the number of legal moves is at most the number of lists
with $D=1$ plus the number with $D=3$.

Thus $b_2\le b_1+b_3\le 1-p-b_2$, so $b_2\le(1-p)/2$. Hence
\[
 \HexE D_+\ge2(1-p)-b_1+\HexPrb(D\ge3)
       \ge2.5(1-p)-2b_1 .
\]
Subtract $\HexE\Hexpos{-D}\le p\ell$ and use $b_1=p/\ell$ to get $d\ge L_0(\ell)$.

For the linear bound consider the upper envelope of $L_j$ for $j\ge1$.
Each $L_j$ is concave in $\ell$, and $L_{j+1}-L_j=1-qr^j$.
Thus the envelope consists of concave arcs with endpoints $1$ and
$\ell_j=(q^{-1/j}-1)^{-1}$ for $j\ge2$. The envelope takes the value
$0.666664$ at $1$ and $j-\ell_j$ at $\ell_j$.
For real $j\ge2$ put $v=\log(1/q)/j$. Then
\[
 \frac{d\ell_j}{dj}=
 \frac{1}{\log(1/q)}\left(\frac{v}{2\sinh(v/2)}\right)^2
 \le\frac1{\log(1/q)}<\frac1{1.0986}.
\]
Consequently $j-1.0986\ell_j$ increases and its value at $2$ exceeds
$0.49$. Concavity now gives the linear bound on each arc.

Finally if $d\le0.6666$, the linear bound gives $\ell<2$.
On $[1,1.005]$, $[1.005,1.62]$, $[1.62,2]$ use $L_2,L_0,L_3$
respectively. Each is concave and exceeds $0.6666$ at both endpoints.
\end{proof}

For a comparable pair the gap is at least one. Thus $h_{i+1}-h_i
\ge0.6666$ holds throughout, including the two boundary gaps.

\clearpage
\subsection{How waiting times control the gaps}\label{rank:app:wait}
\begin{HexProposition}\label{rank:imp:main}
If $h_x<h_y$, then
\[
 h_y-h_x\ge\max\{0.387+0.0735(w_x+w_y),\ 0.44+0.0938\max(w_x,w_y)\}.
\]
\end{HexProposition}
When $x\prec y$, the gap is at least $\max(w_x,w_y)\ge1$,
which suffices. Assume henceforth that $x,y$ are incomparable.
We use $W=w_x+w_y$ and $a=b_1=p/\ell$ locally in this appendix.
The symbol $a$ here is a pair probability and differs from $a_x$.
By Lemmas~\ref{rank:geom:mad} and~\ref{rank:lem:one}, for $j\ge1$,
\begin{equation}\label{rank:imp:growth}
 b_j\le ar^{j-1},\quad \HexE\Hexpos{j-D}\le p\ell r^j,\quad
 d\ge\max\{L_j(\ell),L_0(\ell)\}.
\end{equation}
\subsubsection{Two random insertions}
For $1/2\le\theta<1$ and $s=1-\theta$ put
\[
 \Phi(t)=\theta\Hexpos t+s\Hexpos{-t},\qquad
 C=s\left(1-\tfrac23\sqrt{2s}\right).
\]
Take $h=j+u$ with integer $j\ge1$ and $0\le u<1$. Define
\[
 G= r^j(\ell+u)+\frac{r^{j-1}}{6\ell}
                   \big((1-u)^3+ru^3\big).
\]

Let $G_*=G-c(r^j-1-j/\ell)$ for $c$ as in the next lemma.
\begin{HexLemma}\label{rank:imp:slots}
For every $0<c\le C$,
\begin{equation}\label{rank:imp:slotineq}
 c\big(W-2-2p+a\big)\le
          pG_*+\theta(d-h)-s\big(2p+a(h-1)\big).
\end{equation}
\end{HexLemma}
\begin{proof}
Erase $x,y$ from a uniformly random full extension and condition
on the resulting list. Its law weights each list by the number of
legal reinsertions. The insertion intervals contain $m\le L$
slots, with $o$ in common. Write
\[
 K=(m+L)/2,\qquad \varepsilon=o/(mL+o).
\]
Since $x,y$ are incomparable, all $mL$ slot pairs are legal.
Each common slot allows both orders, giving $mL+o$ equally likely
placements. Let $V$ be the slot for $y$ minus that for $x$ when the
slots are chosen independently and uniformly. To sample $D$, with
probability $1-\varepsilon$ use $V+\operatorname{sgn}(V)$, taking
a fair sign at zero. With probability $\varepsilon$ choose a
uniform common slot and order $x,y$ by a fair coin. Thus each order
in a common slot gets half its mass from each part. In particular
\[
 \HexE\varepsilon=a,\qquad
 \HexE\big[(1-\varepsilon)\HexPrb_0(V=j-1)\big]=b_j\quad(j\ge1),
\]
where the subscript zero denotes conditioning on the shorter list.
For $j=1$, both sides in the second identity equal $\HexE\varepsilon$.

By~\eqref{rank:eq:wait}, $W$ is the expectation of
$\big((S_x-T_x)+(S_y-T_y)\big)/2$. Conditional on the shorter list,
this last variable has mean $(K+1)(1+\varepsilon)$. Indeed
the rank distance across the interval of $m$ slots is $m+1$ plus
one when the other point falls in the overlap, which has probability
$o(m+1)/(mL+o)$. The same computation applies to $L$.
Thus $W=\HexE[(K+1)(1+\varepsilon)]$.

The $o^2$ pairs of common slots contribute zero in total to
the conditional mean sign, by symmetry. Consequently
\[
 2\big[1-(K+1)\varepsilon\big]-\HexE_0\operatorname{sgn}(D)
 \ge 2\big[1-(K+1)\varepsilon\big]
 -(1-\varepsilon)\left(1-\frac{o^2}{mL}\right)
 =\frac{(m-o)(L-o)}{mL+o}.
\]
This last fraction is at least
$\sum_{k=2}^j(\HexPrb_0(D=k)-\varepsilon)$.
Indeed let $C_t$ count the ordered pairs of slots with difference $t$.
Then $C_0=o$ and $\HexPrb_0(D=k)=C_{k-1}/(mL+o)$ for $k\ge2$.
As $t$ varies, the sequence $C_t$ rises by unit steps from zero to
$m$, stays there for $L-m+1$ terms, and falls by unit steps to zero.
Hence $\sum_{t\in\mathbb Z}(C_t-o)_+=(m-o)(L-o)$.
Since the mean sign is $1-2p$, we obtain
\begin{equation}\label{rank:imp:sign}
 \HexE[(1-\varepsilon)K]
 =W-3+a+2\HexE[1-(K+1)\varepsilon]
 \ge W-2+a-2p+\sum_{k=2}^j (b_k-a).
\end{equation}

\clearpage
To estimate the loss $\Phi$, add to $V$ the sum $N$ of two independent
uniforms on $[-1/2,1/2]$, independent of the slot choices.
By symmetry $V+N$ has the law of the difference of two independent
continuous uniforms on intervals of lengths $m,L$. For any real $z$,
\[
                   \HexE_0\Phi(V+N-z)\ge CK .
\]
Indeed, absorbing the difference of the centers into a new offset
$t$, the argument of $\Phi$ has the law of $mU_1-LU_2-t$ for independent
centered unit uniforms $U_1,U_2$. At fixed $t$ the expectation is
convex and symmetric in $m,L$, so at fixed sum it is minimized at $m=L=K$.
The difference then has density $(K-|v|)_+/K^2$. For $0\le t\le K$
the loss has mean $st+(K-t)^3/(6K^2)$ by integration. It has derivative
zero at $t=K(1-\sqrt{2s})$, where the mean is $CK$. This is a global
minimum by convexity in $t$.

Take $z=h-1$. At fixed $V$, the increase in expected loss from adding
$N$ equals $(1-|V-z|)_+^3/6$ by the triangular density of $N$.
Only $V=j-1$ and $V=j$ can contribute. Also passing from $V-z$ to $D-h$
in the first part of the mixture leaves the loss unchanged for positive
sign and increases it by $2s$ for negative sign. In the second part,
the loss is $s(h-1)$ plus $2s$ for negative sign. Therefore
\[
 \HexE\Phi(D-h)\ge c\,\HexE[(1-\varepsilon)K]
        -\frac{(1-u)^3 b_j+u^3 b_{j+1}}6
        +s\big(2p+a(h-1)\big).
\]
On the other hand $\HexE\Phi(D-h)=\theta(d-h)+\HexE\Hexpos{h-D}$,
and $\HexE\Hexpos{h-D}\le p\ell+ph+\sum_{k=1}^j(h-k)b_k$.
Substitute~\eqref{rank:imp:sign} above and move the sum involving $b_k$ to
the right in the resulting upper bound for $c(W-2+a-2p)$.
Keep $b_1=a$ fixed. The coefficients of $b_k$ for $2\le k<j$
are $h-k-c>0$. At $k=j\ge2$, use $u+(1-u)^3/6\ge1/6\ge c$.
The coefficient of $b_{j+1}$ is $u^3/6$. We may therefore replace
each $b_k$ by $ar^{k-1}$. Summing the geometric series turns the bound
for $\HexE\Hexpos{h-D}$ into $pr^j(\ell+u)$ and
$\sum_{k=2}^j(b_k-a)$ into $p(r^j-1-j/\ell)$.
This gives~\eqref{rank:imp:slotineq}.
\end{proof}

\begin{HexLemma}\label{rank:imp:single}
For $w=\max(w_x,w_y)$ we have
\[
 \theta s(w-1/2)\le pG+\theta(d-h)-sp .
\]
\end{HexLemma}
\begin{proof}
Erase the endpoint with waiting time $w$ and condition on the
remaining order. There are $k$ equally likely slots for this endpoint, with
$\HexE k=2w-1$ since $k+1$ is the full rank distance between the
bounding predecessor and successor. The map $V=D-\mathbf 1_{D>0}$ closes the gap at zero in
the possible distances. Thus $V$ is uniform on $k$ consecutive integers
and
\[
 \Phi(D-h)=\Phi(V-(h-1))+\mathbf1_{D<0}s.
\]
On averaging over the shorter lists, adding an independent uniform on
$[-1/2,1/2]$ to $V$ increases the expected loss by
at most $((1-u)^3 b_j+u^3 b_{j+1})/6$, as in the preceding argument.
Indeed at $V=j-1$ the increase is $(1/2-u)_+^2/2\le(1-u)^3/6$, and
at $V=j$ the same holds with $1-u$ in place of $u$. To see the
inequality for $0\le u\le1/2$, use
$(1-u)^3-3(1/2-u)^2=1/4-u^3\ge0$.
The smoothed variable is uniform on an interval of length $k$.
At its $\theta$-quantile the expected loss is $\theta sk/2$, which is
the minimum over all offsets. Average and use~\eqref{rank:imp:growth} as
in Lemma~\ref{rank:imp:slots}.
\end{proof}

\clearpage
\subsubsection{Choosing the offset}
Rearranging~\eqref{rank:imp:slotineq} gives
\begin{equation}\label{rank:imp:bound}
 d\ge \frac c\theta W+I(\ell),\qquad
 I(\ell)=h-\frac1\theta\left[
 qG_*-sq\left(2+\frac{h-1}{\ell}\right)
       +c\left(2+2q-\frac q\ell\right)\right].
\end{equation}
Here we have used $p\le q$. This replacement is valid since
$G_*\ge(\ell-c)r^j+c\ge \ell+5j/6$, whereas
$s(2+(h-1)/\ell)\le 1+j/2$ and $c(2-1/\ell)>0$. Similarly Lemma~\ref{rank:imp:single} gives
\begin{equation}\label{rank:imp:one}
 d\ge s w+I_1(\ell),\qquad I_1(\ell)=h-s/2-q(G-s)/\theta .
\end{equation}

\subsubsection*{The range \texorpdfstring{$1\le\ell\le4$}{from 1 to 4}}
For each row of the table below take $\rho=0.0735\theta/c<1$
and $\rho_1=0.0938/s\le1$.
Combining~\eqref{rank:imp:bound} and~\eqref{rank:imp:one} with $d\ge L_k(\ell)$ gives
\begin{align*}
        d-0.0735W&\ge \rho I(\ell)+(1-\rho)L_k(\ell),\\
        d-0.0938w&\ge \rho_1 I_1(\ell)+(1-\rho_1)L_k(\ell).
\end{align*}
Both right sides are concave in $\ell$. Indeed $G$ is an affine
function plus nonnegative multiples of inverse powers of $\ell$, so
$I_1$ is concave. In $G_*$ the coefficient of $1/\ell$ is at least
$\binom j2+ju\ge h-1\ge s(h-1)+c$ because $h\ge1.95$ and $c\le1/6$.
For $2\le k\le j$, the coefficient of $\ell^{-k}$ divided by
$\binom jk$ is at least
\[
 \frac{j-k}{k+1}+u-c+\frac{k}{6j}(1-u)^3\ge0.
\]
Here $(1-u)^3\ge1-3u$ and $(j-k)/(k+1)\ge(j-k)/(6j)$.
The coefficient at $k=j+1$ is $u^3/6$. Thus the coefficients of all
inverse powers in $G_*-s(h-1)/\ell-c/\ell$ are nonnegative. This
proves concavity of $I$ for every choice of $j,u$ with $h\ge1.95$. The last two columns bound the displayed
combinations from below at both endpoints by rational substitution.
Squaring verifies $c\le C$ in each row.
\[
\begin{array}{ccccccc}
 \toprule
 \text{interval}&h&\theta&c&k&d-0.0735W&d-0.0938w\\ \midrule
 {[1,1.56]}&1.95&0.68&0.149333&0&0.387450&0.440466\\
 {[1.56,1.88]}&2.375&0.765&0.127594&3&0.387079&0.447378\\
 {[1.88,1.935]}&2.675&0.81&0.111917&3&0.387187&0.458391\\
 {[1.935,2.195]}&3&0.87&0.085808&3&0.387158&0.440754\\
 {[2.195,2.31]}&3.175&0.905&0.067393&4&0.387026&0.440196\\
 {[2.31,2.53]}&3.3&0.89&0.075603&4&0.387178&0.442825\\
 {[2.53,2.845]}&3.575&0.87&0.085808&4&0.387054&0.448729\\
 {[2.845,3.345]}&4.025&0.905&0.067393&5&0.387044&0.440048\\
 {[3.345,3.915]}&4.6&0.905&0.067393&5&0.387138&0.442499\\
 {[3.915,4]}&5&0.9062&0.066715&3&0.404945&0.457672\\ \bottomrule
\end{array}
\]

For example, in the first row
the two combinations use $L_0$ from Section~\ref{rank:app:span},
with $\rho=0.0735(0.68)/0.149333$ and $\rho_1=0.0938/0.32$.
The checker uses exact fractions throughout these substitutions.
Concavity ensures the same lower bounds throughout each interval.
This proves the proposition for $1\le\ell\le4$.

\clearpage
\subsubsection*{The range \texorpdfstring{$\ell\ge4$}{above 4}}
Set $h=\ell+1$, $\theta=0.9062$ and $c=0.0735\theta\le C$.
We show that
\begin{equation}\label{rank:imp:round}
                         G\le \ell\exp(1+1/(2\ell)).
\end{equation}
Put $x=1/\ell$, so $r=1+x$. From the formula for $G$,
\[
 \log(G/\ell)=\frac{1+x}{x}\log(1+x)
      +\log(1+ux)-u\log(1+x)
      +\log\left(1+\frac{x^2((1-u)^3+ru^3)}{6r(1+ux)}\right).
\]
The first term equals
\[
 1+\frac x2-x^2\int_0^1\frac{v(1-v)}{1+vx}\,dv
 \le 1+\frac x2-\frac{x^2}{6(1+x/2)}
\]
by Jensen's inequality with density $6v(1-v)$ on $[0,1]$.
For the next difference hold $u$ fixed. The derivative in $x$ is
$u(1-u)x/((1+ux)(1+x))\le u(1-u)x/(1+x)$.
Integration from zero gives
\[
 \log(1+ux)-u\log(1+x)
 \le u(1-u)\big(x-\log(1+x)\big)
 \le\frac{u(1-u)x^2}{2+x},
\]
where we used $\log(1+x)\ge2x/(2+x)$. Finally
\[
 \frac{(1-u)^3+ru^3}{r(1+ux)}
       \le\frac{(1-u)^3+u^3}{1+x/2}.
\]
After clearing denominators this follows from
$(1-u)^3(u+1/(2r))+u^3(u-1/2)\ge0$, using
$u(1-u)^3\ge u^3(1/2-u)$ if $u\le1/2$.
Use $\log(1+v)\le v$ for the last logarithm. The errors cancel
since $(1-u)^3+u^3+3u(1-u)=1$. This proves~\eqref{rank:imp:round}.

Since $j=\lfloor\ell+1\rfloor\ge\ell\ge4$, we have
$r^j-1-j/\ell\ge r^\ell-2\ge(5/4)^4-2>0.44$.
For the first step use convexity of $r^z-1-z/\ell$ and its zeros
at $0,1$. For the second use monotonicity of $(1+1/\ell)^\ell$.
Now $qe<\theta$, and~\eqref{rank:imp:bound} gives
\[
 d-0.0735W\ge
 1-\frac{e^{x/2}-1}{x}+\frac{3sq}{\theta}
                  -0.0735(2+2q-qx-0.44q).
\]
This decreases in $x$ because the derivative of $(e^{x/2}-1)/x$
is at least $1/8$ by its power series. At $x=1/4$ the displayed
quantity exceeds $0.391$, using $e^{1/8}<1.1332$.
Similarly~\eqref{rank:imp:one} gives
\[
 d-0.0938 w\ge 1-\frac{e^{x/2}-1}{x}+\frac{sq}{\theta}-s/2>0.454.
\]
This finishes the proof of Proposition~\ref{rank:imp:main}.

At the bottom and top the boundary gaps are $w_1$ and $w_n$ by
Lemma~\ref{rank:lem:insert}. Since each waiting time is at least one,
the same two bounds remain valid on giving the artificial neighbor
waiting time one.

\clearpage
\subsection{A weighted count on an ideal}\label{rank:displacement}
We apply the weighted ideal method of Haqi~\cite[Section 4]{Haq}
to the maximal elements of the ideal. We count each such element
only while it can still be last in the observed ideal.

Let $I$ be a nonempty ideal of $P$ of size $m$. Put $A=\HexMax I$
and $U=P\Hexrem I$. For $a\in A$ let
$\lambda_a=e(I\Hexrem\{a\})/e(I)$, where $e$ counts linear extensions.
The $\lambda_a$ sum to one.

For an ideal $J$, write $p_J(S)$ for the probability that a uniform
extension of $J$ ends at a member of $S$, and put $p_\varnothing(S)=0$.
Let $J_k$ be the ideal of the first $k$ elements in a uniform extension.
Define
\[
     \Gamma_a=\sum_{k=1}^n\HexE\min\{\lambda_a,p_{J_k}(\{a\})\}.
\]

\begin{HexLemma}\label{rank:geom:localized}
We have
\[
             m+1-\sum_{a\in A}\lambda_a h_a
                      \le\sum_{a\in A}\Gamma_a,\qquad
             \Gamma_a\le\min\{1,\lambda_a w_a\}.
\]
\end{HexLemma}
\begin{proof}
Removing a maximal point
$c$ cannot lower the last-place probability of any remaining point.
Indeed, for a different maximal point $b$, the needed inequality is
\[
 e(J\Hexrem\{b,c\})e(J)\ge e(J\Hexrem\{b\})e(J\Hexrem\{c\}).
\]
For completeness, on the unit order polytope of $J\Hexrem\{b,c\}$,
the lengths of the two insertion intervals are both decreasing
functions of the coordinates. The polytope is closed under coordinatewise
minimum and maximum, so its uniform measure satisfies the FKG inequality~\cite{FKG} by approximation on finite grids. The two
lengths are positively correlated. Integrating them separately and
together, and using the volume formula $e(S)/|S|!$ obtained by
partitioning into simplices, gives the inequality with the stronger
factor $|J|/(|J|-1)$ on the right. Other remaining points had
last-place probability zero. Conversely, adjoining a maximal point to a distinguished set
cannot lower the probability of ending in this set, by applying
removal monotonicity to all points in the complement.

For every $B\subseteq A$ we claim that
\begin{equation}\label{rank:geom:point}
         \sum_{a\in B\cap J}\lambda_a\le p_J(B\cup U).
\end{equation}
First delete $I\Hexrem J$ from $I$ in reverse linear extension order,
which cannot lower the probability of ending in $B\cap J$. Then add
$J\Hexrem I$ in linear extension order, which cannot lower the probability
of ending in $(B\cap J)\cup U$. If $I\cap J$ is empty the assertion
is immediate. Taking $B$ to consist of the indices with positive
summands gives
\[
 \sum_{a\in A}\Hexpos{\lambda_a\mathbf 1_{a\in J}-p_J(\{a\})}
                           \le p_J(U).
\]
Apply this to the ideal $J_k$ of the first $k$ points of the random
extension, take expectations and sum over $k=1,\ldots,n$. Conditional
on $J_k$ the first $k$ entries are a uniform extension of $J_k$.
Thus the sum of the right sides is $n-m$, and
$\sum_k\HexE p_{J_k}(\{a\})=1$. The sum of
$\HexE\mathbf 1_{a\in J_k}$ is $n+1-h_a$. Finally
\[
 \sum_k\HexE\min\{\lambda_a\mathbf 1_{a\in J_k},p_{J_k}(\{a\})\}
                    \le\min\{1,\lambda_a w_a\}.
\]
Indeed a nonzero contribution requires $a\in\HexMax J_k$. The number of
such ranks is exactly the distance from $a$ to its first successor,
counting the end as $n+1$. Now expand each positive part as the
first argument minus the minimum and rearrange.
\end{proof}

\clearpage
\subsubsection{A bound from an incomparable point}
\begin{HexLemma}\label{rank:geom:hazardenvelope}
If $a\in A$, $a\Hexinc b$ and $h_a<h_b$, then
\[
              \Gamma_a\le 0.62+\lambda_a (h_b-h_a-0.236).
\]
\end{HexLemma}
\begin{proof}
Write $D=f(b)-f(a)$ and use the notation of Lemma~\ref{rank:geom:mad}.
For every integer $j\ge0$,
\[
 \HexPrb(D>j)=\sum_{k=1}^n\HexE\left[\mathbf1_{f(b)>k+j}p_{J_k}(\{a\})\right].
\]
Indeed, conditional on $J_k$ the initial and remaining lists are
independent uniform extensions. When $b\notin J_k$, the event in the
indicator depends only on the remaining list. Otherwise it is impossible.
Replacing $p_{J_k}(\{a\})$ by $\lambda_a\mathbf1_{a\in J_k}$ gives
$\lambda_a\HexE\Hexpos{D-j}$, since a fixed extension contributes once
for each $k$ with $f(a)\le k<f(b)-j$. The first sum exceeds this
by at most
\[
\sum_k\HexE\Hexpos{p_{J_k}(\{a\})-\lambda_a\mathbf1_{a\in J_k}}
=1-\Gamma_a.\]
Hence~\eqref{rank:geom:growth} gives
\[
 \Gamma_a\le \HexPrb(D\le j)+\lambda_a\HexE\Hexpos{D-j}
   \le p r^j+\lambda_a(\HexE D-j+p\ell r^j).
\]

Take $c=0.62$ and $a_0=0.236$. Choose a random integer $j$ supported on
the two integers bracketing $c\ell+a_0$, with this mean. We show
$p\HexE r^j\le c$, which proves the result on averaging.
Set $k=\lfloor c\ell+a_0\rfloor$, $x=1/\ell\le1$. Then
\[
 p\HexE r^j =p(1+x)^k(1+c-(k-a_0)x).
\]
For $k=0$ this is at most $q(1+c+a_0)<c$. For $k=1$
the quadratic is at most
$q[1+c+(c+a_0)^2/(4(1-a_0))]<c$.
For $k\ge2$ put $z=\log(1+x)\le\log(1+c/(2-a_0))<0.31$.
With the law of $j$ fixed, the second derivative of
$\log\HexE e^{tj}$ is the variance of $j$ under exponential tilting,
at most $1/4$ since its support lies in two consecutive integers. It follows that
\[
 \log\HexE r^j\le c\frac z{e^z-1}+a_0z+\frac{z^2}8
 \le c+(a_0-c/2)z+(c/12+1/8)z^2\le c.
\]
Here $z/(e^z-1)\le1-z/2+z^2/12$ follows on multiplying by $e^z-1$
and comparing power series. Finally $qe^c<c$.
\end{proof}

\subsubsection{Nine further offsets}\label{rank:sec:offsets}
Keep the assumptions of Lemma~\ref{rank:geom:hazardenvelope}. For the
pair $a,b$, use $\ell,r,p$ as in Lemma~\ref{rank:geom:mad}. For a row of Table~\ref{rank:rank:table}, choose an integer $k$ supported
on the two integers bracketing $a_0\ell+b_0$, with this mean.
Then $p\HexE r^k\le c_0$. To see this, put $z=\log(1+1/\ell)$.
If the lower integer is zero, then
$\HexE r^k=1+a_0+b_0/\ell\le e^{a_0}$.
Otherwise $z\le z_0:=\log(1+a_0/(1-b_0))$. The same two-point
variance calculation as before gives
\[
 \log\HexE r^k\le a_0+(b_0-a_0/2)z+(a_0/12+1/8)z^2\le a_0.
\]
The entries satisfy
$1+a_0+b_0\le e^{a_0}\le c_0/q$ and
$b_0-a_0/2+(a_0/12+1/8)z_0<0$.

Consequently, for each of the nine choices of $a_0,b_0,c_0$ we have
\begin{equation}\label{rank:eq:nine}
 \Gamma_a\le c_0+\lambda_a\big(h_b-h_a-b_0+(c_0-a_0)\ell\big).
\end{equation}
Indeed, average the inequality for $\Gamma_a$ in the preceding proof
with $j=k$, using $\HexE k=a_0\ell+b_0$ and $p\HexE r^k\le c_0$.
These estimates allow a smaller constant term at the cost of a
positive coefficient for $\ell$. The linear bound in~\eqref{rank:eq:input}
will let us eliminate this remaining parameter.

\clearpage
\subsubsection{Using a label with largest displacement}
We now prove Theorem~\ref{rank:geom:main}. Set
\[
             D_* = \max_i |i-h_i|,\qquad W_* = \max_i w_i.
\]
Reversing the partial order sends label $i$ to label $n+1-i$ and
changes $i-h_i$ to its negative. It preserves $w_i$ at the corresponding
point by~\eqref{rank:eq:wait}. Thus we may pass to the dual if necessary and
choose $m$ with $m-h_m=D_*$. Put $I=[m]$, an ideal since mean rank
increases along the order.

The choice of $m$ gives an upper bound on every partial span.
For $0\le j\le m$,
\begin{equation}\label{rank:rank:max}
 t_j:=h_m-h_{m-j}\le j .
\end{equation}
Indeed $m-j-h_{m-j}\le D_*$. The case $j=m$ uses $h_0=0$.
For $0\le j<m$ write $u_j=w_{m-j}$.
Reindex the weights in Lemma~\ref{rank:geom:localized} by distance from $m$,
so that $\lambda_j,\Gamma_j$ now refer to label $m-j$. Set both to zero
for labels outside $\HexMax I$. Since $\sum_j\lambda_j=1$, we have
\[
 m+1-\sum_{j=0}^{m-1}\lambda_j h_{m-j}
       =D_*+1+\sum_{j=0}^{m-1}\lambda_j t_j .
\]
For any $\tau\ge0$, that lemma gives
\begin{equation}\label{rank:rank:main}
 D_*+1\le\tau+\sum_{j=0}^{m-1}F_j,\qquad
 F_j:=\Gamma_j-\lambda_j(t_j+\tau)
        \le \left(1-\frac{t_j+\tau}{u_j}\right)_+.
\end{equation}
The last inequality follows by maximizing
$\min(1,\lambda_j u_j)-\lambda_j(t_j+\tau)$.

\subsubsection{An initial bound on all waiting times}
First take $\tau=0$. If $m\le2$ we have $D_*\le1$.
For $m\ge3$ and $j\ge2$, the bound $t_j-t_{j-1}\ge0.0938 u_j$ gives
\[
 F_j\le\frac{t_j-t_{j-1}}{0.0938}\,
             \frac{(1-t_j/u_j)_+}{u_j}
     \le\frac{1}{0.3752}\int_{t_{j-1}}^{t_j}\frac{dv}{v}.
\]
Here $(1-t_j/u_j)_+/u_j\le1/(4t_j)$ by completing the square.
Only $t_j<W_*$ can contribute positively. Since $t_1>0.66$, using
$F_0,F_1\le1$ gives
\[
 D_*\le 1+\frac{\log(W_*/0.66)}{0.3752}.
\]
This also holds when $m\le2$, since $W_*\ge1$.

Choose a label $i$ with $w_i=W_*$. Add the two gap estimates on
either side of this point from Proposition~\ref{rank:imp:main}, using the
floor or ceiling if needed. We obtain
\[
   2(0.44+0.0938W_*)\le h_{i+1}-h_{i-1}\le2+2D_*.
\]
Thus
\begin{equation}\label{rank:eq:bootstrap}
               0.0938W_*-0.56\le D_*\le1+\frac{\log(W_*/0.66)}{0.3752}.
\end{equation}
At $W_*=200$ the left side is $18.20$, whereas the right side is
less than $1+6/0.3752<17$. The left side has larger derivative
thereafter. This proves $W_*<200$.

\clearpage
\subsubsection{A bound for a positive summand}
Take $\tau=0.7$ henceforth. For $j>0$ with $F_j>0$, let
\[
  x=t_j,\quad y=t_{j-1},\quad v=u_j,\quad
  R=y+\tau,\quad G=x-y,\quad A=v-x-\tau>0.
\]
The point $a=m-j$ is maximal in $I$, and therefore incomparable to
$b=a+1$. Writing $\lambda=\lambda_j$, apply
Lemma~\ref{rank:geom:hazardenvelope} to obtain
\[
 F_j\le\min\{\lambda A,\ 0.62-\lambda(R+0.236)\}.
\]
Eliminating $\lambda$ and using~\eqref{rank:rank:main} gives
\begin{equation}\label{rank:rank:upper}
 F_j\le\min\left\{\frac A v,\frac{0.62 A}{A+R+0.236}\right\}.
\end{equation}

We can improve this estimate by applying the nine offsets from
Section~\ref{rank:sec:offsets} to the same pair. The following table also
records the rounded constants used in the recurrence.

\begin{table}[ht]
\centering
\caption{Nine choices of the integer offset.}\label{rank:rank:table}
\begin{tabular}{cccccc}
\toprule
$a_0$ & $b_0$ & $c_0$ & $C_0$ & $C_1$ & $C_2$\\
\midrule
0.15&0.011&0.38728&0.11369&0.707&0.349\\
0.20&0.021&0.40714&0.13131&0.678&0.338\\
0.25&0.034&0.42801&0.15257&0.644&0.327\\
0.30&0.049&0.44996&0.17850&0.604&0.315\\
0.35&0.069&0.47303&0.21045&0.556&0.302\\
0.40&0.091&0.49728&0.25032&0.497&0.289\\
0.45&0.118&0.52278&0.30078&0.425&0.275\\
0.50&0.148&0.54958&0.36570&0.335&0.262\\
0.55&0.183&0.57776&0.45084&0.220&0.250\\
\bottomrule
\end{tabular}
\end{table}

Inequality~\eqref{rank:eq:nine} and
$G\ge0.49+0.0986\ell$ from~\eqref{rank:eq:input} now give
\[
 \Gamma_j\le c_0+\lambda(G-b_0+(c_0-a_0)\ell)
    \le c_0+\lambda((1+z_1)G-b_0-0.49z_1),\quad
 z_1=\frac{c_0-a_0}{0.0986}.
\]
Add $z_1$ times the bound $\Gamma_j\le\lambda v$, divide by
$1+z_1$ and subtract $\lambda(G+R)$. This yields
\[
 F_j\le C_0+\lambda(C_1v-C_2-R),
\]
where $C_0,C_1$ round $c_0/(1+z_1),z_1/(1+z_1)$ up, and
$C_2$ rounds $(b_0+0.49 z_1)/(1+z_1)$ down.
If the new line is increasing, intersect it with
$0.62-\lambda(R+0.236)$. Otherwise use its intercept. Thus
\begin{equation}\label{rank:rank:cut}
 F_j\le\max\left\{C_0,\ 
 0.62-\frac{(0.62-C_0)(R+0.236)}{C_1v-C_2+0.236}\right\}.
\end{equation}
All denominators are positive for $v\ge1$. The bounds in
\eqref{rank:rank:upper} and~\eqref{rank:rank:cut} are nondecreasing in $v$ and
nonincreasing in $x,y$. For $A\le0$ use the upper bound zero.
This monotonicity lets us substitute lower bounds for spans and
upper bounds for waiting times in the calculation below.
\clearpage
\subsection{A finite calculation of the displacement}\label{rank:app:dp}
The only quantity still to be bounded is the sum in~\eqref{rank:rank:main}.
We maximize an upper bound over all sequences of waiting times and
partial spans satisfying the preceding inequalities. Keeping rounded
states makes the calculation finite, uniformly in $m$.

\subsubsection{Recurrence}
All three implementations use $\tau=0.7$.
In a run with $W_*\le W$, cover $[1,W]$ by consecutive intervals
starting at $1$. If $u$ is one endpoint, the next is
\[
       \min\left\{W,\ u+b+
          \left\lfloor\frac{(u-5)_+}{\lfloor 10/b\rfloor}\right\rfloor_6
           \right\}.
\]
Here $\lfloor\cdot\rfloor_6$ rounds down to a multiple of $10^{-6}$.
A state stores a lower endpoint bounding $u_j$ from below, a lower
bound for $t_j$ and an upper bound for the partial sum of the $F_j$.
Round each height down to the mesh $e$ and each new contribution
up to a multiple of $10^{-5}$.

For $j=0$ start with each interval, height zero and contribution
$1-\tau/v$ for interval upper endpoint $v$. At step $j\ge1$ take
an old state with lower endpoint $u$ and lower height bound $y$.
For each new interval $[w,v]$ let
\begin{align*}
 g(u,w)&=\max\{0.6666,\ \lfloor0.387+0.0735(u+w)\rfloor_6,\
                  \lfloor0.44+0.0938\max(u,w)\rfloor_6\},\\
 x&=\max\{0.6666j,\ y+g(u,w)\}.
\end{align*}
By the spacing estimates, $x\le t_j$. Reject a transition if $x>j$
or $x+g(w,1)>j+1$, by~\eqref{rank:rank:max}. The second test is valid
even for the last label, since the gap to the floor is at least $w$.
Take the minimum of the two bounds in~\eqref{rank:rank:upper} and all
nine bounds in~\eqref{rank:rank:cut} at $x,y,v$, using zero if $v\le x+\tau$.
Round this contribution up and add it to the total. Store $w$ and
round $x$ down to the mesh for the next step.

\subsubsection{Why pruning is valid}
Both gap constraints are monotone in the lower endpoints.
The upper bound on the contribution is nonincreasing in $x,y$.
Thus a state with weakly smaller interval index and height and a
weakly larger total permits the same next intervals with at least as
large a bound. In particular, the replacement need only retain a
\emph{lower bound} on the last wait. In the next step choose an
interval containing the next actual wait. Inductively the stored
height remains a lower bound and the total remains an upper bound.
The C++ implementation scans intervals in increasing order, retaining
a state only if its total improves on all earlier totals at the same
or smaller rounded height.

Two optional shortcuts are used in \texttt{Width32Gap.cs}. First,
stop checking offsets when $C_0$ reaches the current bound, since
later intercepts only increase and~\eqref{rank:rank:cut} is at least $C_0$.
Second, if $v\le x+\tau$, the contribution is at most zero. Using the
first interval instead cannot increase the lower wait or height and
gives a nonnegative upper contribution. The other programs keep these
zero contributions and check all nine offsets for positive charges.

If $x\ge W-\tau$, no positive contribution remains since the actual
spans increase. Take the best total over all stopping points, including
$j=0$, to cover this case and all possible lengths $m$. The process
ends by the first $j$ with $0.6666j\ge W-\tau$.

\subsubsection{Output}
After adding $\tau-1$ to the maximum, the three runs give
\[
\begin{array}{rrrr}
\toprule W&b&e&\text{upper bound on }D_*\\ \midrule
200&0.100&0.010&2.18267\\
32&0.022&0.003&1.82604\\
26&0.012&0.001&1.79301\\
\bottomrule
\end{array}
\]
The first row uses $W_*<200$. The inequality $0.0938W_*\le D_*+0.56$
then gives $W_*<32$, and, after the second row, $W_*<26$.
The last row proves Theorem~\ref{rank:geom:main}. \hfill$\square$

\clearpage
\subsection*{Reproducing the numerical checks}
In the working directory obtained from the
\verificationrepo{GitHub repository}, go to \texttt{ranks/}.
Use Python 3.10 or later with assertions enabled and a C++17 compiler
supporting the signed overflow sanitizer. Run
\begin{verbatim}
    sh verify.sh
\end{verbatim}
This checks the constants and runs the integer recurrence in
\texttt{displacement.cpp}. The two C\# versions below provide
alternative implementations. All checks are deterministic.

\subsubsection*{Rounding in the C++ implementation}
The program uses millionths for waiting times and heights, and
hundred-thousandths for scores. For a row of Table~\ref{rank:rank:table}
put $d=R+0.236$ and $B=(C_1v-C_2-R)_+$. The implementation rounds
$(C_0d+0.62B)/(d+B)$ upwards in score units. This gives exactly
the bound in~\eqref{rank:rank:cut} before rounding, including the case $B=0$.

\subsubsection*{Rational inequalities}
The script \texttt{check\_constants.py} verifies the cutoff arithmetic, the endpoint evaluations
in Sections~\ref{rank:app:span} and~\ref{rank:app:wait}, the nine offsets in
Table~\ref{rank:rank:table}, and the initial waiting-time bound.
It uses fractions, bounding exponentials by a Taylor sum with a
geometric remainder and logarithms by the series for
$2\operatorname{arctanh}((x-1)/(x+1))$.

\subsubsection*{Displacement recurrence in C\#}
From the same directory, run the following in PowerShell~7.
\begin{verbatim}
    Add-Type -Path ./Width32Gap.cs -CompilerOptions '/optimize','/checked+'
    [Width32Gap]::Main()
\end{verbatim}
Alternatively, compile \texttt{Width32Gap.cs} as a C\# console
program with checked integer arithmetic. The code uses the standard
\texttt{System.Numerics} library. It scales heights and waiting
times by $10^6$ and contributions by $10^5$. The three expected scaled
values for the displacement are $218267$, $182604$ and $179301$.
The code separately checks the logarithm and the strict inequalities
of the main argument. Its final line is \texttt{Numerical checks passed.}

\subsubsection*{Independent implementation of the recurrence}
In a fresh PowerShell~7 session run
\begin{verbatim}
    Add-Type -Path ./Replay.cs -CompilerOptions '/optimize','/checked+'
    [Replay]::Main()
\end{verbatim}
This version retains zero contributions, evaluates all nine rows
and uses a two-dimensional array of prefix maxima. It recomputes
the bounds in a different order with a direct formula for the
intersection in~\eqref{rank:rank:cut}. The three maximum sums in units
of $10^{-5}$ are $248267$, $212604$ and $209301$.

The programs check the numerical steps. The reductions to finite
inequalities, in particular the state domination argument and the
probabilistic inequalities, are proved in the text.

\clearpage
\markboth{THE FIRST LABELS AT BALANCE AT MOST ONE THIRD}{THE FIRST LABELS AT BALANCE AT MOST ONE THIRD}
\section{The first labels of a finite poset at balance at most one third}\label{hex:min}
\begin{quotation}
\small\noindent\textsc{Summary.} Using the mean-rank estimates in Appendix~\ref{hex:rank},
we give a computer-assisted reduction for finite posets of every
width. If the balance constant is at most one third and there are
at least two minima, then they are precisely the first two labels
in mean-rank order, and the third label lies above the first alone.
These conclusions persist for balance at most $1/3+10^{-30}$.
Under the same assumption on the minima, balance strictly below
one third also forces at least two points whose only strict
predecessor is the first label. The
argument uses three finite checks with integer and rational
certificates.
\end{quotation}

\subsection{The reduction}
Let $P$ be a finite poset with at least two elements. For a
uniform random linear extension let $f(i)$ denote the rank of
$i$, beginning at one. Set
\[
 \delta(P)=\max_{i\ne j}\min\{\HexPrb(f(i)<f(j)),\HexPrb(f(j)<f(i))\},
 \qquad h_i=\HexE f(i).
\]
Label the points by increasing mean rank $h_i$, writing $i<j$
for labels and $i\prec j$ for the given order. Write
$[k]=\{1,\ldots,k\}$ for the first $k$ labels. Let
$D_i=\{j:j\prec i\}$ and $w_i=h_i-\HexE\max_{j\in D_i}f(j)$,
where an empty maximum is zero.

\begin{HexTheorem}\label{min:endmain}
Assume the mean-rank estimates in Theorem~\ref{min:geom:main} below
and suppose $P$ has at least two minimal points.
If $\delta(P)\le 1/3+10^{-30}$, then
\[
 \HexMin P=\{1,2\},\qquad D_3=\{1\}.
\]
If $\delta(P)<1/3$, the set $\{j:D_j=\{1\}\}$ has at least
two members. The dual assertions hold for posets with at least
two maximal points.
\end{HexTheorem}

The statements for arbitrary order include the small cases.
We may append a chain above the entire poset whenever following
labels or additional exterior points are needed. This leaves
the old ranks, original minima and balance unchanged. In particular
a third label with predecessor set $\{1\}$ in the enlarged poset
is an original point.

\begin{HexTheorem}[Rank estimates from~Appendix~\ref{hex:rank}]\label{min:geom:main}
When $\delta(P)\le q_0:=0.333334$, the labels are distinct in
mean rank, $\HexPrb(f(j)<f(i))\le\delta(P)$ for $i<j$, and
\begin{align*}
 |h_i-i|&\le1.8,\\
 h_{i+1}-h_i &\ge\max\{0.666,\ 0.39+0.072(w_i+w_{i+1}),\ 
                 0.43+0.092\max(w_i,w_{i+1})\}.
\end{align*}
\end{HexTheorem}
The displacement follows from the sharper bound $1.79301$ in
Appendix~\ref{hex:rank}. The other bounds follow from its rank-difference
lemma and Sections~\ref{rank:app:span} and~\ref{rank:app:wait}. For the first waiting-time term use
$w_i+w_{i+1}\ge2$, so that
$0.387+0.0735(w_i+w_{i+1})\ge0.39+0.072(w_i+w_{i+1})$.
The gap inequalities hold for any two labels in increasing order.
For incomparable points this follows from Lemma~\ref{rank:lem:one}
and Proposition~\ref{rank:imp:main}. For comparable points the gap
is at least the larger of the two waiting times, which is at least
one. These estimates hold at every width. Throughout the reductions
we assume $\delta(P)\le q_0$. The rank-difference and
displacement arguments in~Appendix~\ref{hex:rank} use this very cutoff.
The last finite calculation first uses $1/3$ for its scores.
We then bound the change in the estimates for those same scores
when the cutoff increases in Section~\ref{min:sec:margin}.

\subsubsection{How the proof is organized}
The first calculation uses a stopped word, with a mark for each
unnamed entry. It rules out four or more minima and restricts the
opening in the case of three. The second uses the rank of the
last label before a minimum and the number of possible insertions
of that minimum. It treats a late second or third minimum by a
common argument. The final calculation conditions on the order of
all the unnamed elements. It covers the remaining possibilities by
positive polynomials, with unchanged rules for both two and three
minima. Section~\ref{min:app:average} recalls the exponential spacings,
Section~\ref{min:app:span} improves the mean-rank span over several
labels, and Section~\ref{min:prices} treats the labels around a minimum.

The \verificationrepo{GitHub repository} contains the
certificates for all three calculations. Section~\ref{min:results}
gives the command for checking them together.

\begin{HexTheorem}\label{min:main}
Under the hypotheses on mean ranks above, if $\delta(P)\le q_0$
then $P$ has at most three minimal elements. If there are exactly
three, labels $1,2$ are minimal and $D_3\subseteq\{1\}$.
\end{HexTheorem}
\subsection{A short record of a random extension}\label{min:three:words}

Assume $\delta(P)\le q_0$ and suppose there are at least three
minimal elements. We will keep track of at most seven elements, one
of them always the first in majority order. Call this set $Q$.
It will be an ideal, meaning that every predecessor of an element of
$Q$ also belongs to $Q$. We call the elements of $Q$ known.

The useful feature of the record is that a very small amount of
information determines its conditional law. The calculation works for every size of the rest of the poset.

\subsubsection{The record}
Choose an integer $q$ with $2\le q\le6$. Append a chain above $P$
if necessary so that there are at least $q$ elements outside $Q$.
Read a uniform linear extension up to but excluding the $q$th
element outside $Q$. Write down the names of the known elements
as they appear, replacing each outside element by a mark $*$.
Let $T$ be the rank of the first element omitted. The word has
$T-1\le |Q|+q-1\le12$ symbols.

Number the marks in order from $1$ to $q-1$. Assign a number $d_x$
to each $x\in Q$. If $x$ does not occur in the word, put $d_x=q$.
If $x$ occurs, put $d_x=j-1$ when the $j$th mark is the first
whose element has $x$ as a predecessor. Put $d_x=q-1$ when $x$
occurs and there is no such mark. In particular
\[
                d_x\le d_y\quad\text{if }x\prec y.
\]
If all minimal elements are known, then some $d_x=0$, since the
first outside element must have a predecessor in $Q$.

\begin{HexLemma}\label{min:three:uniform}
Conditional on $d$, the record is uniform on the words formed by
the elements with $d_x<q$ and $q-1$ marks, respecting the given
order on those elements and having at most $d_x$ marks before $x$.
\end{HexLemma}
\begin{proof}
Fix the identities of the marked elements in order and fix the
entire continuation starting at rank $T$. The elements in the
word form an ideal. No marked element must precede any known one,
since $Q$ is an ideal. The comparisons in the other direction
are enforced by requiring $x$ to come before the first mark
whose element is above $x$. Each permitted word therefore gives
exactly one linear extension with the fixed data. The list of
permitted words depends only on $d$, so averaging proves the claim.
\end{proof}

For instance, with two incomparable known elements $x,y$, $q=2$
and $(d_x,d_y)=(0,1)$ the three words are $xy*$, $x*y$ and $yx*$.
Here the conditional probability that $y$ precedes $x$ is $1/3$.

In general let $n_d$ be the number of permitted words for $d$.
For an event $A$ read from the word let $n_d(A)$ count those
giving $A$. By Lemma~\ref{min:three:uniform},
\begin{equation}\label{min:three:counts}
             \HexPrb(A)=\sum_d\HexPrb(d)\frac{n_d(A)}{n_d}.
\end{equation}
We can allow all vectors with the stated restrictions, taking
probability zero for any that cannot occur.

\subsubsection{How much is lost at the stopping time?}
For $x\in Q$ let $D(x)$ be its set of strict predecessors.
Say $x$ is available after an initial segment if $x$ is still
missing and all of $D(x)$ have appeared. Write $r_x$ for the
majority label of $x$, and $h_x=\HexE f(x)$ as before.
For a minimal $x$ put $p_x=\HexPrb(f(x)=1)$. We use an upper
bound $R_x$ on $r_x$, taking the exact label if specified and
$14$ otherwise. The bound $14$ follows from
Corollary~\ref{min:nine:result}.

\begin{HexLemma}\label{min:three:available}
After every initial segment for which $x$ is available, the
conditional probability of choosing $x$ next is at least
\[
 a_x=
 \begin{cases}
   0.666/(R_x+2.848), & x\text{ minimal},\\
   1/(2(R_x+1.848)-1), & x\text{ nonminimal}.
 \end{cases}
\]
For a minimum the same probability is at least $p_x$.
\end{HexLemma}

\begin{proof}
Let $e(B)$ count the linear extensions of a poset $B$.
For distinct minimal elements $x,y$ of $B$, Fishburn's
inequality~\cite{Fish} gives
\[
 e(B)e(B\Hexrem\{x,y\})\ge e(B\Hexrem\{x\})e(B\Hexrem\{y\}).
\]
Thus deleting $y$ cannot decrease the probability that $x$
comes first. Given an initial segment the remainder is uniform.
We may delete $D(x)$ first and then delete the other elements
of the segment in their given order. It suffices, therefore, to
bound the first probability of $x$ in $P\Hexrem D(x)$.

If $x$ is minimal and $z$ has label $r_x+1$, then
$h_z\ge0.666/p_x$ by the following-label bound in
Section~\ref{min:prices}. To see the argument also for $r_x=1$,
delete $x$ and let $K$ be the number of slots to reinsert it
in a uniform order of the remainder. Then $\HexE K=1/p_x$ by
counting extensions. The number of slots before $z$ is at most
its rank in that order, whose expectation is at most $h_z$ by
deletion monotonicity in Section~\ref{min:prices}. Thus
$0.666\le\HexPrb(f(x)<f(z))\le p_x h_z$. Use
$h_z\le R_x+2.848$ by Theorem~\ref{min:geom:main}.

Otherwise put $B=P\Hexrem D(x)$, let $p'$ be the first probability
of $x$ in $B$ and $h'$ its mean rank there. Again there are $K$
slots for $x$ in a uniform order of $B\Hexrem\{x\}$, with
$\HexE K=1/p'$. Summing the ranks $1,\dots,K$ gives
\[
             2h'=1+\frac{\HexE K^2}{\HexE K}\ge1+1/p'.
\]
Deletion of the ideal $D(x)$ gives $h'\le h_x\le R_x+1.848$,
as required.
\end{proof}

Write $O_{x,j}$ for the probability of observing $x$ at rank $j$
in the word, and $B_{x,t}$ for the probability that $x$ is missing
and $T=t$. Both can be read from the word. Then
\begin{align}
 h_x&\ge\sum_j j O_{x,j}+\sum_t(t+1)B_{x,t},
     &&x\in Q,\label{min:three:lower}\\
 h_x&\le\sum_j j O_{x,j}+\sum_t(t+1/a_x)B_{x,t},
     &&x\text{ minimal}.\label{min:three:upper}
\end{align}
Indeed, rank $T$ is occupied by an outside element. Conditional on
the actual segment through rank $T$, the further wait for any missing
minimum has mean at most $1/a_x$ by Lemma~\ref{min:three:available}
and a geometric sum.

Use the lemma also within the record. A state $(I,s)$ means that
the first $|I|+s$ positions contain exactly the known elements in
$I$ and $s$ outside elements, where $0\le s<q$. Suppose
$D(x)\subseteq I$ and $x\notin I$. Let $A$ be this state event
and let $C$ be the event that the state occurs and $x$ is next.
Even at the end of the word we know whether $x$ is next, since
the omitted element is outside $Q$. We have
\begin{align}
 \HexPrb(C)&\ge a_x\HexPrb(A),\label{min:three:state}\\
 \HexPrb(C)&\ge p_x-b_x(1-\HexPrb(A)) &&(x\text{ minimal}),\label{min:three:state2}
\end{align}
where $b_x=1$ at the first label and $b_x=0.334$ for all other
minima. Indeed, $p_x\le b_x$ by comparison with the first label,
and $\HexPrb(C)\ge p_x\HexPrb(A)$ for minima.
The certificate uses~\eqref{min:three:state2} only when $s=0$ and
$|I|\le2$. Finally, for $r_x<r_y$,
\begin{equation}\label{min:three:inv}
 \HexPrb(\text{$y$ appears with $x$ still missing})\le0.334.
\end{equation}

\subsection{Fitting the records to the mean ranks}\label{min:three:systems}

\subsubsection{Rank inequalities}
Here we list the remaining inequalities used in the proof. Let
$H_j$ denote the mean rank at majority label $j$, with $H_0=0$.
For each known minimum put $L_x=H_{r_x-1}$, $U_x=H_{r_x+1}$.
Thus $h_x=H_{r_x}$. Use the bounds
\[
 |h_x-r_x|\le1.848,\qquad
 U_x\le r_x+2.848,\qquad L_x\ge r_x-2.848
\]
from Theorem~\ref{min:geom:main}. By Section~\ref{min:app:span},
\[
 H_v-H_u\ge G(v-u),\qquad
 G(l)=\max(0.663l,0.7l-0.072)\qquad(1\le u\le v).
\]
Use this for $u=r_x$ or $r_x+1$ and $v=r_y$ or $r_y-1$ when
$r_x<r_y$, using neighboring values only for minima and only if
$u\le v$ follows from the label restrictions. Identify equal
positions whenever the two labels are specified and consecutive.
We also use $U_x\ge h_x+0.663$.

For a known element $x$, let $A_x$ be the maximal elements of
$D(x)$ and put
\[
 W_x=h_x-\sum_{z\in A_x} h_z+\max(0,|A_x|-1).
\]
By conditional insertion, the mean distance $w_x$ to the first
successor is also the mean distance to the last predecessor,
using ranks $|P|+1$ and $0$ for missing endpoints. The rank
of the last predecessor is a maximum over $A_x$, so $w_x\ge W_x$.
For $r_x<r_y$ Theorem~\ref{min:geom:main} gives
\[
 h_y-h_x\ge\max\{0.39+0.072(W_x+W_y),\
                     0.43+0.092\max(W_x,W_y)\}.
\]
If $x\prec y$ then also $h_y-h_x\ge W_x$. For a minimum $x$ we
have $W_x=h_x$, giving $U_x\ge1.092h_x+0.43$.

For every minimum $x$ after the first label use the two neighbor
estimates of Section~\ref{min:prices},
\[
 L_x\le0.67933 U_x-c,\qquad h_x\ge1.247L_x+d.
\]
Take $(c,d)=(0.16,0.5)$ when the preceding label is known to be
nonminimal, and $(0.0974,0.333)$ otherwise. Here the preceding
label is known to be nonminimal if the previous member of $Q$
in label order is nonminimal and all minima are in $Q$, or if a
gap just before $x$ is specified in the five-minimum argument below.
For each known minimum also use $a_x\le p_x\le b_x$ and
\[
             v^2p_x+U_x/0.666\ge2v
             \qquad(v=1,1.5,2,\ldots,20).
\]
These are linear consequences of $U_x\ge0.666/p_x$ obtained by
squaring $vp_x-1$. Recall that $p_x=O_{x,1}$.

\subsubsection{The known elements}
First suppose there are at least five minima. Take the first five
in majority order as $Q$. The first label is minimal. We distinguish
three possibilities for the length $k$ of the initial run of minima,
capped at three. In each case the first $k$ members of $Q$ have
labels $1,\ldots,k$. For $k<3$ the next member has label at least
$k+2$. Use $\sum_{x\in Q}p_x\le1$. These are the first three
systems in the certificate.

Now suppose there are exactly four minima. Take an initial segment
of the majority labels, ending at the first of the following events.
\begin{enumerate}
\item Label $5$ has been reached.
\item A second nonminimal label has been reached.
\item A nonminimal label $j$ has been reached for which either
$1\not\prec j$ or $j-1\prec j$.
\end{enumerate}
Let $k$ be the length of this segment. Adjoin all missing minima to
form $Q$. This is an ideal with at most six elements, since we have
kept at most two nonminimal labels. The rule only serves to choose
how much information to record.

For clarity, the possible sets of predecessors of the next label
are exactly the ideals of the order already written, allowing the
empty ideal while fewer than four minima have been written. Starting
with the empty segment and using the three stopping rules gives
the following counts.
\[
\begin{array}{c|rrrr|r}
 k&2&3&4&5&\text{total}\\ \hline
 |Q|=5&1&2&5&18&26\\
 |Q|=6&0&0&5&31&36
\end{array}
\]
Use $\sum_{x\text{ minimal}}p_x=1$ and require some $d_x=0$.
In these arguments and the one below the unspecified labels are variables in increasing
order, with successive differences at least one and all minimal
labels at most $14$. In particular we can take $R_x=r_x$ for the
first $k$ known elements and $R_x=14$ for the rest.

Finally suppose there are exactly three minima. We show that
labels $1,2$ are minimal and $D(3)\subseteq\{1\}$. Use the same
rules on the first-place probabilities and the deadlines as for
exactly four minima. Encode a prefix of length $k$ by
$(a_1,\ldots,a_k)$ where
\[
                 a_i=\sum_{j\in D(i)}2^{j-1}.
\]
If the claim fails, the prefix begins with $(0,1)$, $(0,0,2)$
or $(0,0,3)$. For each of the following eight prefixes record
one more label, branching over its possible predecessor ideals as
above, with at most three minima allowed.
\[
\begin{gathered}
 (0,1),\quad (0,0,3),\quad (0,1,0),\quad (0,1,1),\quad (0,1,3),\\
 (0,1,0,0),\quad (0,1,0,3),\quad (0,1,1,3).
\end{gathered}
\]
Stop at all other prefixes and adjoin any missing minima, giving
$44$ further systems. For example $(0,1,0,3,3)$ records a minimum,
its successor, a second minimum and two more elements with the first
two labels as predecessors. We add the third minimum at an unspecified
label.

\subsubsection{The rational certificates}
\begin{proof}[Proof of Theorem~\ref{min:main}]
Each of the $3+62+44$ systems consists of the inequalities above.
Each is impossible by a single nonnegative linear combination.
We give the verification details so the numerical part can be checked
independently of the method used to find the combinations.

The file \texttt{three.json} supplies the predecessor sets, $k$,
$q$ and a list of nonnegative integer multipliers in each case.
The program \texttt{verify\_three.py} generates the cases itself.
It checks the case data and uses $2\le q\le6$. The
stopping time may differ from one system to another since every
choice gives valid inequalities.

Each row has the form
\[
          a\cdot z+\HexE g(\text{word})\le b,
\]
where $z$ consists of the variables $r_x,h_x,L_x,U_x$ that are
used, all between zero and twenty. Here $g$ is a linear combination
of indicators of the events read from the word. Write
$a_*,g_*,b_*$ for the sums using the given multipliers.
By~\eqref{min:three:counts}, it suffices to check that
\[
 b_*+20\sum_i\max(0,-a_{*,i})
    +\max_d\frac1{n_d}\sum_{\text{words for }d}(-g_*(\text{word}))<0.
\]
Indeed the left side would have to be at least zero for the actual
poset.

To compute the last term, fix $d$ and start at $(\varnothing,0)$.
Append an unused seen element if its predecessors are present, or
append mark $s+1$ if $s<q-1$ and all elements with $d_x\le s$ are
present. End when all seen elements and all marks have been written.
Every event in the calculation is detected at a state, on a step
or at the end. Thus $-g_*$ is an additive score. Keep the number
of paths and their total score at each state. A step worth $u$
from a state with $N$ paths of total score $V$ contributes $N$
paths of total score $V+Nu$ at the next state. This computes the
displayed average with integer arithmetic after clearing denominators.

Running \texttt{python3 verify\_three.py} beside \texttt{three.json}
verifies the strict inequality in all $109$ systems. The first three checks exclude five or more minima. The next $62$
exclude exactly four, and the last $44$ establish the assertion
about the first three labels. Reversing the order
proves the assertion for maximal elements.
\end{proof}

\subsection{An inequality for two of the minima}\label{min:s:three}
We begin with an inequality for two minima. In this and the remaining
sections a mark means the position of a first successor in a fixed list
of the other elements, using length plus one if necessary.
\begin{HexLemma}\label{min:lem:threeprice}
Let $b,c$ be two distinct minimal points and $a$ any other point.
In a uniform linear extension,
\[
       2h_c+9\HexPrb(f(b)<f(a))+15\HexPrb(f(c)<f(b))\ge15.
\]

\end{HexLemma}
\begin{proof}
Fix the relative order after removing $b,c$. Insert them in order
of increasing first-successor marks, with $s$ options at the first
step and $r\ge s+1$ at the second. We prove the inequality
conditionally.

Suppose $b$ goes in first. Its mean rank before the second insertion
is $(s+1)/2$, so the conditional probability of $c$ preceding $b$ is
$(s+1)/(2r)$. The conditional probability of $b$ preceding $a$ is at
least $1/s$. Thus the left side is at least
\[
                       r+1+9/s+15(s+1)/(2r).
\]
For $s=2,3$ its excess over $15$ is
$(r-4.5)(r-5)/r$ and $(r-5)(r-6)/r$, respectively, both nonnegative
for integral $r$. Otherwise use the lower bound
$1+9/s+\sqrt{30(s+1)}$, which exceeds $15$ at $s=1,4$ and
is increasing for $s\ge4$.

If $c$ goes in first, its final conditional mean rank is
$(s+1)(1+1/r)/2$, and it precedes $b$ with probability
$1-(s+1)/(2r)$. The rank of $a$ before inserting $b$ is at least
one, and at least two with probability at least $1/s$. Thus $b$
precedes $a$ with probability at least $(1+1/s)/r$. The excess of
the left side over $15$ is therefore at least
$(s+1)(r-6.5+9/s)/r\ge0$, since $s+9/s\ge6$.

\end{proof}
\subsection{A late second or third minimum}\label{min:s:late}
Let $t=0.334$ and $s=1-t$. We continue to write $D_i$ for the
set of strict predecessors of $i$. The label bound from
Corollary~\ref{min:nine:result} is fourteen.
\begin{HexTheorem}\label{min:proj:main}
Assume $\delta(P)\le q_0$. Suppose the minimal elements are
either $1,m$ or $1,2,m$ with $m>3$, and in the latter case
$D_3=\{1\}$. Then $m\le 8$. If $m=8$, then $|D_7|\le2$.
\end{HexTheorem}

We may assume $m\ge8$.
Put $n=m-1$, $x=n$, $y=m$, $d=|D_x|\ge1$, $H=h_x$ and $W=h_y$.
Append a greatest element if necessary to have a label $m+1$.
This preserves the old ranks and all comparison probabilities.
Write $Q=P\Hexrem\{y\}$. In a uniform linear extension of $Q$, let $R_i$
be the rank of $i$, put $R=R_x$, and let $K$ be the rank of the first
successor of $y$, using the final insertion slot if there is none.
Since $y$ is minimal, its $K$ possible slots are exactly
$1,\ldots,K$. Write $\mu=\HexE_Q K$ and introduce a linear functional
\[
                      [F]=\HexE_Q F/\mu .
\]
Thus $[K]=1$, $[1]=1/\mu=\HexPrb(f(y)=1)$, and an event in the order
of the remaining elements has probability $[K\mathbf1_E]$ in $P$.
Throughout, use lower case $k,z$ for values of $K,R$ and write
\[
 v=\min(k,z),\qquad X=kz+v,\qquad Y_0=k(k+1)/2 .
\]
Summing over the $k$ insertion slots gives
\begin{equation}\label{min:proj:insert}
 [X]=H,\quad [Y_0]=W,\quad [v]=p:=\HexPrb(f(y)<f(x))\le t.
\end{equation}

\subsubsection{Input estimates}

By the bounds for the neighbors of a minimum in~Section~\ref{min:prices},
and the displacement bound $|h_i-i|\le1.84747$, we have
\begin{align}
 L:=m-2.85 &< H\le 0.67933(m+2.848)-0.0974-0.063d\le U,\notag\\
 sH/t &\le \mu\le(m+2.848)/s\le M,\qquad
 W\le (m+2.418)/1.092\le Y.\label{min:proj:upper}
\end{align}
Here $sH/t\le\mu$ follows from $H/(\mu+H)\le p\le t$.
The constants $U,M,Y$ are rounded up to thousandths.
For $m\ge15$, the upper bound before rounding for $H$ lies below $L$.
We also bound $d$. Write
$c_1=\HexPrb(f(x)=f(y)+1)=\HexPrb(f(y)=f(x)+1)$, positive by the
incomparability of $x,y$. As in the proof of the corollary on
predecessors in~Section~\ref{min:prices}, we have $p/c_1\ge d+1$ and
\[
 W-H\ge \left((1-p)^2/2-p^2\right)/c_1+(1-p)/2+pd/2 .
\]
Indeed the positive distances have mass at most $c_1$ at each integer
and the first $d+1$ negative distances have mass at least $c_1$ each.
The geometric tail comparison there gives the negative moment
bound $p^2/c_1-pd/2$.
Counting the $d$ predecessors, the other $n-1-d$ labels before $x$
and $y$ gives $H\ge d+1+s(n-1-d)+p$. Adding and simplifying yields
\[
 W\ge s(n-1-d)+\tfrac12+(d+1)/(2p).
\]
This increases with $d$ and decreases with $p$. At $p=t$ it
exceeds $Y$ for $8\le m\le10$ with $d=5$, and also for $11\le m\le12$
with $d=6$.

\subsubsection{An upper bound on the earlier ranks}
First suppose there are three minima. Write $q=1/\mu$ and $p_i=\HexPrb(f(i)=1)$ for $i=1,2$. The starts
$2$ and $y,2$ are disjoint and both have $2$ before $1$.
Deleting the minimal point $y$ does not decrease the first probability
of $2$. Indeed, this probability is the reciprocal of the mean
number of insertion slots for $2$, which cannot increase by the
deletion monotonicity in~Section~\ref{min:prices}.
Thus $p_2(1+q)\le t$. Since $p_1+p_2+q=1$, we get
\[
 h_1\le 1/p_1\le (1-q-t/(1+q))^{-1}
   \le h_*:=\begin{cases}1.68&m=8,\\1.65&m\ge9.\end{cases}
\]
The first bound follows by iterating the same first-probability
monotonicity until $1$ is chosen, and the last by $q\le t/(sL)$.

Let $w_i$ be the expected rank distance to the greatest rank of a strict
predecessor, taking rank zero when none exists. This also equals the
expected distance to the first successor, using the ceiling if necessary.
By Theorem~\ref{min:geom:main} and Section~\ref{min:app:span},
\[
 h_{i+j}-h_i\ge g(j):=\max\{0.66399j,0.7j-0.072\},
 \qquad h_3-h_2\ge0.39+0.072(w_2+w_3).
\]
In particular $1.072 h_2\le 0.928 h_3-0.39+0.072 h_*$,
since $w_2=h_2$ and $w_3=h_3-h_1$.
In the case of two minima take the same values of $h_*$.
Now $1$ is below both $2$ and $3$. The first probability of $1$ is
$1-q$ and $q\le t/(sL)$, so $h_1\le1/(1-q)<1.226$.
We need the same bound for the \emph{sum} of the first two ranks,
\[
 h_1+h_2\le h_*+(0.928h_3-0.39+0.072h_*)/1.072 .
\]
If $D_3=\{1\}$, then $w_2=h_2-h_1$ and $w_3=h_3-h_1$. The gap
gives $1.072h_2\le0.928h_3-0.39+0.144h_1$ and the claim follows
since $1.216\cdot1.226\le1.144 h_*$. If $D_3=\{1,2\}$, insertion
symmetry gives $h_3\ge2h_2-h_1$, which also suffices since
$h_3\ge3$. These are the only possibilities. Hence the same linear
majorant for the sum of ranks below $n$ applies in both cases.

If $d=1$, the sole predecessor of $x$ is minimal, so its mean rank is at
most $H/2$ and $w_x\ge H/2$. Then $h_{n-1}\le0.954H-0.43$ by
the bound $h_n-h_{n-1}\ge0.43+0.092w_x$.
For three minima and $(m,d)=(9,1)$, this and the bound for $h_2$ give
\[
 h_2\le \frac{0.928(0.954H-0.43-g(4))-0.39+0.072h_*}{1.072}
      \le H/2-0.4
\]
by $H\le7.889$. The predecessor of $x$ has label $1$ or $2$,
so in this case we may use $w_x\ge H/2+0.4$.
For two minima the sole predecessor is $1$ and this improvement
follows at once from $H>6.15$ and $h_1<1.226$.
Put $\eta=0.0368$ for $(m,d)=(9,1)$ and zero otherwise.
For $3\le i<n$, use
\[
 h_i\le e_i(H):=\begin{cases}
  0.954H-0.43-\eta-g(n-1-i)&d=1,\\
  H-g(n-i)&d\ge2 .
 \end{cases}
\]
We choose constants $a,c$ such that
\begin{equation}\label{min:proj:a}
 \sum_{i<n}h_i\le h_*+\frac{0.928e_3(H)-0.39+0.072h_*}{1.072}
        +\sum_{i=3}^{n-1}e_i(H) \le aH+c
\end{equation}
by rounding both coefficients up.

Put $\Omega=\sum_{i\le n}h_i-n(n+1)/2$. It counts in expectation
the pairs consisting of a point outside $[n]$ appearing before a
point inside $[n]$. To finish the cases $m=13,14$, count only those
pairs whose outside point is $y$. By~Section~\ref{min:prices} and concavity we get the following
bounds. For the second one use Jensen's inequality to replace
$h_i/(\mu+h_i)$ by the lower bound $\HexE[f(i)/(\mu+f(i))]$,
then use the fact that $n$ distinct positive ranks in increasing
order dominate $1,\ldots,n$.
\[
 \Omega\ge\sum_{i=1}^n\frac{h_i}{\mu+h_i}
   \ge\sum_{i=1}^n\frac{i}{(m+2.848)/s+i}>2.44 .
\]
Substituting the unrounded upper bound in~\eqref{min:proj:upper} into
the middle expression in~\eqref{min:proj:a}, then adding $H-n(n+1)/2$,
gives $\Omega\le1.68$ in both cases. For $d\ge2$ it suffices to use
$d=2$, as this maximizes that upper bound.
This leaves $8\le m\le12$.

\subsubsection{Keeping the rank of one more point}

Let $I=D_x\cup\{x\}$, $J=[n]\Hexrem I$ and $b=|J|=n-d-1>0$. Write $j$
for the greatest label in $J$. In an extension of $Q$ let $r$ be
the rank of $j$ in the restricted order on $J$. Crucially, $r$
is fixed once the relative order on the complement of $I$ is fixed.
By the majority inequalities in $P$,
\begin{equation}\label{min:proj:r}
 [K(b-r-t(b-1))]\le0,\qquad
 [K(\mathbf1_{R\le d+r}-t)]\le0.
\end{equation}
Indeed $b-r$ counts points in $J$ later than $j$.
The number of points outside $I$ preceding $x$ is $R-d-1$.
If this is less than $r$, then $x$ must precede $j$.

We now describe the possible rank laws conditional on the
two relative orders.
Since the first successor of $y$ lies outside $[n]$, $R\ne K$.
For $R>K$, we have $R\ge d+2$. For $R<K$, fix the relative
orders on $I$ and its complement. The rank $k$ of the first successor
of $y$ is fixed, since every point of $I$ is before it.
Let $u$ be one less than the earlier of the ranks of the first
successors of $x$ and $y$, again counting the ceiling.
Both ranks are fixed, and the point at $u+1$ is outside $[n]$.
The conditional law of $R$ is a mixture of laws on $d+1,\ldots,u$
whose masses at $z$ are proportional to
\begin{equation}\label{min:proj:caps}
                 \binom{\min(\ell,z-1)}d,\qquad d\le\ell<u.
\end{equation}
To see this, choose the positions of the $d$ predecessors in their
fixed relative order. Their restrictions from successors in the
complement are coordinatewise upper bounds independent of $z$,
since $x$ is after all $d$. The fraction of admissible $d$-sets
with a given last position $v$ is nonincreasing in $v$. Couple the
first $d-1$ positions for last positions $v+1$ and $v$ by removing
a uniformly chosen unoccupied position from $[v]$ and closing the gap.
The resulting subset is uniform and has only moved earlier.
Taking successive differences of those fractions and summing the
counts $\binom{v-1}{d-1}$ for $v<z$ gives~\eqref{min:proj:caps}.
When $\ell\ge n-1$, the ratios to $\binom{z-1}{d}$ are constant
through $z=\ell+1$ and then nonincreasing. These laws are thus
mixtures of the uncapped laws proportional to $\binom{z-1}d$
on $d+1,\ldots,u'$ for $n\le u'\le u$. We use $\ell=n-1$
to denote these uncapped laws in the calculation.

Define
\[
 C(k)=k(n-k)_++\sum_{i=1}^{n-1}\min(k,i),\qquad
 S=k\min(n,z)-C(k)-kE ,
\]
where $E=\mathbf1_{z\le n}$ on $z>k$. For the capped laws on
$z<k$ use $E=(n-u-(n-k)_+)_+$, and for uncapped laws use $E=0$.
We claim
\begin{equation}\label{min:proj:S}
                          H-\Omega\le [S].
\end{equation}
Indeed $\sum_{i\le n}R_i$ exceeds $n(n+1)/2$ by at least
$(R-n)_++(n-k)_++E$.
If $R>n$, take the earliest $n-1$ other positions omitting $k$.
If $k<R\le n$, omitting $k$ already costs $n+1-k$.
If $R<k$ and $u<n$, the omission of $u+1$ costs $n-u$.
These also justify discarding the correction for the uncapped laws.
Finally $\sum_{i<n}\min(k,R_i)\ge\sum_{i=1}^{n-1}\min(k,i)$.
Using $h_i=[KR_i+\min(K,R_i)]$ proves the claim.

\subsubsection{Two tail estimates}

To control large values of $R$, define, for $l\in\{n,14,22\}$,
\[
 G_l(z)=(z-l)_+\big((z-l)_+-(2U-2d-1)\big),\qquad
 P_l=(k-v)G_l(z)+vG_l(z+1).
\]
Then $[P_l]=\HexE G_l(f(x))\le0$. In fact $f(x)$ is log-concave
on its interval of support by the Kahn--Saks inequality~\cite{KS}
applied with a new least point. Its minimum rank is $d+1$.
For a log-concave mass sequence the ratios of successive tails
are nonincreasing, as follows by summing the ratios of later masses
to the current mass. Thus the mean excess over any $i\ge d$,
conditional on exceeding $i$, is at most $H-d$. For
$Z=(f(x)-l)_+$ this gives
\[
 \HexE[Z(Z-1)]/2=\sum_{i\ge1}\HexE(Z-i)_+
       \le (H-d)\sum_{i\ge1}\HexPrb(Z>i)
       \le (H-d-1)\HexE Z.
\]
For the last inequality one uses
$\HexE Z\le (H-d)\HexPrb(Z\ge1)$. This proves the claim.

Next put
\[
 C_* = k\mathbf1_{z>k}(z-k-U),\qquad
 C_i=\mathbf1_{k=i}\mathbf1_{z>k}(z-k-U),\quad 1\le i\le6.
\]
Then $[C_*],[C_i]\le0$. On $R>K=k$ condition on the prefix in $Q$
ending at the first successor of $y$. The remaining order is uniform.
Deleting the initial ideal cannot increase the mean rank of $x$,
so the conditional expectation of $R-k$ is at most
$\HexE_Q R\le H\le U$ by deletion monotonicity in~Section~\ref{min:prices}.

\subsubsection{An integer certificate}

For each row, the file \texttt{projected.py} supplies
$m,d,a,c,U,M,Y$ and a dictionary of weights $w$.
After $m,d$ all numbers, including the weights, are in millionths.
Unlisted weights are zero. The weights are nonnegative except that
$w_{\rm k}$ is unrestricted. Write
\begin{align*}
 T={}& w_{\rm k} k-w_{\rm q}+w_{\rm p}v+
       w_{\rm Y}Y_0+w_{\rm H}X\\
    &+w_{\rm r} k(b-r-t(b-1))
       +w_{\rm xj}k(\mathbf1_{z\le d+r}-t)\\
    &+\sum_l w_{\mathrm{P}l}P_l
       +w_{\rm Cx} C_*+\sum_{i=1}^6 w_{\mathrm{C}i} C_i .
\end{align*}
We verify $[S+aX]\le [T]$ by checking $T-S-aX\ge0$
on $z>k$, and checking its nonnegative average on every conditional
law~\eqref{min:proj:caps} for $z<k$. It follows from~\eqref{min:proj:insert},
\eqref{min:proj:a} and~\eqref{min:proj:S} that
\[
 0\le [S+aX]+c-n(n+1)/2\le [T]+c-n(n+1)/2 .
\]
On the other hand,~\eqref{min:proj:upper}, \eqref{min:proj:r}
and the tail estimates give the strict upper bound
\begin{equation}\label{min:proj:final}
 [T]+c-n(n+1)/2
 \le c+w_{\rm k}+tw_{\rm p}-w_{\rm q}/M+
       Yw_{\rm Y}+Uw_{\rm H}-n(n+1)/2<0 .
\end{equation}

Here are the details of the infinite ranges in the check.
Put $\alpha=a-w_{\rm H}\ge0$, $\beta=w_{\rm Y}>0$,
and $G(z)=\sum_l w_{\mathrm{P}l}G_l(z)$. The maximum
\[
             Z_* = \max_{z\ge1}\big(\alpha(z+1)
                         -\min(G(z),G(z+1))\big)
\]
is attained on $1\le z\le200$. Indeed from there on $G$ is a
convex quadratic with $G(z+1)-G(z)\ge\alpha$.
For $k\ge7$ we have $C_i=0$ and $C_*\ge-kU$.
Using $X\le k(z+1)$, $S\le kn$ and discarding nonnegative terms,
it therefore suffices that
\[
 w_{\rm k}+\beta(k+1)/2\ge n+Z_*+Uw_{\rm Cx}+w_{\rm q}
                  +t(w_{\rm xj}+(b-1)w_{\rm r}).
\]
This holds for $k$ from the cutoff in the table onwards.

For each smaller $k$ and $z>k$, use $r=b$ in the term with
$w_{\rm r}$ and replace $\mathbf1_{z\le d+r}$ by zero.
The resulting lower bound on the difference is nondecreasing
in $z$ beyond $200$, by the same property of $G$.
Check it for $\max(k+1,d+2)\le z\le\max(k+1,d+2,200)$.
For $z<k$, loop over $1\le r\le b$ and $d\le\ell\le n-1$.
One $r$ suffices if $w_{\rm xj}=w_{\rm r}=0$.
Accumulate the unnormalized weighted sum of $T-S-aX$ without
the $kE$ term up to each possible endpoint $u<k$, using the masses
in~\eqref{min:proj:caps} or the uncapped version if $\ell=n-1$.
For $u>\ell$, restore $kE$ times the total mass and check
nonnegativity. All these checks use integers, scaling the differences
by $10^{12}$.

\begin{center}
\begin{tabular}{ccrr@{\qquad}ccrr}
$m$&$d$&cutoff&upper bound&$m$&$d$&cutoff&upper bound\\
\midrule
8 & 3 & 117 & $-166416$ & 11 & 1 & 98 & $-1333659$\\
8 & 4 & 116 & $-70259$ & 11 & 2 & 92 & $-1127673$\\
9 & 1 & 118 & $-94962$ & 11 & 3 & 90 & $-2572181$\\
9 & 2 & 128 & $-799083$ & 11 & 4 & 86 & $-4495410$\\
9 & 3 & 73 & $-735309$ & 11 & 5 & 79 & $-6507187$\\
9 & 4 & 68 & $-1357348$ & 12 & 1 & 105 & $-3287838$\\
10 & 1 & 143 & $-588456$ & 12 & 2 & 99 & $-2684519$\\
10 & 2 & 134 & $-735040$ & 12 & 3 & 97 & $-4077060$\\
10 & 3 & 82 & $-1471986$ & 12 & 4 & 94 & $-5864861$\\
10 & 4 & 76 & $-3328777$ & 12 & 5 & 92 & $-8466775$\\
\end{tabular}
\end{center}
Here the last column in each block bounds~\eqref{min:proj:final} in
millionths.
Running \texttt{python3 projected.py} verifies all the inequalities
with Python's standard integer and rational arithmetic.
This proves Theorem~\ref{min:proj:main}.

\subsection{A common finite calculation for both numbers of minima}
Let $t$ be the number of minima and $m$ the largest label among
them. Theorem~\ref{min:main} and the projection reduce the alternatives
to the following.
\begin{enumerate}
\item $t=2$. The minimal labels are $1,m$ with $2\le m\le8$.
At $m=2$ we need only exclude $D_3=\{2\}$ and $D_3=\{1,2\}$.
\item $t=3$. The minimal labels are $1,2,m$ with $3\le m\le8$.
For $m>3$ we also know $D_3=\{1\}$.
\end{enumerate}
In both cases $m=8$ requires $|D_7|\le2$. For $m=7$ we have
$|D_6|\le3$. Indeed, the lower bound on $W$ in
Section~\ref{min:s:late} uses only the comparisons and the number
of predecessors of the label before a minimum. At $d=|D_6|\ge4$
it gives
\[
 h_7\ge0.666(5-d)+\tfrac12+\frac{d+1}{2(0.334)}
   >8.65>\frac{7+2.37}{1.092},
\]
contrary to the gap after the minimum. No other labels are
excluded before the finite calculation.

\subsubsection{Rank bounds for a selected ideal}
For now use $\delta(P)\le1/3$ to derive the score coefficients.
The branching rules below remain valid up to $q_0$.
Put
\[
 g_0(a)=\max\{0.666a,0.7a-0.072\},\quad
 U=m+2.8,\quad Y=(U-0.43)/1.092,\quad d=|D_{m-1}|.
\]
Use $d=1$ as a lower bound if $m-1$ is omitted at $m=7,8$.
Since $w_m=h_m$, the next gap gives $h_m\le Y$.
For a minimal label $j$ and any $i<j$ we have
\begin{equation}\label{min:sharp1}
 h_j\ge 1.25h_i+\tfrac13+|D_i|/6,\qquad
 h_i\le0.68 h_{j+1}-0.097-0.063|D_i|.
\end{equation}
For the second bound see Section~\ref{min:prices}.
For the first put $p=\HexPrb(f(j)<f(i))$, $a=\HexPrb(f(j)=f(i)+1)$.
The proof there gives $h_i\le p(1+p)/a$,
$a\le p/(|D_i|+1)$, and
\[
 h_j-h_i\ge (1-p)^2/(2a)+(1-p)/2-
                   (p^2/a-p|D_i|/2).
\]
The subtracted quantity increases with $p$ for $p\ge a(|D_i|+1)$.
Replacing $p$ by $1/3$ in both bounds thus gives
$h_j-h_i\ge1/(9a)+1/3+|D_i|/6$ and $h_i\le4/(9a)$.

It follows that
\[
 H=\min\{0.68U-0.097-0.063d,\ (Y-(2+d)/6)/1.25\}
 \quad\Longrightarrow\quad
 h_i\le H-g_0(m-1-i)\quad (i<m).
\]
Always take also $h_i\le i+1.8$. When $t=2$,
$h_1\le1.5$ since the probability $p_1$ of starting with $1$
is at least $2/3$ and cannot decrease before $1$ appears.
If $m>2$, then $1\prec2$, and either first or second place for $m$
makes it precede $2$. Writing $p_m=\HexPrb(f(m)=1)$ gives
$1-(1-p_m)^2\le1/3$, whence $h_1\le1/(1-p_m)<1.226$.
When $t=3$ and $m\ge5$, use
\[
 h_1\le(1-v-1/(3(1+v)))^{-1},\qquad v=1/(2(m-2.8)).
\]
Indeed $p_m\le1/(2h_{m-1})\le v$ by
Lemma~\ref{min:geom:span}, and the two starts $2$ and $m,2$ give
$p_2(1+p_m)\le1/3$.
For $t=3$ we have $h_m\ge3.5$ by Lemma~\ref{min:lem:threeprice}
with $(a,b,c)=(1,2,m)$.

\subsubsection{Exhaustive branching}
Use the code $\sum_{i\in D_j}2^{i-1}$ for the $j$th strict
predecessor set in local numbering. All selected labels are in
order of increasing absolute label and form an ideal. At an
ordinary branch adjoin a point with any nonempty predecessor
ideal of the previous order. Insert the empty ideal precisely at
the prescribed minimal labels. Start from the alternatives just
listed, and stop a branch exactly when a certificate is present.
There are three modes.
\begin{enumerate}
\item For $m\le6$ the selected ideal is a prefix including
all minima. It has at most seven elements.
\item For $m=7$ select the first $k\le6$ labels and a new dummy
bottom below every point. Shift the selected ranks and caps by
one, and give the dummy rank one. The event that the extension
begins with the dummy and an exterior point is exactly the event
that the original first point is label 7. Indeed every other
minimum is selected. By Lemma~\ref{min:three:available} and its proof,
this event has probability at least $(1-q_0)/9.8>0.068$.
Indeed the mean rank of label $8$ is at most $9.8$, and
label $7$ precedes it with probability at least $1-q_0$.
When $k=6$ keep only $|D_6|\le3$.
\item For $m=8$ use the first $k\le5$ labels and label 8.
If $k=5$ does not suffice, also select label 7, ranging over all
nonempty ideals of $[5]$ of size at most two as $D_7$. Indeed
$6\notin D_7$. Otherwise $D_6$ has size one, since $6$ is nonminimal
and $|D_7|\le2$. Its sole predecessor is a minimum, whence
$w_6\ge h_6/2$ by insertion symmetry. Counting the six distinct
ranks gives $21\le6h_6-15\cdot0.666$. Thus
$h_7\ge h_6+w_6\ge1.5h_6>7.2$, whereas
Corollary~\ref{min:geom:ancestors} with $h_9\le10.8$ gives $h_7\le0.68\cdot10.8-0.16<7.2$.
\end{enumerate}

\subsubsection{The integer scores}
Take a nonnegative integer combination of the following expressions,
each with nonpositive mean at $\delta(P)\le 1/3$.
We describe them before multiplying
by $3000$.
\begin{itemize}
\item A selected rank minus its upper bound, with the bound rounded
up to thousandths. Use the shifted ranks in the dummy mode.
\item For incomparable selected labels $i<j$ the indicator that
$j$ precedes $i$, minus $1/3$.
\item For consecutive selected real labels $i<j$ the quantity
$f(i)-f(j)+0.666(j-i)$ using absolute labels.
\item For a consecutive pair ending at a minimal label and in
the absence of a dummy, the first bound of~\eqref{min:sharp1}
in the form $1.25f(i)-f(j)+(2+|D_i|)/6$.
\item In the three-minimum case when $m$ is selected, $3.5-f(m)$.
\item For either number of minima, when $m+1$ is selected, also
$0.68 f(m-1)-f(m+1)+0.097+0.063d$ and
$1.092 f(m)-f(m+1)+0.43$. The former is a weakening of the
second inequality in~\eqref{min:sharp1}, since both ranks are positive.
\item In the dummy mode, $0.068$ minus the indicator of the
initial event described above.
\end{itemize}
In particular all probabilities in the score are unconditional.
We show that the score has positive conditional expectation for
every order of the exterior. For $\delta(P)\le 1/3$ this already
contradicts the nonpositive expectation.

\subsubsection{Conditional insertion}
Fix the relative order of the exterior, keeping this whole order
fixed. Number insertion slots starting at one, before the first
exterior element. Each selected label has a deadline, the position of
its first exterior successor or the final slot if it has none.
The admissible insertions are exactly the arrangements of the selected
ideal in its own order with each point in or before its deadline slot.
The least deadline is one since every minimum is selected (including
the dummy when present), so the first exterior point must have a
selected predecessor. There is at least one exterior point after
appending a chain if necessary.

Let $n$ denote the number of selected points. Order them by deadline,
breaking ties to form a linear extension $\sigma$ of the ideal.
The first block consists of slot one. The subsequent blocks have
lengths $z_1,\ldots,z_{n-1}$, the differences of consecutive
deadlines. We allow all nonnegative integer values. For each possible
relative order $\pi$ of the selected labels and assignment to these
blocks let $r_j$ count the labels in block $j$, numbering from zero.
The assignment must be nondecreasing in $\pi$, with
\[
 r_0+\dots+r_j\ \ge \max_{1\le i\le j+1}\operatorname{pos}_{\pi}(\sigma(i))
 \qquad(0\le j<n).
\]
The positions here start at one. The inequalities enforce precisely
the deadlines. The multiplicity of this assignment is
$\prod_{j=1}^{n-1}\binom{z_j+r_j-1}{r_j}$,
taking a factor as one for $r_j=0$.

The rank of a label in block zero is its position in $\pi$.
For a label in block $j>0$ that is the $u$th label of that block,
its conditional expected rank exceeds its position in $\pi$ by
\[
 1+\sum_{a=1}^{j-1}z_a+\frac{u(z_j-1)}{r_j+1}.
\]
This follows by distributing the $z_j-1$ intervening exterior entries
in $r_j+1$ gaps. A zero-length block receiving a point has zero
multiplicity. Inversions depend only on $\pi$. In dummy mode the
additional event is equivalent to $r_0=1$.

The sum of the scores over all insertions is therefore a polynomial
in $z_1,\ldots,z_{n-1}$. We give details of its construction in
\texttt{polynomial.cpp}. For fixed $\sigma$, group the orders $\pi$
by the successive increases of the running maxima in the display
above. This gives the latest feasible block assignment for each order.
For each group store the sum of scores computed with the ranks
inside $\pi$, the sum of rank weights at each position, and the
extra event weight for orders beginning with the first local name.
Move entries from block $j$ to block $j-1$, processing $j$ from
$n-1$ down to one and $r_j$ in decreasing order. Summing the stored
data at each step counts every feasible assignment once. Indeed
the number moved across each boundary is uniquely determined
by the change of the cumulative block count at that boundary.

For each $j>0$ put $r=r_j$ and let $A,B$ be the sum of the rank
weights in that block and their sum weighted by the ordinal $u$
within the block. Let $C$ be the sum of all rank weights in later
blocks. The rank correction attributable to this block is
$A+(z_j-1)B/(r+1)+z_jC$. Multiplication by the block count gives
\[
 (A-B-rC)\binom{z_j+r-1}{r}
   +(B+(r+1)C)\binom{z_j+r}{r+1}.
\]
This identity explains the integer arithmetic used for the rank
terms. The program converts each factor in turn using
\[
 \binom{z+r-1}{r}=\sum_{a=1}^r\binom{r-1}{a-1}\binom za
 \qquad (r>0).
\]
A positive constant and nonnegative remaining coefficients in
the resulting product basis imply strict positivity for all
nonnegative integers. Otherwise split a variable at zero and
replace it by $z+1$ on the positive branch. Pascal's identity gives
the new coefficients. Both branches are always checked.

\subsubsection{Results and replay}\label{min:results}
The table counts terminal certificates at each final minimal label.
\[
\begin{array}{c|rrrrrrr|r}
 t\backslash m&2&3&4&5&6&7&8&\text{total}\\\midrule
 2&15&97&34&37&54&51&47&335\\
 3& &97&173&35&37&88&66&496
\end{array}
\]
The checker \texttt{check.py} uses \texttt{scope.py} to generate
the branches and admissible scores. It consumes the multipliers in
\texttt{certs.jsonl} once each and sends the resulting integer
scores to \texttt{polynomial.cpp}. It certifies $831$ rows and
$52\,811$\ orders of deadlines, with $375\,453$\ positive
regions in the binomial basis. Run \texttt{sh verify.sh} in \texttt{minima/} to check
all three calculations, using Python 3.10 or later with assertions
enabled, a C++17 compiler and the GMP C++ library.

\subsubsection{A uniform margin for the same certificates}\label{min:sec:margin}
Write $Q=1/3+\varepsilon$ with $0\le\varepsilon\le q_0-1/3$ and
assume $\delta(P)\le Q$. The stopped-word and projection checks use
the relaxed comparison bound $0.334$ and the rank estimates at
$q_0$, so the same branches must still be considered. We retain
the original scores of the last check, including their rounded caps.
We show that each individual term, before multiplication by its
weight or by $3000$, has expectation at most $43\varepsilon$.

For the first inequality in~\eqref{min:sharp1}, use $p\le Q$ in
its proof. With $d_i=|D_i|$ this gives
\[
 h_j-h_i\ge \kappa(Q)h_i+c_{d_i}(Q),\qquad
 \kappa(Q)=\frac{(1-Q)^2/2-Q^2}{Q(1+Q)},\qquad
 c_d(Q)=\frac{1-Q+Qd}{2}.
\]
Indeed $h_i\le Q(1+Q)/a$ and the numerator in $\kappa$ is
positive. On $[1/3,0.334]$ we have $0<\kappa\le1/4$ and
\[
 |\kappa'|=\frac{1+Q+\kappa(Q)(1+2Q)}{Q(1+Q)}<4.
\]
For all pairs used in these scores and in the bound on $H$,
$d_i\le6$ and $h_i\le9.8$. Thus $|c_{d_i}'|\le2.5$,
and $4(9.8)+2.5<43$ bounds the loss per unit $\varepsilon$.
The second inequality in~\eqref{min:sharp1} is unchanged. Consequently
the bound on $h_{m-1}$ given by $H$ increases by at most
$43\varepsilon/1.25$, including when a lower bound on $d$ is used.
The same error bound propagates through the subtracted spans.

For the special caps on $h_1$, the two-minimum bounds become
$1/(1-Q)$ and, for $m>2$, $1/\sqrt{1-Q}<1.226$.
The first has derivative less than $3$. For three minima with
$m\ge5$, the same first-place argument gives
\[
 h_1\le \left(1-v(Q)-Q/(1+v(Q))\right)^{-1},
 \qquad v(Q)=\frac{Q}{(1-Q)(m-2.8)}.
\]
Here $p_m\le v(Q)$ follows from Lemma~\ref{min:geom:span} with
$h_{m-1}/(\mu+h_{m-1})\le Q$.
Since $v<0.229$, $0<v'<1.03$, the denominator exceeds $0.43$
and its derivative has absolute value at most $1+v'$. The resulting
cap has derivative of absolute value less than $12$.
Taking minima of upper bounds, then allowing the original upward
rounding and any dummy shift, preserves the error bound
$43\varepsilon$. For an inversion the additional error is at
most $\varepsilon$, and Lemma~\ref{min:lem:threeprice} gives
$h_m\ge3.5-12\varepsilon$ for three minima.
All other terms use estimates valid throughout the interval.

For completeness we bound the positive margin independently of the
size of the exterior. Denote the selected ideal by $I$ and the
poset used for insertion by $P'$ (including the dummy if used).
There are at most seven selected ranks, each of mean less than
$10$ by displacement, also after the dummy shift when $m=7$.
The sum of the selected ranks has mean less than $70$.
By Markov's inequality at least half of all extensions have
every selected rank at most $140$. Specifying the exterior order
and these ranks determines the extension, so
\[
                    e(P')\le 2\cdot140^7 e(P'\Hexrem I).
\]
For each exterior order the sum of the weighted scores multiplied
by $3000$ is a strictly positive integer by the polynomial test.
The expectation of the weighted score before scaling is therefore
at least $1/(6000\cdot140^7)$. Let $B$ be the largest sum of
multipliers in one row. The following additional Python check
on the same data gives $B=10\,000\,004$.
\begin{verbatim}
import json
with open("certs.jsonl") as rows:
    B = max(sum(w for i, w in json.loads(r)[-1]) for r in rows)
assert B == 10000004
\end{verbatim}
Thus the upper bound $43B\varepsilon$ on the expected score is
incompatible with its lower bound throughout the stated range,
\[
 0\le\varepsilon\le10^{-30}
 \quad\Longrightarrow\quad
 43B\varepsilon\le43B\cdot10^{-30}<\frac{1}{6000\cdot140^7}.
\]
In particular, no change of the weights or the polynomial tests
is required.

\begin{proof}[Conclusion of Theorem~\ref{min:endmain}]
The finite calculation excludes all remaining three-minimum
possibilities, and all two-minimum possibilities except
$\HexMin P=\{1,2\}$ and $D_3=\{1\}$. If $3$ were the only
point with sole predecessor $1$, the starts $2$, $12$ and $13$
would exhaust the extensions. The first probability is at most
$\delta(P)$, the second is at most the first by swapping $1,2$,
and the third is at most $\HexPrb(f(3)<f(2))\le\delta(P)$.
Their sum excludes $\delta(P)<1/3$. This last step requires
strict inequality. For example, the disjoint union of a two-element
chain and a singleton has balance $1/3$ and only one point whose
sole predecessor is label $1$. Reversing the order proves the
dual assertions.
\end{proof}

\subsection{Exponential spacings and rank differences}\label{min:app:average}
We use the FKG inequality on the order cone below. One can truncate
and approximate on finite product grids, since the order constraints
are closed under coordinatewise minima and maxima and the weight is
log-modular. The other analytic fact used here is Pr\'ekopa's
theorem on log-concave marginals.
Use coordinates $Z_x$ and a ceiling $R$, with density proportional to
\[
 e^{-R}\,\mathbf 1\{0\le Z_x\le R\text{ for every }x,\quad
                    Z_x\le Z_y\text{ if }x\prec y\}.
\]
On fixing the order of the coordinates, their spacings, including
the first and last spacings, are independent exponentials of mean
one. This follows by changing variables from the sorted coordinates and
$R$ to the $n+1$ spacings. Thus the order is a uniform linear extension,
$\HexE Z_x=h_x$, and $\HexE R=n+1$. Given all other coordinates and the
ceiling, $Z_x$ is uniform between the greatest predecessor coordinate and
the least successor coordinate, with the usual endpoints $0,R$.
Consequently $w_x$, defined by the last predecessor rank, is also
the expected distance to the first successor and the expected
half-length of the conditional interval. In particular it is
unchanged by taking the dual.

\begin{HexLemma}\label{min:geom:mad}
Suppose $x\Hexinc y$ and $p=\HexPrb(f(y)<f(x))\le167/500$.
Write $D=f(y)-f(x)$, $b_j=\HexPrb(D=j)$,
$\ell=p/b_1$, $r=1+1/\ell$. Then $\ell\ge1$ and
\begin{equation}\label{min:geom:growth}
     \HexPrb(D\le j)\le p r^j,\qquad
     \HexE\Hexpos{j-D}\le p\ell r^j\qquad(j\in\mathbb Z_{\ge0}).
\end{equation}
\end{HexLemma}
\begin{proof}
Consecutive placements of the two incomparable points occur with
either sign and are exchanged by a swap. Thus $0<b_1=b_{-1}\le p$.
Write $F$ for the distribution function of $Z_y-Z_x$. Its density on the
positive half-line is
$\sum_{j\ge1} b_j e^{-t}t^{j-1}/(j-1)!$, by the exponential spacing
description. The density is continuous at zero and has value $b_1$.
Pr\'ekopa's theorem gives log-concavity of $F$, so
$F(t)\le p\exp(t/\ell)$ on the entire line and
$p(b_2-b_1)\le b_1^2$ by differentiating on the right at zero.
The Kahn--Saks theorem on positive rank distances~\cite[Thm.~2.5]{KS}
gives log-concavity of the $b_j$ for $j\ge1$. One may impose $x\prec y$
here, changing all positive terms by the same factor. Their support is
an interval since the linear extensions of this enlarged order are
connected by adjacent swaps of incomparable points, each changing the
distance by at most one. Connectivity follows by moving the desired
first element to the front and repeating. Hence $b_j\le b_1r^{j-1}$
for $j\ge1$. Summation gives the first inequality
of~\eqref{min:geom:growth}. For the second, note that
\[
   \HexE\Hexpos{-D}=\HexE\Hexpos{Z_x-Z_y}=\int_{-\infty}^0 F(t)\,dt\le p\ell,
\]
then sum the first inequality from $0$ to $j-1$.

\end{proof}

For $j=2$, the second estimate implies
$\HexE D\ge2-p\ell(1+1/\ell)^2$. To see positivity for every
$\ell$, use the following continuous
argument. The bound $F(t)\le p e^{t/\ell}$ for every real $t$ means that
$Z_y-Z_x$ stochastically dominates $\ell(\log(1/p)-E)$ for a
mean-one exponential $E$. The mean of the lower bound is positive. Thus when $\delta(P)\le 0.334$, heights are
distinct and the increasing order of heights is the majority order.
\subsection{The span of four labels}\label{min:app:span}
Use $\delta(P)\le q_0<q=0.334$, with labels in order of increasing $h$.
\begin{HexTheorem}
For any labels $x<y<z<w$ one has
\[
 h_w-h_x\ge2.1.
\]
For two and three labels, respectively, one has
\[
 h_y-h_x>0.66399,\qquad
 h_z-h_x\ge
 \begin{cases}
  1.328,&x\prec z,\\
  1.42,&x\Hexinc z .
 \end{cases}
\]
Consequently $h_j-h_i\ge0.7(j-i)-0.072$ whenever $i<j$.
\end{HexTheorem}

\subsubsection{One pair}
For $T=f(v)-f(u)$ and incomparable $u<v$, write $p=\HexPrb(T<0)$,
$a=\HexPrb(T=1)=\HexPrb(T=-1)$, $l=p/a$, $d=\HexE T$, and $b_k=\HexPrb(T=k)$.
By Lemma~\ref{min:geom:mad}, $p\le q=0.334$, $l\ge1$,
$b_2\le a(1+1/l)$ and $\HexE T_-\le pl$, where $T_-=\max(-T,0)$.
We also have
\begin{equation}\label{min:eq:input}
 d\ge\max\{0.48+0.0966l,L_2(l),L_3(l),L_4(l)\},
 \qquad L_r(l)=r-ql(1+1/l)^r .
\end{equation}

Indeed the estimate on $\HexE(r-T)_+$ in~\eqref{min:geom:growth} gives
$d\ge L_r(l)$ for every integer $r\ge1$. For clarity, maximize these
bounds over $r$. Each $L_r$ is concave in $l$. Differences in $r$
are $1-0.334(1+1/l)^r$, so the upper envelope consists of concave
arcs with endpoints at $1$ and $l_r=(0.334^{-1/r}-1)^{-1}$ for $r\ge2$.
At $1$ the maximum is $0.664$ and at $l_r$ it is $r-l_r$.
For real $r\ge2$, $dl_r/dr\le1/\log(1/0.334)<1/1.0966$ by
$2\sinh(v/2)\ge v$ with $v=\log(1/0.334)/r$. Thus
$r-1.0966l_r$ increases and is greater than $0.48$ at $r=2$.
This proves~\eqref{min:eq:input} by concavity.

\begin{HexLemma}\label{min:lem:one}
Set $U=\HexPrb(T\ge3)$. Then
\begin{align}
 d&\ge 2-p(l+2+1/l)+U\ge L_2(l)+U ,\label{min:eq:tail}\\
 d&\ge 2.5-p(l+2.5+2/l)\ge M(l):=2.5-q(l+2.5+2/l).
 \label{min:eq:better}
\end{align}
In particular $d>0.66399$.
\end{HexLemma}
\begin{proof}
When $T=1$, consider the two moves taking $u$ one place earlier
or $v$ one place later by adjacent swaps. Count the legal moves over
all such lists. Every list with $T=2$ is reached, since a point
between $u$ and $v$ is incomparable to at least one of them.
Thus $b_2$ is bounded by the total number of legal moves divided
by the number of extensions.
A list with both moves possible gives a list with $T=3$ by doing
both, and the original list can be recovered. Thus $b_2\le b_1+b_3$,
so $b_2\le(1-p)/2$.

We have $\HexE T_+\ge2(1-p)-a+U$ and $U=1-p-a-b_2$.
Use $\HexE T_-\le pl$ for~\eqref{min:eq:tail}. Then substitute
$U\ge(1-p)/2-a$ for~\eqref{min:eq:better}.
If $d\le0.66399$, then $l<2$ by~\eqref{min:eq:input}. On the intervals
$[1,1.005]$, $[1.005,1.62]$ and $[1.62,2]$, respectively, use
$L_2$, $M$ and $L_3$. Each is concave and exceeds $0.66399$
at both endpoints, a contradiction.
\end{proof}

\subsubsection{A third label}
Let $D=f(y)-f(x)$ and $E=f(z)-f(y)$, where $x<y<z$.
Use subscripts $D,E$ for the quantities in Lemma~\ref{min:lem:one}.
We may assume $d_D+d_E<1.42$. Both gaps are then less than
$0.757$, so both involve incomparable pairs. Also $l_D,l_E<2.35$.
Indeed~\eqref{min:eq:input} first gives $l<2.87$ and $L_4>0.757$
at both $2.35$ and $2.87$.

If $x\prec z$, we have $U_D\ge p_E-a_E$ since $E\le-2$
implies $D\ge3$. The analogous inequality holds on interchanging
$D,E$. If $d_D+d_E<1.328$, each gap is less than $0.665$ and
$l_D,l_E<2$ by~\eqref{min:eq:input}. Thus~\eqref{min:eq:tail} gives
\[
 d_D+d_E\ge\sum_{T=D,E}\big(2-p_T(l_T+1+2/l_T)\big)\ge4-8q,
\]
since $l+2/l\le3$ for $1\le l\le2$. This proves the stated bound.

Suppose $x\Hexinc z$, so the three labels are pairwise incomparable.
Then
\begin{equation}\label{min:eq:adj}
             a_E\le 2(p_D-a_D)+U_D .
\end{equation}
To verify this inequality, take lists with $E=1$, and split them
according to $D$. The case $D=-1$ is impossible. Lists with $D=1$
can be permuted within the consecutive triple to give lists with
$D=-2,E=1$, with no repetitions. Keep lists with $D=-2$ unchanged.
For $D\le-3$, swap $y,z$ to give $D'\le-2,E'=-1$. Thus the images
with $D'\le-2$ have multiplicity at most two. For $D=2$, swap
$y,z$ to give $D'=3,E'=-1$. Keep lists with $D\ge3$ unchanged,
so the images with $D'\ge3$ have multiplicity at most one.
By~\eqref{min:eq:tail} and~\eqref{min:eq:adj},
\begin{equation}\label{min:eq:adjgap}
             d_D\ge 2-q(l_D+4-1/l_D)+a_E .
\end{equation}
The same holds with the two distances interchanged, by duality.

By~\eqref{min:eq:better}, for $T=D,E$,
\[
 a_T\ge\frac{2.5-d_T}{l_T^2+2.5l_T+2}>
           \frac{1.743}{2.35^2+2.5\cdot2.35+2}>0.13.
\]
Hence $d_D,d_E>0.70$. In fact on $[1,1.15]$ use~\eqref{min:eq:adjgap},
whose right side decreases with $l_D$. On $[1.15,1.62]$ and
$[1.62,2.35]$ use $M,L_3$ respectively and check the endpoints.
Since $d_D+d_E<1.42$, both gaps are now less than $0.72$.
Thus $l_D,l_E<1.67$, by $L_3$ on $[1.67,2.35]$, and consequently
$a_D,a_E>0.19$. Repeat the preceding argument with the first
breakpoint at $1.23$ instead of $1.15$. This gives $d_D,d_E>0.71$,
a contradiction.

\subsubsection{A fourth label}
Write $A=f(y)-f(x)$, $B=f(z)-f(y)$ and $C=f(w)-f(z)$.
Suppose $d_A+d_B+d_C<2.1$. Then each gap is less than $0.773$,
so all three pairs are incomparable. Each $l$ is less than $2.45$
by~\eqref{min:eq:input}, first using $0.48+0.0966l$ and then
$L_4$ on $[2.45,3.04]$. Hence $p>0.299$ and $a>0.122$
by~\eqref{min:eq:better}. Indeed
$l+2.5+2/l$ is convex on $[1,2.45]$ with maximum at $2.45$,
so $p>1.727/(2.45+2.5+2/2.45)>0.299$ and $a=p/l>0.122$.

First suppose $x\Hexinc z$ or $y\Hexinc w$. By duality take $x\Hexinc z$.
Thus $d_A+d_B\ge1.42$, so $d_C<0.68$. Both $d_A$ and $d_B$
exceed $0.695$. Indeed, use~\eqref{min:eq:adjgap} up to $l=1.13$,
$M$ on $[1.13,1.62]$ and $L_3$ on $[1.62,2.45]$.
In particular we cannot have $y\Hexinc w$ since this would give
$d_B+d_C\ge1.42$. Thus $y\prec w$.
The bounds $M$ on $[1.06,1.62]$ and $L_3$ on $[1.62,2.45]$
give $l_C<1.06$. Consequently
\[
 p_B(1-1/l_B)\le U_C\le d_C-L_2(l_C)<0.0172 .
\]
As $p_B>0.299$, we get $l_B<1.062$. Now~\eqref{min:eq:adjgap}
gives $d_B>0.745$. This is impossible since
$0.695+0.745+0.66399>2.1$.

It remains to consider $x\prec z$ and $y\prec w$. The positive
distance from $y$ to $z$ counts a step for $z$ whenever $y$ precedes
$z$, a further step for $x$ whenever $y$ precedes $x$, and another
for $w$ whenever $w$ precedes $z$. Thus
\[
 d_B\ge1-p_B-p_Bl_B+p_A+p_C>1.598-q(1+l_B).
\]
As $d_B<0.773$ this gives $l_B>1.47$, and therefore
$U_A,U_C\ge p_B(1-1/l_B)>0.095$. It follows that all three
gaps exceed $0.71$. For $A,C$ use $L_2+0.095$ up to $l=1.4$.
For all three use $M$ on $[1.4,1.62]$ and $L_3$ on $[1.62,2.45]$.
This last contradiction proves the four-label assertion.
The final bound in the theorem follows by grouping consecutive
gaps in threes, with at most two gaps left over.
\clearpage
\subsection{The two neighbors of a minimal element}
\label{min:prices}
Let $t=0.334$. We use the probability model in Section~\ref{min:app:average}.
By Theorem~\ref{min:geom:main}, Section~\ref{min:app:span} and the pair bounds of~Appendix~\ref{hex:rank},
\begin{align}
 |h_i-i|&\le1.84747,\label{min:nine:D}\\
 h_{i+1}-h_i&\ge\max\{0.66399,\ 0.39+0.072(w_i+w_{i+1}),\notag\\[-3pt]
    &\hspace{44mm} 0.43+0.092\max(w_i,w_{i+1})\}.
 \label{min:nine:space}
\end{align}
We first quantify what happens to the two gaps next to a minimal point.
We will use the following monotonicity. In the exponential cone,
deleting an ideal makes the remaining coordinates and ceiling
stochastically smaller for increasing functions. Indeed, to recover the
original marginal one multiplies the new density by the volume of the
deleted coordinates given the others. This volume is increasing in
the remaining coordinates and ceiling, so FKG gives the assertion.

Fix a minimal element $y$ of label $m\ge2$, with $x$ of label $m-1$
and $z$ of label $m+1$. Append a final point if needed. Put
$Q=P\Hexrem\{y\}$, let $T$ be the first successor time of $y$ in the
cone of $Q$ or its ceiling if there is no successor, and write
$\mu=\HexE_Q T$. With $X_i$ denoting the time of $i$ in this cone, the
marginal on deleting $y$ from the cone of $P$ is tilted by $T/\mu$,
and the conditional time of $y$ is uniform on $[0,T]$. Consequently
\begin{equation}\label{min:geom:tilt}
 p_i:=\HexPrb(f(y)<f(i))=\frac{\HexE_Q\min(T,X_i)}{\mu},\qquad
 h_i=\frac{\HexE_Q(TX_i)}{\mu}\ge\HexE_Q X_i.
\end{equation}

\begin{HexLemma}\label{min:geom:span}
Write $H=h_x$. Then
\[
       \mu\le\frac{m+2.848}{0.666},\qquad H\le0.67933 h_z-0.0974 .
\]
For every $i<m$ we have $p_i\ge h_i/(\mu+h_i)$.
\end{HexLemma}
\begin{proof}
Let $t=0.334$. The majority order and~\eqref{min:geom:tilt} imply
$h_z\ge\HexE_Q X_z\ge(1-t)\mu$. Also $w_y=h_y$, so
$h_z\ge 1.092h_y+0.43$ by~\eqref{min:nine:space}. Equation~\eqref{min:nine:D}
gives $h_z\le m+2.848$.

Take any $i<m$, abbreviate $X=X_i$, $u=\HexE_Q X$, $p=p_i\le t$, and
$\alpha=\HexPrb_Q(X<T)$. We claim
\begin{equation}\label{min:geom:resid}
      h_i\le p(\mu+u),\qquad \alpha u\le p\mu .
\end{equation}
For the first inequality integrate the identity
\[
 TX=\int_0^{\min(T,X)}(T+X-2v)\,dv.
\]
Conditional on the ideal of coordinates at most $v$, whenever
$X,T>v$ the coordinates remaining after subtracting $v$ have exactly
the exponential cone law on the remaining poset. This follows by
factoring the density across the cut at $v$. The residual means of $X$
and $T$ are at most $u$ and $\mu$ by deletion monotonicity. Apply
\eqref{min:geom:tilt}. For the second inequality, on $X>T$ condition on the
initial ordered segment ending at time $T$. The remaining extension is
uniform, and the subsequent spacings are fresh exponentials. Thus
$\HexE_Q\Hexpos{X-T}\le(1-\alpha)u$ by the same monotonicity. Since $i$ is
incomparable with $y$, $X=T$ has probability zero. Subtracting proves
\eqref{min:geom:resid}. As $u\le h_i$, this also proves $p_i\ge h_i/(\mu+h_i)$.

Now take $i=x$. If $D=f(y)-f(x)$, then $\HexPrb(D=j)\le\alpha/\mu$
for all $j\ge1$, with equality at $1$. In fact in a fixed extension
of $Q$ the insertion slots for $y$ are precisely those up to the
first successor. There is one slot immediately after $x$ when
$X<T$ and at most one giving each larger positive distance. The
average number of slots is $\mu$ by exponential spacings.
Packing mass $1-p$ onto the positive integers from the left, at most
$\alpha/\mu$ at each integer, gives
\[
 \HexE\Hexpos D\ge\frac{(1-p)^2\mu}{2\alpha}+\frac{1-p}2.
\]
For example, add a uniform on $[-1/2,1/2]$ to this positive part of
the distribution and bound the resulting density by $\alpha/\mu$
on $[1/2,\infty)$. On the negative side \eqref{min:geom:growth} at zero
gives $\HexE\Hexpos{-D}\le p^2\mu/\alpha$.
With $d=(1-t)^2/2-t^2=0.110222$ this yields
\[
   h_y-H\ge d\mu/\alpha+(1-t)/2,\qquad
   H\le t\mu+t^2\mu/\alpha,
\]
the latter by~\eqref{min:geom:resid}. 
We sharpen both sides of the comparison using a single observation.
For any $X=X_i$ distinct from the successor times in the definition
of $T$, the survival function $S(v)=\HexPrb_Q(T-X>v)$ is log-concave.
Indeed it is a marginal over the additional linear constraints
$X+v<T_j$ for all the possible successor times $T_j$.
If $0<\alpha=S(0)<1$ and $k=-(\log S)'(0+)$, then
\begin{equation}\label{min:geom:tangent}
 \HexE_Q\Hexpos{X-T}\ge\frac{\alpha-1-\log\alpha}{k},\qquad
 \HexE_Q\Hexpos{T-X}\le\frac\alpha k.
\end{equation}
These follow on integrating $S(v)\le\min(1,\alpha e^{-kv})$ on the
two sides of zero. In particular $k>0$ when $\alpha<1$, since otherwise
the same inequality on $v<0$ contradicts $S(-\infty)=1$.

\smallskip
\noindent\emph{The earlier neighbor.}
Return to $X=X_x$, put $r=1-t$, $a=r^3/(12t)$,
and $\theta=1/\alpha-1$. By stopping at $X$ on the event $X<T$ we obtain
$(1-p)\mu=\HexE_Q\Hexpos{T-X}\le\alpha\mu$, so $\alpha\ge r$.
We claim
\begin{equation}\label{min:geom:earlier}
 h_y-H\ge d\mu+(d+a)\mu\theta+0.258,\qquad
 H\le t(1+t)\mu+t^2\mu\theta.
\end{equation}
The second bound was proved above, and if $\alpha=1$ the first was
also proved. Otherwise, by~\eqref{min:geom:resid} and~\eqref{min:geom:tangent},
\[
 k\ge\frac{\alpha(\alpha-1-\log\alpha)}{t\mu(1-\alpha)}
    \ge \gamma:=\frac{\alpha(1-\alpha)}{2t\mu}.
\]
Let $b_j=\HexPrb(D=j)$ for $j\ge1$. We have $b_1=\alpha/\mu$ and
$b_2=b_1(1-k)$. Indeed $\alpha k=-S'(0+)$ is exactly the probability
that the first successor of $y$ has rank one more than $x$ in $Q$,
by the exponential spacings, counting the ceiling as a final rank.
These and only these slots contribute to $b_1$ and not to $b_2$.
By Kahn--Saks log-concavity $b_j\le b_1(1-\gamma)^{j-1}$. Thus,
with $g(v)=\Hexpos{r-b_1(1-(1-\gamma)^v)/\gamma}$,
\[
  \HexE\Hexpos D\ge\sum_{j\ge0}g(j)\ge\frac r2+\int_0^\infty g(v)\,dv
\]
by the trapezoid inequality for a convex function. The integral is
\[
 \frac{r^2}{2b_1}\frac{\gamma}{-\log(1-\gamma)}\,
 \phi(r\gamma/b_1),\qquad
 \phi(u)=\frac{2[u+(1-u)\log(1-u)]}{u^2}\ge1+u/3 ,
\]
the last bound by the power series. Since $\mu\ge1$, $\alpha\ge r$,
we have $\gamma\le1/3$, $\gamma/b_1\le1/2$. Hence
$\gamma/(-\log(1-\gamma))\ge1-0.6\gamma$, by
$-\log(1-\gamma)\le\gamma+\gamma^2/(2(1-\gamma))$.
The loss in using $(1-0.6\gamma)(1+r\gamma/(3b_1))$ instead of
$1+r\gamma/(3b_1)$ is at most
$0.6(r^2/4)(1+r/6)<0.075$ after multiplication by $r^2/(2b_1)$.
Consequently
\[
  \HexE\Hexpos D\ge 0.258+\frac{r^2\mu}{2\alpha}+a\mu\theta.
\]
Subtracting the earlier negative moment bound proves~\eqref{min:geom:earlier}.

\smallskip
\noindent\emph{The later neighbor.}
For every $v>1$ we claim
\begin{equation}\label{min:geom:later}
 h_y\le\left(\frac{1+t}2+\frac t{\log v}\right) h_z
                 -\frac{t(1-tv)}{\log v}\mu .
\end{equation}
Set $Z=X_z$, $R_0=\Hexpos{T-Z}$, $p'=\HexE_Q R_0/\mu=1-p_z\le t$.
If $p'=0$ then $T\le Z$, so $2h_y=\HexE_Q T^2/\mu\le h_z$ and $\mu\le h_z$,
which suffices. Suppose now $p'>0$, put $\alpha'=\HexPrb_Q(T>Z)$
and $r'=1/\alpha'$. The set defining $T$ cannot contain $z$.
When $\alpha'<1$,~\eqref{min:geom:tangent} with $Z$ instead of $X$
implies
\[
 \HexE_Q\Hexpos{Z-T}\ge p'\mu(1-r'+r'\log r').
\]
This also holds at $\alpha'=1$. Consequently
\[
 h_z\ge\HexE_Q Z\ge\mu(1-p'r'+p'r'\log r')
               \ge\mu(1-p'v+p'r'\log v)
\]
by the tangent inequality for $r'\log r'$.

The conditional mean of $R_0$ given $Z=s$ is nonincreasing in $s$.
Indeed translate all the other times and the ceiling by $-s$.
The conditional law on these translated variables has the same
order constraints, has $z$ pinned at zero, and its only dependence on
$s$ is the lower bound $-s$ on all the coordinates. The factor from
the translated ceiling cancels in normalization. Tightening the lower
bound increases expectations of increasing functions by FKG, and $R_0$
is increasing in the translated variables. Hence
$\HexE_Q(ZR_0)\le(\HexE_Q Z)(\HexE_Q R_0)\le h_z p'\mu$.
Also $R_0$ conditional on being positive has log-concave survival.
For such a nonnegative random variable with survival $G$, one has
$G(u+v)\le G(u)G(v)$ for $u,v\ge0$ by concavity of $\log G$.
Double integration gives the second moment at most twice the square
of the first. Thus $\HexE_Q R_0^2\le 2(p'\mu)^2r'$ and
\[
   2h_y\mu=\HexE_Q T^2
          \le\HexE_Q(TZ+ZR_0+R_0^2)
          \le(1+t)h_z\mu+2(p'\mu)^2r'.
\]
Use $p'\mu r'\log v\le h_z-(1-p'v)\mu$ to obtain~\eqref{min:geom:later}.
Indeed the right side is nonnegative, so multiplying by $p'$ and
then replacing both occurrences of $p'$ by $t$ gives an upper bound.

\smallskip
\noindent\emph{Combining the estimates.}
Write $B_0=t^2/(d+a+t^2)$ and
$C_0=t(1+t)-B_0(d+t(1+t))$.
Eliminating $\mu\theta$ from~\eqref{min:geom:earlier} gives
\[
 H\le C_0\mu+B_0(h_y-0.258).
\]
Substitute~\eqref{min:geom:later} at $v=1.3432$. The new coefficient of $\mu$ satisfies
\[
 0.000088<C_0-B_0 t(1-tv)/\log v<0.000089.
\]
Using $\mu\le h_z/r$ gives $H\le0.67933 h_z-0.0974$.
These numerical inequalities follow, for instance, from
$0.2950548267<\log(1.3432)<0.2950548269$ obtained from
$\log v=2\sum_{j\ge0}((v-1)/(v+1))^{2j+1}/(2j+1)$.
\end{proof}

\begin{HexCorollary}\label{min:geom:ancestors}
Let $y$ be minimal and let $x$ be any earlier label, with $d_x=|D_x|$
the number of strict predecessors of $x$. With $t,r,d,a,\theta,\mu$
as above, we have
\[
 h_y-h_x\ge d\mu+(d+a)\mu\theta+0.258+0.167d_x.
\]
Thus if $z$ is the label immediately after $y$, using the ceiling
if necessary, then
\[
                  h_x\le0.67933 h_z-0.0974-0.063d_x .
\]
\end{HexCorollary}
\begin{proof}
All the earlier-neighbor bounds in Lemma~\ref{min:geom:span} apply to any
label before $y$. We improve the bound on the negative moment.
Put $j_0=d_x+1$, $c_j=\HexPrb(f(x)-f(y)=j)$ for $j\ge1$,
$p=\sum_{j\ge1}c_j$, $\ell=p/c_1$. In an extension of $Q$ the rank
of $x$ is at least $j_0$. Whenever there is a slot for $y$ immediately
before $x$, there is also a slot $j$ steps before $x$ for $1\le j\le j_0$,
by moving $y$ earlier. Thus $c_j\ge c_1$ on that interval, and
$\ell\ge j_0$. Define
\[
 g_j=c_1\quad(1\le j\le j_0),\qquad
 g_j=c_1\left(\frac{\ell-j_0}{\ell-j_0+1}\right)^{j-j_0}
                                               \quad(j>j_0).
\]
This sequence has mass $p$. For $\ell>j_0$ the ratio $c_j/g_j$
for $j\ge j_0$ is log-concave by Kahn--Saks and starts at least
one. Hence $c_j-g_j$ first has nonnegative sign and then nonpositive
sign. For $\ell=j_0$ the sequences are equal. Summation yields
\[
 \sum_{j\ge1}j c_j\le\sum_{j\ge1}j g_j
  =p\left[\ell-(j_0-1)\left(1-\frac{j_0}{2\ell}\right)\right]
  \le\frac{t^2}{c_1}-\frac t2 d_x ,
\]
since $p^2/c_1-pd_x/2$ is increasing for $p\ge j_0 c_1$.
This saves $td_x/2$ in~\eqref{min:geom:earlier}. The final claim follows
from the same elimination as in Lemma~\ref{min:geom:span}, because
$0.167B_0>0.063$.
\end{proof}

In particular, if $x$ is nonminimal then $d_x\ge1$ and
$0.0974+0.063=0.1604$. Combining the corollary with
$h_z\le m+1+1.84747$ gives
\begin{equation}\label{min:nine:neighbor}
 h_{m-1}\le0.67933(m+2.848)-0.16.
\end{equation}

We will also use the following direct comparison. From
$H\le(t+t^2)\mu/\alpha$ and $d=0.110222>0.247(t+t^2)$,
the first packing estimate in Lemma~\ref{min:geom:span} gives, before
using the tangent estimate,
\[
 h_y-H\ge d\mu/\alpha+0.333+0.167d_x.
\]
In particular,
\[
 h_y\ge 1.247 H+0.333+0.167d_x .
\]
Both estimates use the improved negative moment from
Corollary~\ref{min:geom:ancestors}, and $d_x$ counts the strict
predecessors of the earlier label $x$.

\begin{HexCorollary}\label{min:nine:result}
Every minimal element has label at most $14$.
\end{HexCorollary}
\begin{proof}
If $m\ge2$, Lemma~\ref{min:geom:span} gives
$m-2.848\le h_{m-1}\le0.67933(m+2.848)-0.0974$,
which implies $m<15$. The case $m=1$ is immediate.
\end{proof}

\end{document}